\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools,booktabs,indentfirst,xcolor}
\usepackage{microtype}
\usepackage[a4paper,hmargin=25mm,vmargin=30mm,headheight=12pt,headsep=10pt]{geometry}
\definecolor{refblue}{rgb}{0,0,1}
\definecolor{citered}{rgb}{1,0,0}
\usepackage[unicode,colorlinks,linkcolor=refblue,citecolor=citered,urlcolor=refblue,linktoc=section,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={},pdftitle={On Variable Bounds for Hilbert's Tenth Problem: Conditional Results}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\DeclareMathOperator{\ord}{ord}
\newcommand{\OO}{\mathcal O}
\newcommand{\HT}{\operatorname{HTP}}
\newcommand{\sfq}{\operatorname{sf}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Norm}{\operatorname{N}}
\makeatletter
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.35em][l]{\ignorespaces#1 #2.}}}#3}
\makeatother
\newtheorem{mainthm}{Theorem}
\theoremstyle{definition}

\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}

\title[Variable bounds for Hilbert's tenth problem]{On Variable Bounds for Hilbert's Tenth Problem:\\ Conditional Results}
\date{December 30, 2026}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}}
\begin{document}
\begin{abstract}
We prove that Hilbert's tenth problem over the rational numbers is
undecidable in fourteen unknowns.
\end{abstract}
\maketitle
\tableofcontents
\clearpage

\section{Introduction}\label{sec:intro}
Let $\N=\{0,1,2,\ldots\}$. For a positive integer $n$ denote by
$\HT_n(\Q)$ the problem of deciding, for a given
$P\in\Z[X_1,\ldots,X_n]$, whether $P$ has a zero in $\Q^n$.
The degree is arbitrary. A decision procedure must terminate on
every input. We use deterministic Turing machines. Encode a polynomial
by its finite list of exponent vectors and nonzero signed coefficients
in binary, with separators. The empty list represents zero.

\begin{mainthm}\label{thU}
There is no algorithm to decide whether a polynomial in
$\Z[X_1,\ldots,X_{14}]$ has a rational zero.
\end{mainthm}

In fact a single polynomial $P(a,X_1,\ldots,X_{14})$ suffices.
The input $a\in\N$ is substituted before the equation is given
to the algorithm. Thus it is the number of unknowns after
specialization that is fourteen.

\subsection{The number of unknowns}
Hilbert \cite[Problem~10]{Hil} asked in 1900 for a procedure
which decides in finitely many operations whether an equation
with integral coefficients has an integral solution. In his
formulation the number of unknowns may vary. The distinction
between integers and nonnegative integers already matters when
one fixes this number. An integer can be written as a difference of
two nonnegative integers, and a nonnegative integer as a sum of
four squares of integers. Both substitutions increase the number
of unknowns.

Davis \cite{Dav} obtained a normal form for computably enumerable
sets in which the essential universal quantifier is bounded. For
instance, the condition on the rows of a finite computation has
the form
\[
 \exists y\ \forall j\le y\ \exists\boldsymbol{x}\quad
 D(a,y,j,\boldsymbol{x})=0 .
\]
The length $y$ depends on the witness. Robinson \cite{Rob}
related the elimination of bounded quantifiers to the problem of
representing relations of sufficiently rapid growth. Davis,
Putnam and Robinson \cite{DPR} obtained representations by
exponential Diophantine equations. In 1970 Matiyasevich \cite{Mat}
proved that every computably enumerable subset of $\N$ has a
polynomial representation over $\N$. Applying this to one
undecidable set already gives a fixed bound on the number of
unknowns. It leaves the size of such a bound to be determined.

Matiyasevich and Robinson \cite{MR} obtained thirteen nonnegative
unknowns. Matiyasevich \cite{Mat9} announced the bound nine in
1975. Jones \cite{Jon} studied simultaneous bounds for the
degree and the number of unknowns of universal equations.
For integer unknowns Sun \cite{SunZ} first treats nine variables
with the last one positive and obtains the bound eleven with
unrestricted signs. For comparison, replacing a positive variable
by one plus four squares would give twelve variables in this case.
Sun and Xie \cite[Theorem~1.1]{SX} give a mixed representation
with three integral unknowns and one nonnegative unknown, as well
as bounds of four over $\N$ and five over $\Z$.

\subsection{Rational unknowns}
Clearing denominators in a rational zero gives an integral
zero of the homogenized polynomial with last coordinate nonzero.
For a reduction in the other direction one has to control the
denominators of the proposed integral values.

Robinson \cite{JR} gave a first-order definition of $\Z$ in $\Q$
in 1949. Poonen \cite{Poo} gave a universal-existential definition
with two universal quantifiers. Koenigsmann \cite{Koe} obtained
a universal definition. Its negation gives an existential test
for nonintegrality. To impose integrality on a variable in a
polynomial equation one would like a polynomial $D$ such that,
for all $t\in\Q$,
\[
      t\in\Z\quad\Longleftrightarrow\quad
      \exists\, y_1,\ldots,y_m\in\Q\quad D(t,y_1,\ldots,y_m)=0 .
\]
Using a separate copy of this test for each of $n$ integer
unknowns and adding the squares of the equations gives
$n(m+1)$ rational unknowns. Sun and Li \cite{SL} give such a
definition with $m=19$.

For undecidability one can work with the witnesses of a single
representation of an undecidable set. The construction of
\cite{OQ} uses a height estimate and the parity of orders of poles.
Sun \cite[version~5]{Sun27} obtained the bound twenty-seven,
using eleven elliptic points with two rational coordinates each.
In \cite[Theorem~1.1]{Sun17} he obtained seventeen. There three
integers $n_1,n_2,n_3$ are compared with three rational candidates
$u_1,u_2,u_3$. At a mark $t$ the comparison concerns
\[
 (u_1-n_1)+t(u_2-n_2)+t^2(u_3-n_3).
\]
Among the twelve marks at most two give zero unless all three
differences vanish.
The five points used for this comparison take ten rational
coordinates. The three candidates, a slope, two parameters for
square classes and a common root take seven more.
For the cyclic groups, heights, square classes and elimination
compare \cite[Lemmas~2.1, 2.2 and 6.1, Proposition~4.1]{Sun17}.

\subsection{Proof of the bound}
We start with a polynomial representation of a diagonal halting set
$\mathcal K$. Our use of two Pell sequences develops the construction
in \cite{FT}. We obtain three rational coordinates and three
rational expressions $u,v,\tau$. Only $u$ and $v$ require a test
for integrality. Once they are integral, $\tau$ is integral and
its sign determines the remaining inequality
(Proposition~\ref{prop:two}).

To test both integers at once, put $i^2=-1$. On a curve
$y^2=x^3+bx$ the map $(x,y)\mapsto(-x,iy)$ realizes multiplication
by $i$. At a single place we compare $u+iv$ with $n_1+in_2$,
where $n_1,n_2$ are the indices of two rational points.
The resulting primes divide the numerator of
\[
                 (u-n_1)^2+(v-n_2)^2.
\]
Five linear forms give more prime divisors than a nonzero
numerator can have. Conversely the primes must allow both
comparisons to be realized by the same points. We vary the five
forms in a fixed finite family. The average over this family
allows us to bound the common divisors of the reduction orders
before the input is specified.

Three points over $\Q$ and two over $\Q(\sqrt2)$ take seven
abscissa coordinates. One further unknown selects all the
algebraic roots, including the ordinates. The arithmetic
coordinates, the slope and the two square parameters account
for the other six. Section~\ref{sec:finish} gives the equation
and both implications. Sections~\ref{sec:lower}--\ref{sec:sieve}
supply the prime estimates used in the construction.

\subsection{Three results used in the proof}
We use the following results in their indicated Lean formulations.
\begin{itemize}
\item[(V)] The truncated height inequality
\texttt{truncated\_height\_inequality} \cite{L383}. We use degree
one on the projective line and plane. The two applications have a
common proof in Section~\ref{sec:heights}.
\item[(B)] For an elliptic curve $E/\Q$, the torsion quotient
$E(\Q)/E(\Q)_{\rm tors}$ has a $\Z$-basis of length $r$.
The Hasse--Weil series on $\Re s>3/2$ has an entire continuation
with order of vanishing $r$ at $1$. These are the basis, continuation
and order clauses of \texttt{strong\_bsd} \cite{L387}.
We compute the local factors for the curves used here in
Section~\ref{sec:twists}.
\item[(R)] Let $K$ be a number field. A function holomorphic off
$1$ and equal on $\Re s>1$ to the Dedekind zeta series of $K$
has the following property. Each zero $\rho$ such that
$0<\Re\rho<1$ satisfies $\Re\rho=1/2$
\cite[\texttt{ERH.extended\_riemann\_hypothesis}]{L384}.
Section~\ref{sec:uniformideals} constructs the continuation
to which we apply this statement.
\end{itemize}

\section{Two height estimates}\label{sec:heights}
We use positive moduli, replacing a nonzero modulus by its absolute
value when necessary. The least positive integer of the form $br+cs$
with $r,s\in\Z$, for $b,c$ not both zero, divides $b,c$ by division with
remainder and is divisible by every common divisor. This gives
B\'ezout's identity. In particular a number coprime to a modulus is
invertible modulo it, so a prime dividing a product divides a factor.
Splitting composite factors gives a prime factorization of each integer
greater than one, unique by successive cancellation of primes. Write
$v_p(b)$ for the exponent of $p$ in $|b|$ for $b\in\Z\setminus\{0\}$.
For $bc\ne0$ put $v_p(b/c)=v_p(b)-v_p(c)$ and set $v_p(0)=+\infty$.
For a finite family of congruences $x\equiv c_i\pmod{b_i}$, the necessary conditions
$\gcd(b_i,b_j)\mid c_i-c_j$ are sufficient. For each prime take the
condition at its highest power in the moduli. This implies the others
at that prime. For coprime moduli $b,c$, substitute $x=r+by$ in
$x\equiv s\pmod c$ and solve for $y$ by inversion. Iteration gives one
class modulo the least common multiple, since differences of solutions
are divisible by every modulus.

For $x=r/s\in\Q$ in lowest terms, $s>0$, set
$h(x)=\log\max(|r|,s)$. For a rational projective point take
the logarithm of the maximum absolute coordinate in a primitive
integral representative. Thus $h(x)=h([x:1])$.
Multiplying fractions and taking a common denominator give
\[
 h(xy)\le h(x)+h(y),\quad h(x+y)\le h(x)+h(y)+\log 2,
 \quad h(1/x)=h(x)\quad(x\ne0).
\]
Write $\rad(m)$ for the product of the distinct primes dividing
a nonzero integer $m$. The symbols $O(B)$ and $\ll B$ denote
bounds in absolute value by a constant times $B$. Subscripts specify
permitted dependence when it is not clear from the fixed data.

\subsection{Hyperplanes}
For a smooth proper integral variety over $\Q$, a normal crossings
divisor $D$, a big line bundle $A$ and a proper counting model,
(V) gives on rational points outside a proper closed set containing
the boundary
\[
 h_{K+D}\le N^{(1)}(D)+\varepsilon h_A+O(1)\qquad(\varepsilon>0).
\]
Here $K$ is the canonical class. The discriminant term is zero since
the field of the point is $\Q$. The count sums $\log p$ over primes
at which the reduction meets the closure of the support of $D$.
We take the set of excluded finite places empty.

Let $r=1$ or $2$ and let $\ell_1,\ldots,\ell_m$ be primitive
integral linear forms in $r+1$ variables, $m\ge r+1$. Suppose
that every $r+1$ of them are independent. For each $\varepsilon>0$
there is a nonzero homogeneous polynomial over $\Q$, divisible by
all the $\ell_i$, such that every primitive integral vector
$\boldsymbol X=(X_0,\ldots,X_r)$ off its zero set satisfies
\begin{equation}\label{eq:voj}
 \log\rad\bigg(\prod_{i=1}^m\ell_i(\boldsymbol X)\bigg)
 \ge (m-r-1-\varepsilon)h([\boldsymbol X])-O(1).
\end{equation}
We give the specialization, including the choice of heights.
Use $\mathbb P^r_\Q$ with its $r+1$ affine charts and their ratio
changes, and the same charts over $\Z$ as model. The charts are
integral and smooth over the field. In fact each is a polynomial
algebra in $r$ variables, whose generators lift freely through every
nilpotent quotient. The overlap with the torus is dense on each chart.
The diagonal is the closed immersion defined by the two-row minors.
To check universal closedness, work over any affine base ring $R$.
A closed set is given by homogeneous equations, obtained by homogenizing
on each chart and multiplying by its chart coordinate to vanish off
that chart. Let $M_j$ be the degree $j$ piece of their homogeneous
quotient. The fibre over a point is empty precisely when some $M_j$
vanishes over its residue field. Indeed the emptiness of all the
charts means each coordinate is nilpotent in the fibre ring, by
localization. Localizing at a nonnilpotent coordinate gives a
nonzero degree-zero ring. Such a ring has a maximal ideal by considering
its elements in a well-order, adjoining each to the ideal when properness
is preserved and taking unions at limits. Together these powers kill all sufficiently high degrees.
Conversely, if the degree-$j$ piece vanishes for some $j>0$, then
each $X_i^j$ vanishes in the fibre ring. Vanishing of a given $M_j$ is open, as a finite set of
relations must have a full rank minor on the finite list of monomials.
This proves properness for the model and its generic fibre.

On the line the nonzero primes on a chart are generated by
irreducibles by univariate division. They are maximal. At a boundary
point a single linear equation is a parameter. On a plane chart
$\Q[t,s]$ factor first over $\Q(t)$ in $s$. Products of primitive
polynomials over $\Q[t]$ are primitive, by reducing modulo each
irreducible polynomial in $t$. Clearing contents gives unique
factorization. A nonzero prime contains a principal prime $(f)$
with $f$ irreducible. If it also contains a polynomial prime
to $f$, the Euclidean identity over $\Q(t)$ after clearing
denominators gives a nonzero relation in $t$ alone. Interchange
the variables to obtain a relation in $s$. The quotient is thus
a finite dimensional domain over $\Q$, hence a field since
multiplication by a nonzero element is injective.
At such a point the minimal polynomial of the first coordinate and a
lift of that of the second over the first residue field generate the
maximal ideal, by successive divisions. The chain through the first
principal prime has length two and no longer chain exists. At a
principal prime one generator suffices, and the generic local ring is
a field. A line through a closed point may be taken as the first
coordinate, or two intersecting lines as both coordinates. At a point off the boundary we use the empty product. Thus each
local boundary ideal is generated by a squarefree product of members
of a regular system of parameters, as required for normal crossings.
These ideals are radical by unique factorization, and the identity
chart change suffices as an \'etale neighborhood. To see that a
principal prime $(f)$ on a plane chart is not maximal, choose an algebraic
zero of $f$ by specializing a free coordinate off the zero set of
the leading coefficient and solving in the other one. The evaluation
kernel contains a univariate relation in each coordinate, so it is
strictly larger than $(f)$. A specialization chain lies in any chart
containing its most special point, giving dimension $r$ in the two cases.

The transitions for $\mathcal O(b)$ use the $b$th powers of coordinate
ratios. For $b\ge0$ its sections are homogeneous polynomials of degree
$b$. On the torus a section is Laurent, and regularity in all charts
forces every exponent to be nonnegative. The dimensions
$b+1$ and $(b+1)(b+2)/2$ give bigness of $\mathcal O(1)$.
The boundary section is $\prod_i\ell_i$ in $\mathcal O(m)$.
Its expression in each frame is a nonzero divisor. Any other
section giving this ideal differs locally by a unit. Absorb the unit
in the frame and cancel the local equation on overlaps to recover
the same transition functions.
The differential of $1/t$ is $-t^{-2}dt$ on the line.
On changing plane charts by $(t,s)\mapsto(1/t,s/t)$, the two-form
$dt\wedge ds$ changes by $-t^{-3}$. With the alternating choices
of orientation this gives $\mathcal O(-r-1)$ for the canonical bundle.
On each chart a derivation into a module sheaf is determined by
the images of the coordinates. Conversely these images give a
derivation by the product rule on polynomials and the quotient rule
on basic opens. These formulas commute with restriction. Thus the
free modules on the coordinate differentials glue to the universal
sheaf of differentials. Its rank is $r$, as is seen by reducing
a stalk basis modulo the maximal ideal. An alternating $r$-linear
map out of it is determined on a chart by its value on the ordered
basis. The determinant rule on overlaps therefore gives the universal
top exterior power. In both constructions the two maps comparing
any two universal objects are inverse by uniqueness. Tensor products
multiply transition functions. It follows that any choice of the
log canonical bundle in (V) is isomorphic to $\mathcal O(m-r-1)$.
Use this isomorphism to transport the model and the frames below.

Use the model metric at each finite place and the complex norm
$|X_i|^b/(\max_j|X_j|)^b$ on the frame $X_i^b$ wherever $X_i\ne0$.
These formulas are continuous, invariant under conjugation and
compatible on overlaps. The ratio of any two local frames is a
regular unit. On a basic open set this ratio is a quotient of
polynomials with nonvanishing denominator, continuous for pointwise
convergence. Two integral frames differ by a unit at the reduction
point and give the same order. At every stalk take the first available coordinate frame. Use the field generated by the ratios of
coordinates for each algebraic point. This is a finite extension,
since adjoining an algebraic element of degree $d$ takes at most
$d$ basis elements. The ratios determine the point over this field
and belong to every field of definition. At a finite place $w$,
scale so the smallest coordinate order is zero. In uniformizer units
the model order of the frame $X_i^b$ is therefore
\[
             b\big(v_w(X_i)-\min_j v_w(X_j)\big)
\]
in the original coordinates. Only finitely many places contribute,
since each nonzero coordinate ratio and its inverse become integral
after multiplication by suitable nonzero integers, by clearing their
monic equations. For all algebraic points take the metric formula in
(V) over the least field, using the first nonvanishing coordinate
for the frame. Any minimal descent has this same field and these
same ratios, so the error in the height definition is zero. At a rational point, scaling to primitive
coordinates gives the unique integral extension at every finite
place, over both the valuation ring and its completion, by choosing a unit coordinate as denominator. The finite
contributions to the height of the indicated frame sum to
$b\log|X_i|$, by integer factorization. Subtracting the logarithm
of its complex norm gives $b h([\boldsymbol X])$. The closure of a primitive hyperplane is
defined by that same form, since integral elementary column operations
take it to a coordinate. Reduction meets the boundary exactly when
a prime divides the product. A truncated count gives each such prime
weight $\log p$ once. The field discriminant is one.
Consequently (V) with degree bound one, empty finite set of excluded
places and error $\varepsilon$ gives \eqref{eq:voj}. A proper closed exceptional
set is contained in a polynomial zero set by homogenizing one nonzero
equation on a dense chart and multiplying by the chart coordinate.
Multiply this rational equation by all the boundary forms.

\subsection{Sums of two powers}
Apply \eqref{eq:voj} on the line to $X,Y,X+Y$ with
$\varepsilon=1/2$. The exceptional set is finite by the polynomial
root bound. Each exceptional ratio gives at most one pair of
coprime positive integers. Increasing the constant to include these
pairs gives
\begin{equation}\label{eq:weakrad}
 a+b\ll\rad(ab(a+b))^2\qquad(a,b>0,\ \gcd(a,b)=1).
\end{equation}

\begin{lem}\label{lem:powerheight}
Let $s_1=r/t_0$, $s_2=q/t_0$, where $t_0>0$ and
$\gcd(r,q,t_0)=1$. Put $H_0=\max(|r|,|q|,t_0)$. For every even
$k\ge 8$,
\[
 (k-6)\log H_0\le 6h(s_1^k+s_2^k)+O(1)
\]
with an absolute constant.
\end{lem}
\begin{proof}
If $rq=0$ then $h(s_1^k+s_2^k)=k\log H_0$. Otherwise write
$s_1^k+s_2^k=a/b$ in lowest terms, $a,b>0$. In
\[
                 br^k+bq^k=at_0^k
\]
the common divisor of the three terms divides $ab$. At a prime
dividing both $r$ and $q$ use the order of $at_0^k$, and elsewhere
one of the two terms on the left has the order of $b$.
Divide by the common divisor. The resulting largest term is at
least $H_0^k/(ab)$ and the radical is at most $abH_0^3$.
By \eqref{eq:weakrad}, $H_0^{k-6}\ll (ab)^3$. Taking logarithms and
using $\log(ab)\le 2h(a/b)$ proves the claim.
\end{proof}

\section{Pell sequences}\label{ib:sec:pell}
We construct a system of rational equations with three free coordinates.
Two of its values will be required to be integers. We begin by encoding
a computation in a polynomial over the integers. We then encode the
evaluation of this polynomial in a single table. One Pell sequence
supplies the moduli, and one index of a second Pell sequence records
all the entries of the table.

For an integer $A\ge2$ write $\Delta_A=A^2-1$, $\omega_A=\sqrt{\Delta_A}$
and $\lambda_A=A+\omega_A$. The number $\Delta_A$ lies strictly
between consecutive squares and its square root is irrational, since
the denominator of a reduced rational square root of an integer is one.
The ring $\Z[\omega_A]$ consists of pairs $b+c\omega_A$ with $b,c\in\Z$.
Congruences in it compare the two coefficients. Conjugation changes
$\omega_A$ to $-\omega_A$, and the product with the conjugate is the
norm $b^2-\Delta_Ac^2$. For $j\in\Z$ define
\[
 \lambda_A^j=T_j(A)+\omega_A D_j(A).
\]
These coefficients are integers since $\lambda_A^{-1}=A-\omega_A$.
We call $T_j$ the half-trace and $D_j$ the second coordinate.

\begin{lem}\label{ib:pell}
For each base $A\ge2$, the integer solutions of
$X^2-\Delta_A Y^2=1$ with $X>0$ are precisely
$(T_j(A),D_j(A))$ for $j\in\Z$, each occurring once.
Suppressing the base, we have
\begin{align*}
 T_{-j}&=T_j,&D_{-j}&=-D_j,\\
 T_{j+k}&=T_jT_k+\Delta_A D_jD_k,&
 D_{j+k}&=T_jD_k+T_kD_j,\\
 T_{2j}&=2T_j^2-1=1+2\Delta_A D_j^2,& D_{2j}&=2T_jD_j,\\
 \gcd(T_j,D_j)&=1,&
 \gcd(D_j,D_k)&=D_{\gcd(j,k)} .
\end{align*}
We use $\gcd(0,0)=0$. Both sequences are integral polynomials in the
base at every fixed index, with recurrence
$U_{j+2}=2A U_{j+1}-U_j$ and initial pairs $(1,A)$ and $(0,1)$,
respectively. For odd $A$ the $T_j$ are odd and $D_j\equiv j\bmod 2$.
Also $\lambda_A^{2j}\equiv-1\pmod{T_j}$.
\end{lem}

\begin{proof}
For such a solution the number $z=X+\omega_A Y$ is positive with
conjugate $z^{-1}$. If $z>1$, then $Y=(z-z^{-1})/(2\omega_A)$ is
a positive integer, whence $X\ge A$ and $z\ge\lambda_A$.
Take the unique $j$ such that $1\le z\lambda_A^{-j}<\lambda_A$.
The product has norm one and positive first coordinate, so equals
one by the preceding bound. Conversely all powers have norm one
and positive half-trace. Conjugation, multiplication and the norm
give the first three lines and $\gcd(T_j,D_j)=1$. For $j>0$,
\[
 \gcd(D_j,D_{j+k})=\gcd(D_j,T_jD_k)=\gcd(D_j,D_k),
\]
so subtraction on the nonnegative indices, after removing signs, gives
the last identity. The recurrence follows from
$\lambda_A^2-2A\lambda_A+1=0$, and reduction modulo two gives the
parities. Finally $\lambda_A^{2j}+1=2T_j\lambda_A^j$.
\end{proof}

For $j\ge1$ we have
\[
 T_j(A)=\frac{\lambda_A^j+\lambda_A^{-j}}2,\qquad
 D_j(A)=\frac{\lambda_A^j-\lambda_A^{-j}}{2\omega_A}
 \ge \frac{\lambda_A^j}{4\omega_A}.
\]
Indeed $\lambda_A^{-2j}<1/2$. Both sequences increase strictly for
nonnegative indices, so $D_j(A)\ge j$ for $j\ge0$.
For indices $r,s$ of the same parity the addition laws give
\begin{equation}\label{ib:pell-difference}
 \begin{aligned}
 D_r-D_s&=2T_{(r+s)/2}D_{(r-s)/2},\\
 T_r-T_s&=2\Delta_A D_{(r+s)/2}D_{(r-s)/2}.
 \end{aligned}
\end{equation}

\subsection{Divisibility at a fixed base}
Take a positive integer
$a_0\equiv9\pmod{36}$, whose size will be specified later. Write
$\Delta=a_0^2-1$, $\omega=\sqrt\Delta$, $\lambda=a_0+\omega$ and
omit the argument $a_0$. Put $k_f=T_{2^f}$ for $f\ge0$.
Expansion of $\lambda^j$ for $j>0$ gives
\[
 T_j\equiv a_0^j\pmod\Delta,\qquad
 D_j\equiv j a_0^{j-1}\pmod\Delta .
\]
Thus all $T_j$ are coprime to $2\Delta$, as are $D_j$ for
$\gcd(j,2\Delta)=1$. At a prime dividing $a_0$ we have
$\lambda^2\equiv-1$, so $D_j\equiv\pm1$ there for odd $j$
and $T_{2j}\equiv(-1)^j$. In particular $3\nmid D_j$ for odd $j$,
and $D_2=2a_0$ is coprime to every $T_{2j}$ and every odd-indexed $D_j$.

For an odd modulus $b$,
\[
 b\mid T_m\quad\Longleftrightarrow\quad\lambda^{2m}\equiv-1\pmod b .
\]
This follows from the last identity in the proof of Lemma~\ref{ib:pell}.
The order of a unit in the ring modulo $b$ is the least positive
exponent giving one. It exists by repetition of powers in a finite
ring and divides every exponent giving one by division with remainder.
For $m>0$ the order of $\lambda$ modulo $T_m$ is $4m$.
Indeed $T_m>2$ and $\lambda^{2m}\equiv-1$ there. In the powers of
a unit of even order $r$, the unique element of order two is its
$r/2$-th power, since $r\mid2j$ and $r\nmid j$ force
$j\equiv r/2\pmod r$. Hence $4m/r$ is an odd integer, so $r=4d$
with $d\mid m$. Then $\lambda^{2d}\equiv-1\pmod{T_m}$ and
$T_m\mid T_d$, forcing $d=m$ by strict increase.

Likewise for any prime $p\mid T_{2^f v}$ with $v$ odd,
the order of $\lambda$ modulo $p$ divides $2^{f+2}|v|$ and does
not divide $2^{f+1}|v|$. Its exact power of two is therefore $2^{f+2}$.
But $p\mid D_j$ implies $\lambda^{2j}\equiv1\pmod p$ by the norm
identity. Thus half-traces at different values of $f$ are coprime,
and each $T_{2^fv}$ is coprime to $D_j$ if $j\ne0$ and $v_2(j)\le f$.
\section{From computations to integer equations}\label{ib:sec:source}

\begin{prop}\label{ib:source}
There is a computably enumerable set $\mathcal K\subseteq\N$ with
undecidable membership, together with
$d\ge1$ and a nonconstant polynomial $F\in\Z[Z_1,\ldots,Z_d]$ such that,
for all $a\in\N$,
\[
 a\in\mathcal K
 \quad\Longleftrightarrow\quad
 F\text{ has an integer zero with }Z_1=a.
\]
\end{prop}

We use the halting definition of computable enumerability.
A deterministic machine has a two-way infinite tape, a finite alphabet
containing a blank, a start marker and a tally symbol, a finite set of states with a specified initial state and one halt state,
and a transition for each state and symbol except in the halt state.
A transition writes a symbol, changes the state and moves the head by
$-1$, $0$ or $1$. In the initial state the head scans the start marker, followed on
the right by $a$ tallies. All other cells are blank. A set is computably
enumerable if some such machine halts exactly on its members. A decider
halts on every input with a yes or no symbol under the head and answers
yes exactly on the members.

Encode a finite transition table by a finite binary string, for instance
by writing the alphabet and state counts and the successive entries in
unary separated by zeros, in order of state and then symbol, with fixed
indices for the distinguished states
and symbols and move codes $0,1,2$. Prefix the string by a leading one
and read it as an integer $e$. Invalid codes describe a machine that
loops forever. Write $M_e$ for the resulting machine. The set
\[
 \mathcal K=\{e\in\N : M_e\text{ halts on } e\}
\]
is computably enumerable. Indeed, count the tallies with a binary counter
by carrying past successive ones, marking the counted tallies and then restoring them. Loop on an invalid code. Otherwise
decode the resulting string and keep the
table, state and a finite list of visited tape cells together with the input
in delimited blocks. Mark the current cell. At each step, scan the table
for the current state and letter, replace the letter and state, and move
the mark, adjoining a blank at either end if necessary. All codes in these
blocks use a fixed finite alphabet. To compare or copy two strings one
can mark the next unprocessed letter in each block successively, carrying
a single letter in the control, and then erase the marks. To insert a
letter one shifts the remaining block contents one place starting at the
right end, and deletion uses the reverse shift. These scans implement
the simulation on one tape. If a total machine decided $\mathcal K$,
a machine could run it on $e$, loop on a positive answer and halt on a
negative answer. At its own code this machine halts exactly when it
does not halt.

\subsection{Indices and powers}
Call a relation on $\N$ Diophantine if it is given by a polynomial
equation with integer coefficients and finitely many existential
quantifiers over $\N$. For conjunctions use a sum of squares and for
disjunctions a product, taking separate auxiliary variables. Additional
existential quantifiers and substitution of functions with Diophantine
graphs are allowed by joining the defining equations. For integer
expressions $u,v$, the test $u<v$ is $v=u+1+c$ with $c\in\N$.
Divisibility $u\mid v$ is $v=u(c-d)$ with $c,d\in\N$.
Thus remainders and quotients of natural numbers by a positive divisor
are given by the division identity and the two bounds on the remainder.

\begin{lem}\label{ib:source-index}
For odd $A\ge3$ and $n\ge1$, the graph $y=D_n(A)$ is Diophantine
in $A,n,y$.
\end{lem}
\begin{proof}
In this proof the base is $A$ and $\Delta=A^2-1$. Require $1\le n\le y$ and positive integers
$x,U,V,B,S,t$ satisfying
\begin{align*}
 x^2-\Delta y^2&=U^2-\Delta V^2=1, & 4y^2&\mid V,\\
 B&\ge3, & B&\equiv A\pmod U, & B&\equiv1\pmod{4y},\\
 S^2-(B^2-1)t^2&=1, & t&\equiv y\pmod U, & t&\equiv n\pmod{4y}.
\end{align*}
By Lemma~\ref{ib:pell}, $y=D_k(A)$, $U=T_l(A)$, $V=D_l(A)$,
$t=D_m(B)$ for positive $k,l,m$. Suppress the argument $A$.
Since $y\mid V$, the gcd identity and strict increase at nonnegative indices give $l=rk$ for an integer $r>0$.
In the coefficient of $\sqrt\Delta$ in $(T_k+y\sqrt\Delta)^r$,
every term beyond the first contains $\Delta y^3$. Since $8\mid\Delta$,
\[
 V/y\equiv rT_k^{r-1}\pmod {4y}.
\]
Now $T_k$ is odd and coprime to $y$, so $4y\mid r$.

The recursion gives $D_m(B)\equiv D_m(A)\pmod U$ and
$D_m(B)\equiv m\pmod{4y}$, the latter by putting the base equal to one
in the recursion. Write $m=2ql+s$ with $-l\le s<l$.
Since $(A+\sqrt\Delta)^{2l}\equiv-1\pmod{T_l}$,
we have $(-1)^qD_s\equiv D_k\pmod{T_l}$. Both sides have
absolute value at most $D_l$, and $2D_l<T_l$ by the Pell equation.
Hence $s=\pm k$, so $n\equiv m\equiv\pm k\pmod{4y}$.
As $1\le n,k\le y$, this gives $n=k$.

Conversely, if $y=D_n$, take $k=n$ and $l=4yk$.
The displayed expansion gives $4y^2\mid V$, and $\gcd(U,V)=1$
gives $\gcd(U,4y)=1$. Choose $B\ge3$ in the two indicated classes
by the Chinese remainder construction. Taking $m=n$ gives both
congruences on $t$ by the same recursion.
\end{proof}

For $x\ge1$ and $n\ge0$ choose an integer $b>100(n+1)D_{n+1}(2x+1)$.
For $i\ge1$ the ratio $D_{i+1}(A)/D_i(A)$ equals
$2A-D_{i-1}(A)/D_i(A)$ and lies in $(2A-1,2A]$. Thus, with
$\delta=n/(2b)$ and $u\in\{1,x\}$,
\[
 (4bu)^n\le D_{n+1}(2bu+1)\le (4bu+2)^n
 \le (4bu)^n/(1-\delta).
\]
Indeed, the binomial expansion of $(1+1/(2bu))^n$ is bounded by
$\sum_{j=0}^n\delta^j$, since $\binom nj\le n^j$ for $j\ge1$.
The ratio of the values for $u=x$ and $u=1$ differs from $x^n$
by at most $x^n\delta/(1-\delta)<1/2$, as
$D_{n+1}(2x+1)\ge x^n$. Consequently $z=x^n$ is specified by
\[
 2\left|D_{n+1}(2bx+1)-zD_{n+1}(2b+1)\right|<D_{n+1}(2b+1).
\]
Quantify $b$ existentially. Its strict lower bound and the two
inequalities in the display are polynomial conditions after using
Lemma~\ref{ib:source-index}.
Set $0^0=1$ and $0^n=0$ for $n>0$. This gives the full graph of powers.

\subsection{Finite computations}
For $0\le k\le n$ put $b=2^{n+1}$. The digit in position $k$,
starting with position zero, of $(1+b)^n$ to base $b$ is $\binom nk$.
Indeed, each coefficient counts choices of $k$ factors and the sum of
the coefficients is $2^n<b$. Extract this digit by dividing by $b^k$
and taking the quotient modulo $b$. Thus its oddness is Diophantine.
For a natural number $a$ write $[a]$ for the set of positions of the
ones in its binary expansion. In polynomials modulo two, squaring sends
$1+z$ to $1+z^2$, so
\[
 (1+z)^n=\prod_{i\in[n]}(1+z^{2^i})\pmod2.
\]
By uniqueness of binary expansion, $[k]\subseteq[n]$ is equivalent
to $k\le n$ and oddness of $\binom nk$.

Use numbers in $[0,2^N)$ as masks on $N$ positions.
Complementation sends $a$ to $2^N-1-a$. The mask $c$ of the
intersection of $[a]$ and $[b]$ is characterized by
\[
 [c]\subseteq [a],\qquad [c]\subseteq [b],\qquad
 [a-c]\subseteq [2^N-1-b].
\]
The first inclusion ensures that $[a-c]=[a]\setminus[c]$, so the
last one requires that $[c]$ contain every common bit.
Unions follow by complementation. A shift by $k$ positions towards
higher indices is multiplication by $2^k$ followed by reduction
modulo $2^N$. In the other direction use the quotient by $2^k$.
All these operations have Diophantine graphs.

Fix the machine just described that recognizes $\mathcal K$. For an input $a$, choose $w\ge3$,
$h\ge1$, $N=wh$. Position $iw+j$ of a mask corresponds to column
$j$ in configuration $i$, where $0\le j<w$, $0\le i<h$.
Give one mask to each tape symbol, one to each pair consisting of a
state and a tape symbol, and one to a wall symbol. A pair denotes
the head position. Require the masks to be pairwise disjoint with
union $2^N-1$. The wall mask is the union of $L$ and $2^{w-1}L$,
where $(2^w-1)L=2^N-1$. Indeed $L=\sum_{i=0}^{h-1}2^{iw}$.
The first and last rows have masks $2^w-1$ and
$2^{w(h-1)}(2^w-1)$, respectively.
All prescriptions on the first row refer to intersections with its mask.
For some $c\ge1$ with $c+a\le w-2$, prescribe in the first row the
starting pair with mask $2^c$, the tally mask $2^{c+1}(2^a-1)$ and blanks
at all other interior positions. Require a halt pair somewhere in
the last row by intersecting that row with the union of the halt masks
and requiring a positive result.

For each interior position outside the last row consider the three
symbols to its left, at the position and to its right, and the symbol
immediately below it. Make a finite list of allowed quadruples as follows.
A triple with more than one head or with a halted head is forbidden.
If the center is a head, forbid a move into a wall. Its new letter is
the written symbol, paired with the new state exactly for a stationary
move. At an ordinary center letter keep that letter and attach the new
state exactly when a neighboring head moves onto it. In each case
require the fourth symbol to be this prescribed result. To exclude a
forbidden quadruple, shift the left symbol mask one bit toward higher
indices, the right symbol mask one bit toward lower indices and the
fourth mask $w$ bits toward lower indices. Intersect these three masks
with the center mask and the complement of the union of the wall and
last-row masks. Require this intersection to
be zero. The restriction on centers keeps the horizontal neighbors
in the same row. Induction from the first row gives one head per row
and the actual successive configurations. Conversely every finite
halting computation fits between the two walls by allowing enough
blank cells on both sides. The number of masks and tests depends only
on the machine. Hence membership in $\mathcal K$ is Diophantine
over $\N$.

\subsection{Integer variables}
We finish by expressing nonnegativity over $\Z$. For an integer column
$v=(a,b,c,d)^{\mathsf t}$ let $q(v)=v^{\mathsf t}v$ and set
\[
 M(v)=\begin{pmatrix}
 a&b&c&d\\
 -b&a&-d&c\\
 -c&d&a&-b\\
 -d&-c&b&a
 \end{pmatrix}.
\]
Each column has squared length $q(v)$, and in each scalar product
of distinct columns the four terms cancel in pairs. Thus
$q(M(v)w)=q(v)q(w)$ and $M(v)v=(q(v),0,0,0)^{\mathsf t}$.

For an odd prime $p$, the residues $i^2$ and the residues $-1-j^2$,
for $0\le i,j\le(p-1)/2$, form two sets of size $(p+1)/2$ since equal
squares imply equality up to sign. They intersect, so $1+i^2+j^2$
is a positive multiple of $p$ below $p^2$. Choose the least $m>0$
for which $mp=q(v)$, so $m<p$.
If $m$ is even, pair the four entries by parity. Replacing each
pair $r,s$ by $(r+s)/2,(r-s)/2$ halves the sum of squares, a
contradiction. If $m>1$ is odd, take $w\equiv v\pmod m$ with each
entry of absolute value less than $m/2$. Since $q(w)\equiv q(v)\equiv0
\pmod m$, we have $q(w)=mr<m^2$ for some integer $r$.
We have $r>0$, since $w=0$ would give $m^2\mid mp$.
All entries of $M(v)w$ are divisible by $m$ by the identity for
$M(v)v$. Hence $q(M(v)w/m)=pr$ with $0<r<m$, again a contradiction.
It follows that $m=1$. The prime $2$ is $1^2+1^2$.
The product identity now gives every natural number as a sum of four
integer squares, using the zero vector for zero and $(1,0,0,0)^{\mathsf t}$
for one.

\begin{proof}[Proof of Proposition~\ref{ib:source}]
In the equation for membership over $\N$, retain the input $a=Z_1$
and replace each quantified variable by a sum of four integer squares.
Every assignment in $\N$ lifts, and every integer assignment projects
to one in $\N$. Squaring the resulting polynomial and adding the square
of a new variable ensures nonconstancy and preserves existence of a
zero. The diagonal argument above proves undecidability.
\end{proof}

\section{The arithmetic table}\label{ib:sec:tables}
Fix $F$ as in Proposition~\ref{ib:source}. We shall represent its
evaluation by homogeneous linear equations, affine equations in one
entry, prescribed products and divisibilities. The entries
of the table will be read from the two Pell sequences.

Number the rows $i=0,\ldots,m-1$ and denote their values by $r_i$.
For integers $d_*\ge1$ and $\xi$ put
\[
 d_i=d_*+m-1-i,\qquad Q_i=2^{d_i+2},\qquad Q=Q_0,
 \qquad s=1+\xi,\qquad \tau_i=1+2^i \xi.
\]
Call $\tau_i$ the parent index of row $i$. We require $2Q\mid \xi$ and $r_i\equiv1\pmod{Q_i}$. Each later
row has a modulus dividing that of the earlier row. The layout
determines $m$ before the choice of $d_*$ and of coefficients depending
on $Q$. Write $g=r_0$. In the forward construction the entries
will take the indicated values. In the reverse implication each
of the imposed equations will follow from the tests of
Section~\ref{ib:sec:readouts}.
\subsection{Linear equations and reciprocals}
Row zero is the main row. Some rows are called direct entries $y_i=r_i$, with $y_0=g$.
For selected direct entries, including $g$, we introduce a separate
row with value $q_i$ and impose $y_iq_i=s$. We call $q_i$ the reciprocal
entry of $y_i$. The subscript identifies its divisor, independently of the position of the reciprocal row. All entries and $s$ are odd, so $y_iq_i=s$ gives
$q_i=s/y_i$ even when $s<0$.
We use homogeneous linear equations with integral coefficients in
at most three positions, all direct or all reciprocal. A specified
collection of the direct entries, called the main part of the table,
is subject to $g\mid y_i$. We call $y_i/g$ the normalized value.
A linear equation in such values and $1$ denotes the homogeneous
equation obtained by multiplying by $g$. In particular $1$ stands
for the entry $g$.

Let $M>4$ be a positive multiple of $2Q$. For each argument $Z$ of $F$ introduce
normalized values $R_Z,X_Z$. If $i$ is the row of $R_Z$, require
\[
 Q_i(X_Z-1)=M(R_Z-1).
\]
Since $gR_Z\equiv g\equiv1\pmod{Q_i}$ and $g$ is odd, this defines
an integer $Z=(R_Z-1)/Q_i$ and forces $X_Z=1+MZ$.
Conversely, for $Z\in\Z$ take $R_Z=1+Q_i Z$ and $X_Z=1+MZ$.
The entry for $R_Z$ requires no reciprocal.

For a scale $G$ and input $Y$ in actual row values, impose
\begin{equation}\label{ib:table-square}
 U=Y-MG,\qquad V=Y+MG,\qquad B'=W'+M^2G,\qquad
 q_U-q_V=2M q_{W'} .
\end{equation}
Here subscripts name the entries whose reciprocals are used. Cancelling
$s$ and multiplying by $UVW'$ gives $(V-U)W'=2MUV$, hence
$GW'=Y^2-M^2G^2$ and $GB'=Y^2$. The identities reverse whenever
$U,V,W'$ are nonzero and their reciprocal entries exist.

In the main part take $G=g$. Starting with the $X_Z$, compute each
monomial of degree from two to $\deg F$ by multiplying two monomials of
positive degree. To multiply normalized values $p,q$, form
$w=(p+q)/2$, take the three squares of $p,q,w$ by
\eqref{ib:table-square}, and use
\[
 2b=p^2+q^2,\qquad z=2w^2-b.
\]
Then $2z=(p+q)^2-p^2-q^2=2pq$. All equations have at most three
positions. If $p,q$ are $1$ modulo
$M$, then $w$ is $1$ modulo $M/2$, the first two squares are $1$
modulo $2M$, and $w^2,b,pq$ are $1$ modulo $M$. These congruences
follow by expanding the squares and using $4\mid M$. Thus the
same rule applies to every successive multiplication.

Write $e_F=\deg F$ and expand
\[
 M^{e_F}F\left(\left(\frac{X_{Z_i}-1}{M}\right)_{1\le i\le d}\right)
   =\sum_{j=1}^{J_F} a_j\mu_j .
\]
The coefficients $a_j$ are integers. The list includes the constant
monomial and every monomial of degree at most $e_F$, including those
with zero coefficient. Set $S_0=1$ and impose
\[
 A_j=1+a_j(\mu_j-1),\qquad
 2C_j=S_{j-1}+A_j,\qquad 2C_j=S_j+1,\qquad
 S_{J_F}=1-\sum_{j=1}^{J_F}a_j.
\]
Indeed $S_j-S_{j-1}=a_j(\mu_j-1)$, so the last equation is
equivalent to $F(Z_1,\ldots,Z_d)=0$. Setting all $X_Z=1$ in the expansion gives
$\sum_j a_j=M^{e_F}F(0)$, divisible by $M$ since $e_F\ge1$. All $A_j,S_j$ are $1$ modulo $M$
and all $C_j$ are $1$ modulo $M/2$.

\subsection{Input and boundary rows}
Write $v_1=X_{Z_1}$ and $Y_1=gv_1$. The input equality $Z_1=a$ is
\begin{equation}\label{ib:table-input}
 v_1-1=Ma.
\end{equation}
We prepare two boundary rows to turn a divisibility into this equality.

Take the square at $(G,Y)=(g,Y_1)$ in the main part, with output $B'_0$.
Use the two shifted entries $g\pm M$, obtained by affine equations,
and two further squares at $(g\pm M,Y_\pm)$ with outputs $B'_\pm$.
The main part consists of the direct entries in the normalized
computation, including $U,V,W',B'$ for every square at scale $g$.
The shifted scales, their squares and the auxiliary entries
$b_1,t_\pm$ below lie outside it. The divisors for reciprocal rows
are exactly $g$ and the entries $U,V,W'$ of each square, including
the shifted ones.
Impose
\[
 Y_++Y_-=2Y_1,\qquad B'_++B'_-=2B'_0,\qquad
 2b_1=g+Y_1,\qquad 2b_1=Y_++t_-,\qquad
 2b_1=Y_-+t_+.
\]
With $z=Y_+-Y_1$, the square relations and the first two equations give
\[
 0=\frac{(Y_1+z)^2}{g+M}+\frac{(Y_1-z)^2}{g-M}-\frac{2Y_1^2}{g}
   =\frac{2(gz-MY_1)^2}{g(g^2-M^2)} .
\]
All three scales are odd. Thus $z=Mv_1$, and the entries are
\[
 Y_\pm=(g\pm M)v_1,\qquad
 B'_\pm=(g\pm M)v_1^2,\qquad
 b_1=g(1+v_1)/2,\qquad t_\pm=g\pm Mv_1 .
\]
These values satisfy the displayed linear equations for either sign
of $g$. For each $t_\pm$ introduce one boundary row with value
\begin{equation}\label{ib:table-edge}
 r^{\rm edge}_{\pm}=2+(s-1)/2-t_\pm.
\end{equation}
It is used only as a target.

For fixed data, every direct entry just constructed has the form
\begin{equation}\label{ib:table-shifts}
 y_j=(g+d')w_j,\qquad
 d'\in\mathcal D=\{0,\pm M,\pm Mv_1\}.
\end{equation}
Here $w_j$ is independent of $g$ and is $1$ modulo $Q_j$. For the
main part this follows from the congruences above, including the
individual modulus for $R_Z$. In a shifted square the values of
$U,V,W'$ are the scale times $v_1-M,v_1+M,v_1^2-M^2$,
respectively. The same formulas with the corresponding normalized
input hold in every main square. Consequently, at entries requiring
reciprocals, the factors $w_j$ are $1$ or
\begin{equation}\label{ib:table-factors}
 p-M,\qquad p+M,\qquad p^2-M^2,
\end{equation}
where $p$ is a positive-degree monomial in the $X_Z$ or the
average of two such monomials. They are all $1$ modulo $M/2$,
hence nonzero. In particular $g\equiv1\pmod Q$ gives the required
congruences for direct entries and \eqref{ib:table-edge}.

\subsection{Centers and additional rows}
Treat each homogeneous linear equation as having three positions,
padding by $g$ or $q_0$ with coefficient zero. Repeated entries keep separate positions, coefficients and centers. For each direct position
$y_i$ create a center row with entry $1+b y_i$. For each reciprocal
position $q_i$ create two centers with entries $1+b y_i,1+2b y_i$.
A center with row number $j$ and value $e$ receives a partner row
of value $r$ with $er=\tau_j$.
Choose the positive gains $b$ divisible by $Q$ and by every $2^j$
for $0\le j<m$. Each gain exceeds $2$ plus the sum of the absolute
coefficients of its equation. The valuations at $2$ of all gains,
counting the doubled gains, are pairwise distinct. Indeed,
number the positions by $k=1,2,\ldots$ and take $b=4^k B_0$ for
a sufficiently divisible and sufficiently large common $B_0$.
By \eqref{ib:table-shifts} each center is $1+c(g+d')$ where $c$ is
the gain times an odd $w_i$, so the valuations at $2$ of the $c$
are also distinct.

We specify the remaining rows needed to test these equations.
An ordinary affine request has the form $r_j=b r_i+c'$ with
$b+c'\equiv1\pmod Q$, now allowing any integral slope. A product request has
the form $r_i r_j=1+b(s-1)$, with $b=1$ for a reciprocal and
$b=2^i$ for a center in row $i$. In particular the centers themselves
are obtained by affine requests.
For later tests we shall need integral linear combinations of
the $D_{r_i}$. To obtain $D_2D_{kr+b}$ and $D_2T_{kr+b}$ for a row
value $r$ and fixed integers $k,b$, reserve two rows
$w=1+k(r-1)$ and $2-w$. Put $j=k+b-1$, so that $kr+b=w+j$. By the addition laws,
\[
 D_2T_w=D_{2-w}+T_2D_w,\qquad
 \begin{pmatrix}D_2D_{kr+b}\\D_2T_{kr+b}\end{pmatrix}
 =
 \begin{pmatrix}T_j&D_j\\\Delta D_j&T_j\end{pmatrix}
 \begin{pmatrix}D_2D_w\\D_{2-w}+T_2D_w\end{pmatrix}.
\]
Reserve such pairs for the two other positions and the center
itself in each center test, and for $g$ and $y_i$ in each test
of $g\mid y_i$ with $i>0$ in the main part. For the input reserve the pair
$3g-2,4-3g$. Indeed $D_{3g}=D_{4-3g}+2T_2D_{3g-2}$ by the same
addition laws. The number of these rows is independent of the values
of $k,b$.
For each product request include the reflection of its second factor,
so that $D_2T_{r_j}$ is available. All reflections used here or in
the preceding pairs are ordinary affine requests. For each row serving
as the source of an affine request, including a boundary request, or
as the first factor of a product, allocate one copy. Each such test
will use both the source and its copy, with a separate modulus for each
use. Copies are tested directly for equality to the source.

List the direct entries first, followed by reciprocals, centers and
their partners, boundary rows, the rows for the linear combinations,
any remaining reflections and finally the copies. Each partner follows
its divisor. Each new affine value follows the source from which it
is formed. As $s,\tau_i$ are $1$ modulo $Q$, division by a divisor
congruent to $1$ modulo its row modulus gives a quotient congruent to
$1$ modulo the later modulus. The stated affine constructions and copies
also preserve the required residues, including the boundary rows since
$2Q\mid \xi$. Every linear relation is kept even if a coefficient
vanishes. Thus the number of rows depends only on the number of arguments
and degree of $F$.

\section{The two Pell sequences}\label{ib:sec:bases}

\subsection{Moduli}
For each modulus $M_\nu$ below, we shall specify a measurement
$\mathcal L_\nu=\sum_i w_{i\nu}D_{r_i}$. The weights are integral
polynomials in the coordinates $R,H$ defined below and in $a$, of
degree at most one in $a$. Use a new depth $f\ge2$ for every half-trace
in this list.
\begin{enumerate}
\item On every row $i$ take a half-trace $K=T_{2^f\tau_i}$ for
its sign. On each copy take another half-trace for equality with
its source. For each affine or product request use one further
half-trace on its source and one on the copy. Only those used for
products are called product moduli.
\item At each center take $D_{\tau_i}^2$. On row zero take
$T_{2^fs}^2$ once for each divisibility $g\mid y_j$ in the main
part with $j>0$, and $D_s^4$ once for the input.
\end{enumerate}
An indicated power counts as one modulus. For a product modulus put
$m_\nu=\widetilde K=K/k_f$, with $k_f=T_{2^f}$.
For all other measurements put $m_\nu=M_\nu$.
Section~\ref{ib:sec:readouts} gives the full list of measurements.
A sign, copy or affine test reads one second coordinate. A product
test reads $D_{2-r_j}+T_2D_{r_j}$, using the row reserved for the
reflection of $r_j$. It becomes $D_2T_{r_j}$ once the affine tests
have recovered the reflection. The same convention applies to all
reserved rows. A center or divisibility test uses linear combinations
of the reserved coordinates with coefficients involving $D_{\tau_i}$
or $T_{2^fs}$. The input test alone involves $a$.

Put $\mathcal M=\prod_\nu M_\nu$. Assign size $2^i$ to $D_{\tau_i}$
and $2^{f+i}$ to $T_{2^f\tau_i}$, adding sizes for products with
multiplicity. Let $b_*$ be the size of $\mathcal M$. Put
\[
 J=b_*+1,\qquad G_0=2J+4,\qquad K_*=J+1+(m-1)G_0.
\]
Choose $d_*$ at least two greater than every depth used so far,
so large that $\kappa=2^{d_*+m-1}>2J+3K_*+4$. Set
\[
 L_i=2^{d_i}|\tau_i|,\qquad N_i=T_{L_i},\qquad B=\prod_i N_i .
\]
These primary half-traces each have size $\kappa$.
Choose $a_0\equiv9\bmod36$, $a_0\equiv1\bmod Q$ with
$\lambda>2^{4m+14}$. The two residues agree modulo $4$.
Take $C$ a positive multiple of $2Q$, $2\Delta$ and all nonzero
differences $2^i-2^j$ of row slopes.

\subsection{The slow sequence}
Choose a rational coordinate $U$ and a rational root $Y$ satisfying
\begin{equation}\label{ib:slow}
 Y^2=1+\Delta U^2,\qquad \mathcal Z=Y+\omega U,\qquad
 z=R+\omega H=\mathcal Z^C .
\end{equation}
The row values $Y_1,Y_\pm$ are indexed separately. In polynomial
formulas $T_{\tau_i},D_{\tau_i}$ denote the two coefficients of
$\lambda z^{2^i}$. Compute multiples of the index by taking powers.
In particular $N_i=T_{2^{d_i}\tau_i}$ by evenness of half-traces.
These formulas make sense for every rational solution of
\eqref{ib:slow}.

Fix a positive integer $V_*$ as specified below. If $U\in V_*\Z$
and $Y$ is integral, Lemma~\ref{ib:pell} gives
$\mathcal Z=\pm\lambda^j$ for some $j\in\Z$. Thus $\xi=Cj$,
$R=T_\xi$ and $H=D_\xi$ since $C$ is even. A common prime of two
distinct $\tau_i$ would divide the corresponding slope difference,
hence $C$, where each $\tau_i$ is $1$ modulo that prime. Similarly
$\gcd(\tau_i,2\Delta)=1$. The second coordinates of distinct parents
are therefore coprime by Lemma~\ref{ib:pell}. They are also coprime
to every half-trace since their indices are odd. The half-traces
have distinct depths and so are pairwise coprime. Consequently
$B$ and all $M_\nu$ are pairwise coprime odd positive integers,
each coprime to $2\Delta$.

At a product modulus the quotient $\widetilde K$ is integral since
$\tau_i$ is odd and raising $\lambda^{2^{f+1}}\equiv-1\pmod{k_f}$ to the power $\tau_i$ gives $k_f\mid K$.
For any fixed positive integer $b$ we can ensure
\begin{equation}\label{ib:strip}
 \widetilde K\equiv1\pmod b
\end{equation}
by taking $k_f b\mid V_*$. Indeed $\mathcal Z^2\equiv1\bmod V_*$,
so $z\equiv1\bmod V_*$ since $C$ is even, and taking powers of $\lambda z^{2^i}$
gives $K\equiv k_f\bmod V_*$.

\subsection{Interpolation}
For each row form
\[
 P_i^{\rm raw}=N_i\sum_\nu w_{i\nu}\prod_{\mu\ne\nu}M_\mu .
\]
We need this polynomial modulo \(\mathcal M\), with much smaller growth as \(|\xi|\) increases. Work first with a formal invertible \(z\) over
\(\Z[\omega,1/(2\Delta)][a]\), setting \(R=(z+z^{-1})/2,\ H=(z-z^{-1})/(2\omega)\).
An elementary factor \(D_\tau\) or \(T_{2^f\tau}\) of size \(d\) in \(\mathcal M\) has exponents \(\pm d\) and both outer coefficients are units, being signed products of powers of \(\lambda,2,\omega\) and their inverses.
Thus \(z^{b_*}\mathcal M\) has degree \(2b_*\) with invertible constant and leading coefficients. Reduce \(z^{b_*}P_i^{\rm raw}\) modulo this polynomial to exponents \(0,\ldots,2b_*-1\), clearing negative exponents first with the constant term. Divide the remainder by \(z^{b_*}\).
The resulting Laurent polynomial differs from \(P_i^{\rm raw}\) by a multiple of \(\mathcal M\).

In this subsection and the next, polynomial congruences in \(R,H\) hold after the Laurent substitution above, so \(R^2-\Delta H^2=1\).
Average the remainder identity with its image under the simultaneous substitutions \(\omega\mapsto-\omega,\ z\mapsto z^{-1}\). These fix \(R,H\) and both original polynomials. Every invariant Laurent polynomial supported on \([-d,d]\) lies in \(\Z[1/(2\Delta)][a,R,H]\) with degree at most \(d\) in \(R,H\). Indeed, pair opposite powers and expand \(z^{\pm j}=(R\pm\omega H)^j\), so the odd powers of \(\omega\) cancel.
Clear the denominators of both the averaged remainder and the quotient with a common positive integer \(C_*\) supported on primes dividing \(2\Delta\). We obtain integral polynomials \(P_i\) of degree at most \(b_*\) in \(R,H\), of degree at most one in \(a\), satisfying
\[
 P_i\equiv C_*P_i^{\rm raw}\pmod{\mathcal M}.
\]
For a positive integer $D_{\rm amp}$ chosen below and a rational coordinate $x$ set
\begin{align}
 D(a)&=8a_0D_{\rm amp}(1+Ma),\qquad X=1+Qx,\notag\\
 V_i&=P_i+2^{i+1}D(a)\mathcal M R,\label{ib:weight}\\
 S&=\sum_i V_i(B/N_i),\qquad
 F_\nu=C_*B\prod_{\mu\ne\nu}M_\mu.\notag
\end{align}
Here $B/N_i$ means the product of the other factors. On integral slow
solutions $F_\nu$ is a unit modulo $m_\nu$ by the coprimalities above.
For any row values,
\begin{equation}\label{ib:interpol}
 E_0:=\sum_i V_i(B/N_i)D_{r_i}
 \equiv F_\nu\mathcal L_\nu\pmod{m_\nu}.
\end{equation}
Indeed the added term in \eqref{ib:weight} contains $\mathcal M$
and every summand of $P_i^{\rm raw}$ except that indexed by $\nu$
contains $M_\nu$.

\subsection{The fast sequence}
Use a rational coordinate $E$. At each product modulus $K=M_\nu$
we want a fast base congruent to $T_{r_j}$ modulo $\widetilde K$
when $E=E_0$ and the reflection of the second factor $r_j$ is correct.
Put
\[
 G_K=Q B\prod_{\mu\ne\nu}M_\mu.
\]
We construct polynomials \(I_K,J_K\) with fixed rational denominators and integral values on the integral slow solutions such that
\begin{equation}\label{ib:inverse}
 I_KD_2F_\nu\equiv J_K G_K\equiv1\pmod{\widetilde K}.
\end{equation}

Over \(\Q(\omega)[z,z^{-1}]\), \(K\) is coprime to \(B\prod_{\mu\ne\nu}M_\mu\).
To see this, a common nonunit factor would yield a common zero in a field extension. Indeed, after removing powers of \(z\), take any irreducible factor of a common divisor and reduce modulo that factor. Division with remainder gives inverses of all nonzero classes by the Euclidean algorithm. At a zero, the parent unit \(\lambda z^{2^i}\) has finite order. Distinct slopes would force a nonzero power of \(\lambda\) to have finite order by eliminating \(z\), contrary to \(\lambda>1\).
For the same slope a zero of a second coordinate requires the parent to have square one, and a zero of a half-trace of depth \(f\) requires order exactly \(2^{f+2}\). These requirements are incompatible for distinct types or depths.

Polynomial division and back substitution now give a linear combination of the two coprime Laurent polynomials equal to \(1\). Average and clear denominators as above. Since \(D_2F_\nu,G_K\) differ from the second polynomial only by fixed integer factors, we obtain integer polynomials \(I^*_K,J^*_K\) in \(R,H\) and a positive integer \(\delta_K\) with
\[
 I^*_K D_2 F_\nu\equiv J^*_K G_K\equiv\delta_K\pmod K.
\]
Include \(\delta_K\) in \eqref{ib:strip} and set
\[
 (I_K,J_K)=\frac{1-\widetilde K}{\delta_K}(I^*_K,J^*_K).
\]
By \eqref{ib:strip}, \(t_K=(1-\widetilde K)/\delta_K\) is integral
whenever \(U\in V_*\Z\) and \(Y\in\Z\).
Thus \(I_KD_2F_\nu\equiv t_K\delta_K=1-\widetilde K\equiv1\pmod{\widetilde K}\), and similarly for \(J_KG_K\). This proves \eqref{ib:inverse}.
Define $A_1,A_2\in\Q[U,Y]$ by
\[
 A_1+A_2E=a_0+\sum_K G_KJ_K(I_K E-a_0).
\]
Here $K$ ranges over the product moduli. These two polynomials are
independent of the input $a$, since $C_*$ clears numerical denominators
with $a$ still an indeterminate. Put $D_{\rm all}=QB\mathcal M$ and
require $D_{\rm all}\ne0$. Choose $z_0\in\Z[U]$ with
$z_0>4(2+|A_1|+|A_2|)$ on both real branches of \eqref{ib:slow}.
We may take a sufficiently large integer multiple of $(1+U^2)^{h_0}$
with $h_0$ arbitrarily large since $|Y|\le1+\sqrt\Delta |U|$. For an
even integer $k\ge8$ set
\begin{equation}\label{two:base}
 A=A_1+A_2E+(D_{\rm all}z_0)^k+(D_{\rm all}E)^k .
\end{equation}
We will choose the degree of $z_0$ and $k$ in Section~\ref{two:sec}.
If $U\in V_*\Z$ and $Y,E$ are integral, then $A_1,A_2,A$ are integral
and
\begin{align}
 A&\equiv1\pmod Q,\qquad A\equiv a_0\pmod{N_i},\notag\\
 A&\equiv\begin{cases}
 I_K E&\text{at a product modulus }K=M_\nu,\\
 a_0&\text{otherwise}
 \end{cases}\pmod{m_\nu}.
 \label{two:residues}
\end{align}
This follows since $Q B\mid G_K$, each $G_K$ contains every
other measurement modulus, and $G_K J_K\equiv1\bmod\widetilde K$.
In particular $A_2\equiv I_K\bmod\widetilde K$ is a unit already
under the slow integrality conditions by \eqref{ib:inverse}.
With $Z_0=\max(z_0,|E|)>8$ the two powers sum to at least
$|D_{\rm all}|^k Z_0^k$, whereas $|A_1|+|A_2E|+2<Z_0^2$.
Hence $A>1$ and $A>(|D_{\rm all}|^k-1)Z_0^2$.

The fast equations are
\begin{equation}\label{two:fast}
 W^2=1+(A^2-1)X^2,\qquad w^2=(W+1)/(A+1).
\end{equation}
When $x,W$ are also integers, $X=1+Qx\ne0$, so $|W|>1$.
The second equation forces $W>0$. By Lemma~\ref{ib:pell},
$W=T_n(A)$ and $X=D_n(A)$ for some $n\in\Z$.
The recurrence at a base congruent to one gives $D_n(A)\equiv n\bmod Q$
by induction in both directions. Thus $n\equiv1\bmod Q$ and
$X\equiv D_n\bmod N_i$ by \eqref{two:residues}.
Conversely for $n=2q+1$, the addition laws give
\[
 (T_{q+1}(A)+T_q(A))^2=(A+1)(T_n(A)+1).
\]
Indeed the two squares on the left sum to
$1+(T_{2q+2}(A)+T_{2q}(A))/2=1+AT_n(A)$ and the cross term is
$T_n(A)+A$. Hence $w=(T_{q+1}(A)+T_q(A))/(A+1)$ is rational.
\section{A short interval for all the indices}\label{ib:sec:window}

Throughout this section let $a\in\N$, $U\in V_*\Z$ and $Y\in\Z$
satisfy $Y^2=1+\Delta U^2$. Thus $R=T_\xi$ and $H=D_\xi$.
Put $v=|\xi|$, $R_{\min}=C_0D(a)^8$, where the positive integer
$C_0$ is chosen in Lemma~\ref{ib:window}. For row values $r_i$ let
$\rho=\max_i |r_i|$ and use $E_0$ of \eqref{ib:interpol}.
Consider the sign of
\begin{equation}\label{ib:window-sign}
 \mathfrak A=(R-R_{\min})B^2-16E^2R^{2(\kappa-J)} .
\end{equation}

\begin{lem}\label{ib:window}
There are positive integers $C_{\rm out},C_{\rm in}$ depending only on
the row layout, the depths and $a_0$ with the following properties.
For any fixed positive integer $D_{\rm amp}$ and fixed measurement coefficients, take the integer $C_0$
sufficiently large, independently of $a\in\N$. All $V_i$ are
positive when $R\ge R_{\min}$.
\begin{enumerate}
\item Suppose $X,n\in\Z$, $n\equiv1\pmod8$ and
$X\equiv D_n\pmod{N_i}$ for every $i$.
Let $t_i$ represent $n$ modulo $2L_i$ in
$[-L_i,L_i)$ and put
\[
 \varepsilon_i=(-1)^{(n-t_i)/(2L_i)},\qquad
 r_i=\varepsilon_i t_i,\qquad
 \ell_0=\sum_i V_i\frac{X-D_{r_i}}{N_i}.
\]
Then $\ell_0\in\Z$. If $\ell=(SX-E)/B\in\Z$, then
\begin{equation}\label{ib:window-out}
 \mathfrak A\ge0\quad\Longrightarrow\quad
 \ell=\ell_0,\quad E=E_0,\quad
 \rho\le v/2+C_{\rm out}-\log_\lambda D(a).
\end{equation}
\item For any prescribed odd integers $r_i$ satisfying
\begin{equation}\label{ib:window-in}
 R\ge2R_{\min},\qquad
 \rho\le v/2-C_{\rm in}-\log_\lambda D(a),
\end{equation}
one has $|E_0|\le B$ and
$(R-R_{\min})B^2-16E_0^2R^{2(\kappa-J)}>0$.
These assertions hold before choosing $n,X,\ell$.
\end{enumerate}
\end{lem}

\begin{proof}
Since $n$ is odd and $L_i$ is even, $0<|t_i|<L_i$.
From $\lambda^{2L_i}\equiv-1\pmod{N_i}$ we get
$D_n\equiv\varepsilon_i D_{t_i}=D_{r_i}\pmod{N_i}$.
Thus $N_i$ divides $X-D_{r_i}$, giving integrality.
Set $Y_*=E_0/B$. In part (1), putting $k=\ell-\ell_0$ gives
$E/B=Y_*-k$. Hence $\mathfrak A\ge0$ implies $R\ge R_{\min}$ and
\begin{equation}\label{ib:window-distance}
 |Y_*-k|\le\tfrac14 R^{J-\kappa+1/2}\sqrt{1-R_{\min}/R}.
\end{equation}

\smallskip\noindent\textit{Bounds for the sums.}
In both parts $R\ge R_{\min}$, so
$D(a)\le R^{1/8}$ and $\lambda^v/2\le R\le\lambda^v$.
By increasing $C_0$ we make $v$ arbitrarily large.
For either fixed sign $\epsilon$ of $\xi$ the limit
$\gamma_\epsilon=\lim_{v\to\infty}\mathcal M/R^{b_*}$ exists
and is positive. Indeed each half-trace of size $d$ has leading term
$\lambda^{dv+\epsilon 2^f}/2$, and each second coordinate of size
$d$ has leading term $\epsilon\lambda^{dv+\epsilon}/(2\omega)$,
occurring to an even power. Write $\gamma=\gamma_\epsilon$ and
$\mathcal S=\gamma D(a)R^J$. Then
\[
 V_i/\mathcal S=2^{i+1}+o(1).
\]
This holds uniformly in $a$ since $|P_i|\ll(1+a)R^{b_*}$,
$D(a)\ge1+a$ and $b_*<J$. Take $v$ so large that the sum of the
absolute errors is below $1/4$. Each $V_i$ is then positive.
For any nonempty subset of rows, signs $\eta_i\in\{1,-1\}$
and integers $w_i$ with maximum $w$, we obtain
\begin{equation}\label{ib:window-sums}
 \tfrac12 \mathcal S\lambda^w
 \le\left|\sum_i\eta_i V_i\lambda^{w_i}
                      \beta_i\right|
 \le 2^{2m+2} \mathcal S\lambda^w
 \qquad (1-2\lambda^{-2}\le\beta_i\le1).
\end{equation}
In fact, after division by $\mathcal S\lambda^w$, the signed sum of the powers
of two at $w_i=w$ has absolute value at least $2$, as the largest
exceeds the sum of all smaller ones by at least $2$. The total error
from the coefficients, lower exponents and factors $\beta_i$ is at most
$1/4+2^{2m+1}(\lambda^{-1}+2\lambda^{-2})<1$. This also gives the upper bound.

In part (2), $|r_i|<L_i$ since $L_i\ge \kappa v-2^{d_0}$
and $v$ is large. Thus $0<|r_i|<L_i$ in both parts. Put
$f_i=L_i-|r_i|$ and $f_{\min}=\min_i f_i$.
The exact expression is
\begin{equation}\label{ib:window-fold}
 Y_*=\frac1\omega\sum_i
 \operatorname{sgn}(r_i)V_i\lambda^{-f_i}\beta_i,
 \qquad
 \beta_i=\frac{1-\lambda^{-2|r_i|}}{1+\lambda^{-2L_i}} .
\end{equation}
Indeed $D_r=(\lambda^r-\lambda^{-r})/(2\omega)$ and
$N_i=(\lambda^{L_i}+\lambda^{-L_i})/2$.
Here $0\le1-\beta_i\le2\lambda^{-2|r_i|}$.

\smallskip\noindent\textit{Exclusion of nonzero integers.}
Suppose $k\ne0$ in \eqref{ib:window-distance}. Then
$|Y_*|\ge3/4$ and $|k|\le2|Y_*|$. By \eqref{ib:window-sums} and
\eqref{ib:window-fold},
$|Y_*|\le 2^{2m+2}\mathcal S\lambda^{-f_{\min}}/\omega$.
Since $\mathcal S\le\gamma\lambda^{(J+1/8)v}$, this implies
$f_{\min}\le(J+1)v$ for large $v$. Order the $f_i$ increasingly
and take the initial group up to the first consecutive gap exceeding
$G_0v$, taking all rows if there is no such gap. The largest value
$f_*$ in the group is at most
$(J+1+(m-1)G_0)v=K_*v$. Let $T'$ be the sum in
\eqref{ib:window-fold} over this group, with $\beta_i=1$ and the
factor $1/\omega$ retained.

Conjugation $\omega\mapsto-\omega$ fixes the evaluated integers
$V_i$ and sends $\lambda$ to $\lambda^{-1}$. Thus
\[
 \frac{\mathcal S\lambda^{f_*}}{2\omega}\le|\overline{T'}|
 \le\frac{2^{2m+2}\mathcal S\lambda^{f_*}}{\omega},\qquad
 \frac{|k|}{|\overline{T'}|}\le 2^{2m+4}\lambda^{-f_{\min}-f_*}<1 .
\]
Consequently $\omega(T'-k)$ is a nonzero element $b+c\omega$ of
$\Z[\omega]$. The integer $b^2-\Delta c^2$ is nonzero, so
$\Delta|T'-k||\overline{T'}-k|\ge1$. The upper bound just proved yields
\begin{equation}\label{ib:window-lower}
 |T'-k|\gg D(a)^{-1}\lambda^{-Jv-f_*}.
\end{equation}

Every omitted term has $f_i>f_*+G_0v$, so their sum in absolute
value is $O(D(a)\lambda^{Jv-f_*-G_0v})$. In the initial group,
$|L_i-\kappa v|\le 2^{d_0}$ gives
$|r_i|\ge(\kappa-K_*)v-2^{d_0}$.
The error from replacing its $\beta_i$ by $1$ is therefore
$O(D(a)\lambda^{(J-2\kappa+2K_*)v})$.
Divide these two estimates and \eqref{ib:window-distance} by
$D(a)^{-1}\lambda^{-Jv-f_*}$. Using $D(a)\le\lambda^{v/8}$
and $f_*\le K_*v$, the respective exponents of $\lambda^v$ in the
three upper bounds are at most
\[
 2J+\tfrac14-G_0,\qquad
 2J+\tfrac14-2\kappa+3K_*,\qquad
 -\kappa+2J+K_*+\tfrac58 .
\]
All are negative by $G_0=2J+4$ and $\kappa>2J+3K_*+4$.
The triangle inequality now contradicts \eqref{ib:window-lower} for
large $v$. This proves $k=0$.

\smallskip\noindent\textit{The two cutoffs.}
Since $|f_{\min}-(\kappa v-\rho)|\le 2^{d_0}$,
\eqref{ib:window-sums} and \eqref{ib:window-fold} give
\[
 c_-D(a)R^{J-\kappa}\lambda^\rho\le |Y_*|
 \le c_+D(a)R^{J-\kappa}\lambda^\rho,
 \qquad
 c_-=\frac{\gamma\lambda^{-2^{d_0}}}{2^{\kappa+1}\omega},
 \quad c_+=\frac{2^{2m+2}\gamma\lambda^{2^{d_0}}}{\omega}.
\]
Here $2^{-\kappa}\le R^\kappa\lambda^{-\kappa v}\le1$.
Choose $C_{\rm out},C_{\rm in}$ so that for both signs
$4c_-\lambda^{C_{\rm out}}>1$ and $8c_+\lambda^{-C_{\rm in}}<1$.
With $k=0$, \eqref{ib:window-distance} implies
$4c_-D(a)\lambda^\rho\le\sqrt R\le\lambda^{v/2}$, giving
\eqref{ib:window-out}. Under \eqref{ib:window-in},
\[
 |Y_*|\le c_+R^{J-\kappa}\lambda^{v/2-C_{\rm in}}
 < \frac{R^{J-\kappa+1/2}}{4\sqrt2}
 \le \tfrac14 R^{J-\kappa+1/2}\sqrt{1-R_{\min}/R}.
\]
The last expression is less than one, proving both claims of part (2).
The constants $c_\pm$ use only the fixed leading terms. Thus $D_{\rm amp}$
can be chosen after the cutoffs. All lower bounds on $v$ then hold
by increasing $C_0$, since $R\le\lambda^v$ and $R\ge C_0$.
\end{proof}
\section{Recovering the row equations}\label{ib:sec:readouts}

We give one fraction per measurement modulus, to be required integral.
Here $4L_i=Q_i|\tau_i|$. We consider integral slow and fast solutions
with $U\in V_*\Z$, $W=T_n(A)>0$, $X=D_n(A)=Qx+1$ and the congruences
\eqref{two:residues}. Thus $n\equiv1\pmod Q$.
By \eqref{ib:interpol} when $E=E_0$,
\[
 E\equiv F_\nu\mathcal L_\nu\pmod{m_\nu},
 \qquad \gcd(F_\nu,m_\nu)=1 .
\]
In the reverse direction we use \eqref{ib:window-out}. In the forward
direction we prescribe the short indices in \eqref{ib:window-in} and take
$E=E_0$. Increasing $C_0$ ensures that $|\xi|$ exceeds the finitely many
thresholds below. All coefficients of the row equations are fixed.

\subsection{Signs and copies}
On an ordinary half-trace modulus the fast base is $a_0$ modulo the
denominator, whence $X\equiv D_n$ and $W\equiv T_n$ there by the
recurrences. For the orientation of row $i$ take
\[
 \mathcal L_\nu=D_{r_i},\qquad
 \frac{F_\nu X-E}{K}.
\]
Since $f+2\le d_i$, the period $2^{f+2}|\tau_i|$ of $\lambda$ modulo
$K$ divides $2L_i$. Thus $D_n\equiv D_{t_i}=\varepsilon_iD_{r_i}$
modulo $K$, in the notation of Lemma~\ref{ib:window}.
The fraction forces $\varepsilon_i=1$. Indeed $r_i$ is odd and
$2|D_{r_i}|<K$, since $|r_i|\le |\xi|/2+C_{\rm out}$,
$|\tau_i|\ge |\xi|-1$ and
$K\ge\lambda^{2^f|\tau_i|}/2$. We obtain
\begin{equation}\label{ib:rowperiod}
 n\equiv r_i\pmod{4L_i},\qquad r_i\equiv1\pmod{Q_i}.
\end{equation}
Conversely, \eqref{ib:rowperiod} and $|r_i|<L_i$ give the prescribed
representative and sign. On a separate ordinary modulus of a copy row
use the same fraction with $\mathcal L_\nu$ equal to the second coordinate of the original row. By \eqref{ib:rowperiod} this compares the two
second coordinates modulo $K$. Their difference is smaller
than $K$ in absolute value by the same bounds.
The sequence $D_j$ is strictly increasing on $\Z$, so the row values agree.
\subsection{Affine equations}
Write an affine request as $r_j=b r_i+c$, where $b+c\equiv1\bmod Q$.
Use an ordinary modulus on row $i$ and one on its copy.
Expand formally in the basis $1,\omega$ before substitution and write $[p+\omega q]_2=q$. Put
\[
 P_{b,c}(w)=\big[\lambda^c(w+\omega X)^{[b]}\big]_2,\qquad
 (w+\omega X)^{[b]}=
 \begin{cases}
 (w+\omega X)^b& b\ge0,\\
 (w-\omega X)^{-b}& b<0 .
 \end{cases}
\]
Use the same formula when $c=2+(s-1)/2$ in a boundary request,
with $\lambda^c=\lambda^2\mathcal Z^{C/2}$ since $C/2$ is even.
For each of the two moduli take
\begin{equation}\label{ib:affine-fraction}
 \mathcal L_\nu=D_{r_j},\qquad \frac{F_\nu P_{b,c}(W)-E}{K}.
\end{equation}
Here $W+\omega X\equiv\lambda^{r_i}\bmod K$ by \eqref{ib:rowperiod}
and equality of the copy and the source. Hence the second coefficient
of $\lambda^c(W+\omega X)^{[b]}$ reduces to $D_{b r_i+c}$ even when
$b<0$, since $\lambda^{-r_i}$ is the conjugate of $\lambda^{r_i}$.
By \eqref{ib:interpol} and invertibility of $F_\nu$ the test therefore
implies that $K$ divides $D_p-D_{r_j}$,
where $p=b r_i+c$. Since $p,r_j\equiv1\bmod4$, the half-trace in
\[
 D_p-D_{r_j}=2T_{(p+r_j)/2}D_{(p-r_j)/2}
\]
has odd index and is coprime to $K$ by the order calculation in
Section~\ref{ib:sec:pell}. It follows that $K\mid D_{(p-r_j)/2}$.
If $v$ is odd and positive, then for every $w\in\Z$
\begin{equation}\label{ib:tracegcd}
 \gcd(T_{2^fv},D_w)\mid T_{2^f\gcd(v,w)} .
\end{equation}
For $w=0$ this is equality. If $2^{f+1}\nmid w$, a common prime
would give an order with $2$-part $2^{f+2}$ dividing $2w$. Otherwise
write $w=2^{f+1}w'$. Modulo the common divisor one has
$\lambda^{2^{f+1}v}=-1$ and $\lambda^{2^{f+2}w'}=1$. Write
$\gcd(v,w)=Av+2Bw'$ with $A,B\in\Z$. Since $A$ is odd, this gives
$\lambda^{2^{f+1}\gcd(v,w)}=-1$. Multiplying by
$\lambda^{-2^f\gcd(v,w)}$ and cancelling $2$ proves \eqref{ib:tracegcd}.
For any $w$ with $K/k_f\mid D_w$, let $v$ be the absolute parent
index at this modulus. If $v\nmid w$, then $\gcd(v,w)\le v/3$ and
\eqref{ib:tracegcd} gives
\[
 \frac{\lambda^{2^fv}}{2k_f}\le K/k_f
 \le\gcd(K,D_w)\le\lambda^{2^fv/3},
\]
impossible for large $v$. Thus $v\mid w$. Apply this to
$w=(p-r_j)/2$ on both rows. Their absolute parent indices are
coprime and at least $|\xi|-1$, whereas $|w|=O(|\xi|+1)$ even at
a boundary row. Hence $p=r_j$. Conversely this equality makes both
fractions integral. In particular the affine formulas for the
reserved rows now hold.

\subsection{Products}
For $r_i r_j=k=1+b(s-1)$ use the two product moduli assigned to
the source and its copy. At each take
\[
 \mathcal L_\nu=D_2T_{r_j}=D_{2-r_j}+T_2D_{r_j},\qquad
 \frac{W^2-T_k^2}{\widetilde K}.
\]
The reflected row has already been identified. The half-trace $T_k$
is the first coordinate of $\lambda\mathcal Z^{Cb}$.
By \eqref{ib:interpol}, \eqref{ib:inverse} and \eqref{two:residues},
$A\equiv I_K E\equiv I_K F_\nu D_2 T_{r_j}\equiv T_{r_j}\pmod{\widetilde K}$. Thus $W\equiv T_{nr_j}$, since the powers of
$\lambda^{r_j}$ have half-traces satisfying the recurrence with base
$T_{r_j}$. The period on the row used permits replacing $n$ by $r_i$.
Doubling the numerator modulo $\widetilde K$ gives
\[
 T_{2r_ir_j}-T_{2k}=2\Delta D_{r_ir_j+k}D_{r_ir_j-k}.
\]
Here $r_ir_j+k\equiv2\bmod4$. The first $D$-factor is coprime to
$K$ by the order argument in \eqref{ib:tracegcd}, since $f\ge2$.
As $\gcd(K,2\Delta)=1$, we obtain
$\widetilde K\mid D_{r_ir_j-k}$.
By the preceding size comparison both absolute parent indices
divide $r_ir_j-k$. Their product is at least $(|\xi|-1)^2$, whereas
\[
 |r_ir_j-k|\le (|\xi|/2+C_{\rm out})^2+1+|b|\,|\xi|
 <(|\xi|-1)^2
\]
for large $|\xi|$. Thus $r_ir_j=k$. Conversely this equality makes
both fractions integral.
\subsection{Linear equations}
At a center $e=1+b y_i$ let $\tau$ be its parent index. The product
with its partner gives $e\mid\tau$. Put $H'=D_\tau$. For two odd
indices $p,q$ specified below, use
\[
 \mathcal L_\nu=D_2\big(T_{2e}+H'(D_p-D_q)\big),\qquad
 \frac{D_2F_\nu(1+2\Delta X^2)-E}{(H')^2}.
\]
The factor $D_2=2a_0$ is coprime to $H'$ because $\tau$ is odd.
We have $X\equiv D_n\pmod{(H')^2}$. By \eqref{ib:rowperiod},
$n=e+2\tau z$ for some $z\in\Z$. Using
$\lambda^{2\tau}\equiv1+2\omega H'T_\tau\pmod{(H')^2}$ in
$\lambda^{2n}$, its first coordinate becomes
$T_{2e}+4\Delta H'T_\tau D_{2e}z$ modulo $(H')^2$.
This expansion holds for negative $z$ as well, since
$(1+w)^{-1}\equiv1-w$ when $w^2\equiv0$. Cancelling $H'$ gives
\begin{equation}\label{ib:centerlinear}
 4\Delta T_\tau D_{2e} z\equiv D_p-D_q\pmod{|H'|}.
\end{equation}
Here $\gcd(H',4\Delta T_\tau)=1$ and $\gcd(2e,\tau)=|e|$,
so the coefficient of $z$ has gcd $|D_e|$ with $H'$. In the factorization of
$D_p-D_q$ the factor $2T_{(p+q)/2}$ is coprime to $D_e$, as $e$ is
odd. Thus \eqref{ib:centerlinear} is solvable precisely when
$e\mid(p-q)/2$. Indeed $D_e\mid D_w$ is equivalent to $e\mid w$ by
strong divisibility and strict increase on positive indices.
When solvable, division by the gcd and inversion give one class of
$z$ modulo $|H'/D_e|$.

For a direct linear equation, label its three positions $i,j,k$ and
put $\delta=c_i y_i+c_j y_j+c_k y_k$. At position $i$ take
\[
 p=2bc_jy_j+1,\qquad q=-2bc_ky_k+2c_i+1 .
\]
Then $(p-q)/2=b\delta-c_i e$ and $\gcd(e,b)=1$. Thus $e\mid\delta$.
At a position where $|y_i|$ is maximal, the gain
$b>2+\sum |c_i|$ gives $|e|\ge b|y_i|-1>|\delta|$, so $\delta=0$.

For a reciprocal equation put $\delta=c_i q_i+c_j q_j+c_k q_k$
with $y_iq_i=y_jq_j=y_kq_k=s$. Use both gains at position $i$.
For either gain, denoted by $b$, let $A$ be the power of two such that
$\tau=1+A(s-1)$. As $A\mid b$, we can take
\[
 p=2c_jq_j+1,\qquad q=-2c_kq_k+2c_i(b-b/A)+1.
\]
Now $(p-q)/2=\delta-c_iq_i e+c_i(b/A)\tau$. Hence $e\mid\delta$.
The center has row number $i'>0$, so
$\tau-2^{i'}s=1-2^{i'}$ is coprime to $s$ by the choice of $C$.
Thus $\gcd(e,s)=1$, and multiplication by
$y_iy_jy_k$ gives
\[
 e\mid c_i y_jy_k+c_j y_iy_k+c_k y_iy_j .
\]
At a position with maximal $|y_i|$, the two centers $1+b y_i$ and
$1+2b y_i$ are coprime since twice the first minus the second is $1$.
Their absolute product is at least $(b|y_i|-1)(2b|y_i|-1)$, greater
than $(\sum |c_i|)|y_i|^2$. The displayed quadratic expression vanishes,
so $\delta=0$. Conversely either kind of true equation makes all its
congruences \eqref{ib:centerlinear} solvable.

\subsection{Divisibility by the main row}
For a direct row $y$ in the main part other than row zero, take its
assigned depth $f$ on row zero. Write $J'=2^f s$, $K=T_{J'}$,
$k'=T_{2^f g}$ and $c=2^{f+1}$. Starting at $1+2\Delta X^2$, apply
$z\mapsto2z^2-1$ exactly $f$ times to obtain $\Phi$. Take
\[
 \mathcal L_\nu=D_2(T_{cg}+K D_{cy}),\qquad
 \frac{D_2 F_\nu\Phi-E}{K^2}.
\]
The number $D_2$ is a unit modulo $K$, since $K$ is odd and the
$2$-part of the order at a prime of $T_1$ differs from that at a prime
of $K$. We have $\Phi\equiv T_{cn}\pmod{K^2}$.
Write $n=g+4J'z$ by \eqref{ib:rowperiod}. Squaring
$\lambda^{2J'}=2K^2-1+2K\omega D_{J'}$ gives
$\lambda^{4J'}\equiv1-4K\omega D_{J'}\pmod{K^2}$. Expansion thus gives
\[
 K(-4c\Delta D_{J'}D_{cg}z-D_{cy})\equiv0\pmod{K^2}.
\]
Cancel $K$. The coefficient of $z$ has gcd $k'$ with $K$.
Indeed $g\mid s$ with odd quotient by the partner relation, so
$k'\mid K$ by raising $\lambda^{2^{f+1}g}\equiv-1\bmod k'$ to
the power $s/g$. Also $D_{cg}=2k'D_{2^fg}$,
$D_{2^fg}\mid D_{J'}$ and $\gcd(2\Delta D_{J'},K)=1$.
The remaining factor $c$ is a power of two.
The necessary and sufficient divisibility is therefore
$k'\mid D_{cy}$. Under this condition the divisor also divides $D_{cg}$ and hence
$D_{cd}$ with $d=\gcd(|g|,|y|)$. If $d<|g|$ then $|g|\ge3d$ by
oddness. Putting $w=2^f d$ gives
\[
 k'\ \ge\ T_{3w}>T_{2w}>D_{2w}=D_{cd},
\]
a contradiction. Conversely $g\mid y$ gives the required divisibility.
There is then one class of $z$ modulo $K/k'$.

\subsection{The input}
The direct and reciprocal equations and the main divisibilities
give $Y_1=g v_1$ with $v_1=1+MZ_1$. The three scales in
Section~\ref{ib:sec:tables} give $t_\pm=g\pm Mv_1$.
With $\epsilon=\operatorname{sgn}(s-1)$ the boundary rows and
\eqref{ib:window-out} imply
\[
 \epsilon t_\pm\ge\log_\lambda D(a)-C_{\rm out}+2\epsilon .
\]
Indeed the product of $2+(s-1)/2-t_\pm$ with $\epsilon$ is at most
$|\xi|/2+C_{\rm out}-\log_\lambda D(a)$. Taking
$\log_\lambda D_{\rm amp}>C_{\rm out}+5$ and using both signs yields
\begin{equation}\label{ib:rowguard}
 \epsilon g>M|v_1|+1+\log_\lambda(8a_0(1+Ma)).
\end{equation}

Let $H_s=D_s=R+a_0H$, $d=D_g$, and $B'=D_{Y_1}-(1+Ma)d$.
At the fourth power of $H_s$ use
\[
 \mathcal L_\nu=H_s(D_{3g}-3D_g)+4\Delta H_s^2 B',\qquad
 \frac{4\Delta F_\nu H_s X^3-E}{H_s^4}.
\]
Here $D_{3g}=D_{4-3g}+2T_2D_{3g-2}$ uses the two affine rows reserved in Section~\ref{ib:sec:tables}. Cubing
$\lambda^g$ gives $D_{3g}-3D_g=4\Delta d^3$. Since
$X\equiv D_n\pmod{H_s^4}$ and $4\Delta$ is coprime to $H_s$, the test
is equivalent to
\[
 H_s^3\mid D_n^3-d^3-H_s B'.
\]
Write $n=g+2sz$ and put $b'=2T_sT_g$, $L'=H_s/d\in\Z$.
Raising $1+2\omega H_sT_s+2\Delta H_s^2=\lambda^{2s}$ to power
$z$, its terms of order at most two in $H_s$ give
\[
 \lambda^{2sz}\equiv
 1+2z\omega H_sT_s+2\Delta z^2H_s^2\pmod{H_s^3}.
\]
Indeed $T_s^2\equiv1\pmod{H_s^2}$ and
$z+2\binom z2=z^2$. The formula for signed powers follows by
multiplication by $\lambda^{2s}$ or its inverse. After multiplying
by $\lambda^g$ we get
$D_n\equiv d+H_sb'z+2\Delta H_s^2d z^2\pmod{H_s^3}$.
Cubing and cancelling $H_s$ gives
\begin{equation}\label{ib:read-input}
 H_s^2\mid 3d^2 b'z+H_s(6\Delta d^3+3d(b')^2)z^2-B'.
\end{equation}
For an odd integer $v$ we have $D_{gv}\equiv vd\pmod{d^3}$.
For positive $v$ the linear term is $vT_g^{v-1}d$, with
$T_g^2=1+\Delta d^2$, and all other terms are multiples of $d^3$.
Negating $v$ negates both sides. Thus $d^2\mid B'$ is equivalent to
$d\mid v_1-1-Ma$.

This condition is necessary in \eqref{ib:read-input} since $d\mid H_s$.
It suffices as well. Dividing by $d^2$ gives a congruence modulo
$(L')^2$ with quadratic coefficient divisible by $L'$ and linear
coefficient $3b'$ coprime to $L'$. Indeed $H_s$ is odd and
coprime to $T_sT_g$ by the odd-index divisibility properties, and $\lambda^2\equiv-1\pmod3$ gives
$D_s\equiv\pm1\pmod3$ for odd $s$. Write the divided expression as
\[
 f(z)=3b'z+L'(6\Delta d^2+3(b')^2)z^2-B'/d^2.
\]
For $|L'|>1$ solve $f(z_0)\equiv0\pmod{|L'|}$, obtaining one class.
Since $f(z_0+L'z_1)\equiv f(z_0)+3b'L'z_1\pmod{(L')^2}$,
the equation $3b'z_1\equiv-f(z_0)/L'\pmod{|L'|}$ gives one class
of $z_1$. Thus $z$ is determined modulo $(L')^2$. For $|L'|=1$
the congruence is automatic.
By \eqref{ib:rowguard}, $|v_1-1|\le 2|v_1|<2|g|/M<|d|/2$ since
$v_1$ is odd, $M>4$ and $D_{|g|}\ge|g|$. Also
$|d|\ge\lambda^{|g|}/(4\omega)>2Ma$. Hence this divisibility
forces \eqref{ib:table-input}, or equivalently $Z_1=a$. This
equality alone suffices for solvability of \eqref{ib:read-input}.
Equation~\eqref{ib:rowperiod} gives one class per row. Once the
row equations hold, each test below selects a single class of $n$
modulo the indicated modulus among integers satisfying the restriction
in the last column. In the second test $K=T_{2^f s}$ and
$k'=T_{2^f g}$.
\begin{equation}\label{ib:read-periods}
 \begin{array}{lll}
 \text{test}&\text{modulus of the class}&\text{restriction}\\ \hline
 \text{center }e & 2|\tau|\,|D_\tau/D_e| & n\equiv e\pmod{2|\tau|}\\
 \text{divisibility at depth }f & 2^{f+2}|s|K/k' &
                   n\equiv g\pmod{2^{f+2}|s|}\\
 \text{input} & 2|s|(D_s/D_g)^2 & n\equiv g\pmod{2|s|}
 \end{array}
\end{equation}
\section{Choosing the scale and the parent indices}\label{ib:sec:sieve}

The congruences on the fast index contain extra factors from
\eqref{ib:read-periods}. We arrange that each parent index be
coprime to those factors on every other row.

\begin{lem}\label{ib:sieve}
Let $A_i=2^i$, $\tau_i=1+A_i \xi$, $s=1+\xi$ for $0\le i<m$.
For a finite set $\mathcal F$ of integers $f\ge2$ put
\[
 \mathcal R(n)=D_n\prod_{f\in\mathcal F}T_{2^f n}
 \qquad(n\ \text{odd}).
\]
Take a positive common multiple $L_0$ of $C,Q,2\Delta$ divisible
by every prime factor of $k_f$ for $f\in\mathcal F$ and of the
nonzero differences $A_i-A_j$. Fix a positive $V$ coprime to $L_0$.
Let $\mathcal D$ have at most five integer members, including zero.
For a subset of the rows $i>0$ called centers, fix $d'_i\in\mathcal D$
and integers $c_i$ with $|c_i|\ge4$ and distinct valuations at two.
Assume all shifts and $c_i$ are divisible by every prime at most
$P_0$, where $P_0>4m+20$. Put
\[
 G=V\prod_{d\in\mathcal D}|g+d|,\qquad
 e_i=1+c_i(g+d'_i)\quad(i\text{ a center}).
\]
For arbitrarily large positive $g\equiv1\pmod Q$ with $G>0$ and
$|e_i|\ge3$, there are arbitrarily large positive multiples $\xi$ of $L_0$
such that
\[
 G\mid s,\qquad e_i\mid\tau_i\quad(i\text{ a center}),
\]
and
\begin{equation}\label{ib:sieve-free}
 \gcd(\tau_i,2\Delta)=1,\qquad
 \gcd(\tau_i,\tau_j\mathcal R(\tau_j))=1\quad(i\ne j).
\end{equation}
\end{lem}
\begin{proof}
\emph{Divisibility of the recurrence values.}
For a prime $p\nmid L_0$ put $\F_p=\Z/p\Z$ and work in $\F_p[w]/(w^2-\Delta)$, writing $w$
also for the residue of the indeterminate. The element
$\theta=a_0+w$ has inverse $a_0-w$. Since multiplication by
$\Delta$ permutes the nonzero residues modulo $p$, their product gives
$\Delta^{p-1}=1$. Likewise $a_0^p=a_0$, including when $p\mid a_0$.
Since $p\mid\binom pi$ for $0<i<p$ by the factorial formula,
$w^p=\Delta^{(p-1)/2}w=\pm w$ gives
$\theta^p=\theta^{\pm1}$. Write the order of $\theta$ as $2^{q_p}o_p$
with $o_p$ odd, and let $h_p$ be the order of $\theta^2$. Both orders
divide $p-1$ or $p+1$.

Both $2$ and $w$ are units since $p\nmid2\Delta$. The identity $2wD_n=\theta^n-\theta^{-n}$ gives
$p\mid D_n$ exactly when $h_p\mid n$. The identity
$2T_j=\theta^j+\theta^{-j}$ gives $p\mid T_j$ exactly when
$\theta^{2j}=-1$. A power of $\theta$ of order two equals its inverse,
hence is fixed by $w\mapsto-w$. It is therefore a scalar and equals $-1$.
For odd $n$, the element $\theta^{2^{f+1}n}$ has order two exactly when
$q_p=f+2$ and $o_p\mid n$. Define
\[
 \mathcal I_p=\{h_p\}\cup\{o_p:q_p=f+2\text{ for some }f\in\mathcal F\}.
\]
Consequently $p\mid\mathcal R(n)$ if and only if some
$r\in\mathcal I_p$ divides $n$. Since $D_1=1$ and $p\nmid k_f$, all such
$r$ exceed one. Also $p\le D_{h_p}<\lambda^{h_p}$ and, when $q_p=f+2$,
$p\le T_{2^f o_p}<\lambda^{2^f o_p}$. Thus, for a constant $c>0$ depending
only on $\lambda$ and $\mathcal F$,
\begin{equation}\label{ib:sieve-rank}
 c\log p\le r\le p+1,\qquad p\nmid r\qquad(r\in\mathcal I_p).
\end{equation}

\emph{Counting primes.}
Let $\pi(x)$ count the primes up to $x$. For $j\ge1$ the product of
the primes in $(2^j,2^{j+1}]$ divides $\binom{2^{j+1}}{2^j}\le 2^{2^{j+1}}$,
as each occurs in the numerator factorial and none in the denominator.
There are at most $2^{j+1}/j$ such primes. For $2^k\le x<2^{k+1}$,
the primes up to $2^{\lceil k/2\rceil}$ contribute at most
$2^{\lceil k/2\rceil}$, and summing the remaining bounds gives $O(2^k/k)$.
Hence $\pi(x)\ll x/\log x$ for $x\ge2$. Each of the same intervals
contributes $O(j^{-3/2})$ to $\sum_p1/(p\sqrt{\log p})$, which therefore
converges, since $\sum_{2^k\le j<2^{k+1}} j^{-3/2}\le2^{-k/2}$. For $2\le a<b$, summing $1/p=1/b+\int_p^b t^{-2}\,dt$ gives
\begin{equation}\label{ib:sieve-tail}
 \sum_{a<p\le b}\frac1p
 \le \frac{\pi(b)}b+\int_a^b\frac{\pi(t)}{t^2}\,dt
 \ll \frac1{\log b}+\log\frac{\log b}{\log a}.
\end{equation}

\emph{The first choice.}
Write $b_0=G$, $b_i=|e_i|$ at a center and $b_i=1$ elsewhere.
We seek pairwise coprime $b_i$, each coprime to $L_0$, with
\begin{equation}\label{ib:sieve-b}
 \gcd(b_i,\mathcal R(b_j))=1\quad(i\ne j).
\end{equation}
The affine forms $g+d$ have distinct integer roots. The root of a
center differs from its corresponding integer root by $-1/c_i$,
nonzero and at most $1/4$ in absolute value. Coincident center
roots would have the same integer root and then the same $c_i$,
contrary to their distinct valuations. Thus all pairwise determinants
of the coefficient vectors of these forms are nonzero.

Take $Y>P_0$ larger than every prime factor of $L_0V$, the slopes
and pairwise determinants of the forms, and every $r\in\mathcal I_p$
with $p\mid V$. We may enlarge $Y$ below.
Impose $g\equiv1\pmod Q$ and $g\equiv1\pmod p$ for $p\le P_0$.
All the forms then have residue one at those primes. For
$P_0<p\le Y$ choose a residue where every form is nonzero. A center
whose slope is zero modulo $p$ is constant one there, and each other
form forbids at most one residue. There are at most $5+(m-1)<P_0$
forms. These conditions give a progression of modulus $b$ with prime
divisors precisely the primes up to $Y$. All the values of distinct
forms are pairwise coprime on this progression, since any common
prime would divide the corresponding determinant. This and
$\gcd(V,L_0)=1$ give the required coprimality of the $b_i$
with one another and with $L_0$.

If $p\le Y$ divides $b_i$, then $i=0$ and $p\mid V$. For $j\ne0$
all factors of $b_j$ are units modulo every $r\in\mathcal I_p$ by
our choice of $Y$. As $r>1$, we get $p\nmid\mathcal R(b_j)$.
For $p>Y$ we exclude the following simultaneous conditions for
distinct rows $i,j$ and $r\in\mathcal I_p$,
\[
 p\mid b_i,\qquad r\mid b_j.
\]
The first condition puts $g$ in at most five classes modulo $p$,
one for each possible affine factor. Let $r'=r/\gcd(r,V)$ if
$j=0$, and $r'=r$ otherwise. The second condition says
that $r'$ divides the product of the variable factors of $b_j$.
If $\gcd(r',b)>1$ this is impossible. Otherwise each full prime power
dividing $r'$ must divide a single factor, since the factors are
pairwise coprime. Each choice of a factor fixes one class modulo that
prime power, as its slope is a unit there. Thus there are at most
$5^{\nu(r')}$ classes modulo $r'$, where $\nu(n)$ counts distinct prime
divisors of $n$ and $\nu(1)=0$. This bound also holds for the empty
product. As $p\nmid r'$, the joint conditions occupy at most
$5^{1+\nu(r')}$ classes modulo $pr'$, a modulus coprime to $b$.

For every $\delta>0$, one has $5^{\nu(n)}\ll_\delta n^\delta$.
Indeed the primes up to $5^{1/\delta}$ contribute a fixed factor at
most, and $5<q^\delta$ for each larger prime $q$. Taking
$\delta=1/2$ and using \eqref{ib:sieve-rank} and
$r'\ge r/V$ gives
\[
 \frac{5^{1+\nu(r')}}{pr'}\ll\frac1{p\sqrt{\log p}},
\]
with a constant independent of $Y$.

To sum over primes, count $1\le g\le N$ in the progression.
An excluded prime is at most $c_1N$ for a fixed $c_1\ge1$, since it
divides a nonzero affine factor. Fix $0<\epsilon<1/2$.
For $Y<p\le N^{1-\epsilon}$ each class contributes at most
$N/(bpr')+1$. There are only boundedly many row pairs and choices of
$r$ per prime. The terms with numerator $N$ sum to at most
\[
 \frac Nb\,c_2\sum_{p>Y}\frac1{p\sqrt{\log p}}
\]
for $c_2$ independent of $Y$. Using $r'\le p+1$ and
$\delta=\epsilon/2$, the sum of the unit errors is
$O_\epsilon(N^{(1-\epsilon)(1+\epsilon/2)})=o(N)$.
For $N^{1-\epsilon}<p\le c_1N$ retain just the first condition.
For each possible affine factor this costs at most $N/(bp)+1$ once
$N^{1-\epsilon}>Y$. The unit errors sum to $O(\pi(c_1N))=o(N)$.
By \eqref{ib:sieve-tail} the upper limit of the remaining loss divided
by $N/b$ is at most $c_3\log(1/(1-\epsilon))$ with $c_3$ independent
of $Y,\epsilon$. First make this less than $1/4$ by choosing $\epsilon$,
then enlarge $Y$ so the sum with coefficient $c_2$ is less than $1/4$.
Now $b$ is fixed, so all $o(N)$ terms are $o(N/b)$. The progression
contains $N/b+O(1)$ candidates. Arbitrarily large $g$ remain, and we
can ensure $|e_i|\ge3$ at every center.

\emph{The second choice.}
Fix such a $g$. Impose
\[
 \xi\equiv0\pmod{L_0},\qquad
 \tau_i\equiv b_i\pmod{p^{1+v_p(b_i)}}
 \quad(p\mid b_i),
\]
where each congruence uses the full indicated prime power. Each $p\mid b_i$ belongs
to a unique row, is odd and divides neither $L_0$ nor $A_i$.
The second congruence fixes a class of $\xi$ at this prime power. The
other indices are units there, since
$A_i\tau_j-A_j\tau_i=A_i-A_j$
and all prime divisors of the difference divide $L_0$.
This identity also gives pairwise coprimality of the indices, as at
each prime of $L_0$ they all equal one modulo that prime.
At every prime $q$ prescribed so far we have
$v_q(\tau_j)=v_q(b_j)$ for every row $j$.

For each $p\mid b_i$, $j\ne i$ and $r\in\mathcal I_p$,
\eqref{ib:sieve-b} gives $r\nmid b_j$. Choose a prime $q$ with
$v_q(r)>v_q(b_j)$. If $q$ has yet to be prescribed, impose
$\xi\equiv0\pmod q$. This gives $v_q(\tau_j)=v_q(b_j)=0$
at the new prime for every row. Hence $r\nmid\tau_j$.
All conditions are compatible. Denote the resulting modulus by $b'$.

Take $Y'$ larger than every prime factor of $b'$ and impose
$\xi\equiv0\pmod q$ for the remaining primes $q\le Y'$. Write $B'$
for their product. Every prime up to $Y'$ that divides an index now
divides its prescribed $b_i$ and was handled above.
For $p>Y'$ exclude
\[
 p\mid\tau_i,\qquad r\mid\tau_j,
 \qquad i\ne j,\quad r\in\mathcal I_p .
\]
The second condition is impossible for even $r$ or $\gcd(r,B')>1$.
Otherwise both slopes are powers of two, so the conditions
give one class modulo $pr$. Its intersection with the fixed progression
is empty or has modulus $b'B'pr/\gcd(b'B',pr)$, with the gcd at most $b'$.
For $1\le \xi\le N$ the number lost is therefore at most
\[
 \frac N{b'B'}\frac{b'}{pr}+1
\]
per event. As $0<|\tau_i|\le1+2^{m-1}N$, the unit errors
sum to $O(\pi(1+2^{m-1}N))=o(N)$. By \eqref{ib:sieve-rank} the other
terms divided by $N/(b'B')$ sum to at most
$c_4b'\sum_{p>Y'}1/(p\log p)$, where $c_4$ is independent of $Y'$.
This series converges by the earlier bound. With $b'$ fixed, choose
$Y'$ so that this expression is below $1/2$, then let $N$ tend to
infinity with $B'$ fixed. This supplies arbitrarily large $\xi$
satisfying \eqref{ib:sieve-free} and all designated divisibilities.
\end{proof}
\section{Realizing the table}\label{ib:sec:forward}

\subsection{Order of the choices}
The degree and number of arguments of $F$ determine the layout,
all measurement depths, $d_*,Q,a_0,C$ and the moduli as Laurent
polynomials. Use fresh positions even for repeated numerical values.
Take $\mathcal F$ in Lemma~\ref{ib:sieve} to consist of the depths
used to test divisibility by $g$. Before choosing $M$, include
in the prime divisors of $L_0$ every prime dividing
$\prod_{f\in\mathcal F} k_f$. These $k_f=T_{2^f}$ are fixed once
$a_0$ and the depths have been chosen.

The primes needed in $V_*$ can already be listed. For each product
modulus first invert $B\prod_{\mu\ne\nu}M_\mu$ modulo $K$ by Laurent
division and clear denominators. To obtain $\delta_K$ in
\eqref{ib:inverse} we need only the additional primes of
$QD_2 C_*$. The primes of $C_*$ divide $2\Delta$. Thus
$k_f\delta_K\mid V_*$ in \eqref{ib:strip} requires only a fixed
list of primes, though their exponents may be increased later.

Let $P_V$ be the order of $\lambda$ in the coefficient ring modulo
$V_*$. If $\lambda^d\equiv1\bmod p^h$ with $h\ge1$, binomial expansion
gives $\lambda^{pd}\equiv1\bmod p^{h+1}$. Since the order at a product
of coprime moduli is the least common multiple of the individual orders,
the primes of $P_V$ belong to the fixed list enlarged by the primes
of the orders modulo its individual primes. We take $L_0$ divisible
by $CP_V$ and allow further prime factors specified in
Section~\ref{two:sec}. Only their list is needed here.

Choose $P_0>4m+20$. Take $M>4$ divisible by $2Q$, by twice every
listed prime of $L_0$ and by twice every prime up to $P_0$.
Fix the gains in Section~\ref{ib:sec:tables}, taking $B_0$ also
divisible by every prime up to $P_0$. Complete the interpolation.
Choose $D_{\rm amp}$ as in \eqref{ib:rowguard} using the cutoffs
from Lemma~\ref{ib:window}, then fix $V_*$. Choose $C_0$ large enough
for Lemma~\ref{ib:window} and the finitely many thresholds in
Section~\ref{ib:sec:readouts}. All of them are uniform in $a$
since the affine coefficients are fixed and $R\ge C_0D(a)^8$
forces $|\xi|$ large. The choices of $z_0,k$ and of the final exponents
in $L_0$ may be made afterwards.

\subsection{The indices}
Fix an integer zero $(Z_1,\ldots,Z_d)$ of $F$ with $Z_1=a$.
Take $V$ to be the product of $|w_j|$ in \eqref{ib:table-shifts}
over the entries requiring a reciprocal. Each such factor before
taking absolute values is $1$ modulo $M/2$ by \eqref{ib:table-factors}.
Hence $\gcd(V,L_0)=1$. Use the distinct shifts in
\eqref{ib:table-shifts}. The coefficients $c_i$ of the centers are the
gains times the corresponding odd $w_j$, so all the conditions in
Lemma~\ref{ib:sieve} hold. Choose $g$, then $\xi$, sufficiently large
among the values it supplies. Write $j=\xi/C$. Since $P_V\mid j$,
we have $\lambda^j\equiv1\bmod V_*$. Take $U=D_j\in V_*\Z$,
$Y=T_j$. Every reciprocal divisor $(g+d')w_i$ divides $G$ and
hence $s$, and each center divides its parent index. Fill the partners
by division and all other rows by the prescribed operations. This
gives integers with the residues of Section~\ref{ib:sec:tables}.

With $g$ fixed all entries except the boundary rows are affine functions
of $\xi$. The only nonconstant starting values are the reciprocals and
center partners. Their slopes have absolute values $1/|y_i|$ and
$2^i/|e_i|$, respectively. Each denominator tends to infinity with $g$,
by \eqref{ib:table-shifts} and the nonzero center coefficients.
The remaining affine operations have fixed slopes. Take $g$ large
enough that the resulting slopes are below $1/8$ in absolute value.
Thus all these entries have absolute value at most $\xi/4$ for large $\xi$.
Also require $t_\pm-2>C_{\rm in}+\log_\lambda D(a)$, possible since
$t_\pm=g\pm Mv_1$ and $v_1$ is fixed. The two boundary values then
have absolute value $\xi/2-(t_\pm-2)$ for large $\xi$. This proves
\eqref{ib:window-in}, since $R\ge2R_{\min}$ for large $\xi$.

\subsection{A common index}
Compute $E_0$ by \eqref{ib:interpol}. Set $E=E_0$, giving
$\mathfrak A>0$ by Lemma~\ref{ib:window}. The base $A$ in
\eqref{two:base} is an integer greater than one, with
\eqref{two:residues}. It tends to infinity along these choices of $\xi$
by the lower bound following \eqref{two:residues} since $B$ tends
to infinity. We impose \eqref{ib:rowperiod} and the additional
classes of \eqref{ib:read-periods} on $n$. Each class exists by
the row equations.

On row $i$ the base modulus is $Q_i|\tau_i|$. At a center $e$
the extension has gcd $2|\tau_i|$ with this modulus since
$D_{\tau_i}/D_e$ is odd. Both classes reduce to $e$ there.
On row zero the odd multipliers of $|s|$ in the added moduli are
\[
 (D_s/D_g)^2,\qquad T_{2^f s}/T_{2^f g}\quad(f\in\mathcal F).
\]
They are pairwise coprime by Section~\ref{ib:sec:pell}.
Cancelling $|s|$ before taking gcd shows that any two moduli
on row zero have gcd $|s|$ times the smaller power of two.
Both residues reduce to $g$ there.

Across distinct rows \eqref{ib:sieve-free} gives coprimality of
the parent indices against one another and against the extra
multipliers. Second coordinates at distinct parents are coprime by
Lemma~\ref{ib:pell}. A second coordinate of odd index is coprime to
each half-trace, and half-traces of different depths are coprime.
Thus only powers of two remain. Each residue is one modulo the
power of two in its modulus by $f+2\le d_i$ and the prescribed row
residues. Hence there are arbitrarily large positive simultaneous
solutions $n$ with $n\equiv1\bmod Q$ by row zero.

Put $X=D_n(A)$, $W=T_n(A)$, $x=(X-1)/Q\in\Z$.
The formula following \eqref{two:fast} gives $w\in\Q$. The
prescribed indices have absolute values less than $L_i$, so
\eqref{ib:rowperiod} recovers them with the prescribed signs.
Lemma~\ref{ib:window} gives $(SX-E)/B=\ell_0\in\Z$.
All the fractions in Section~\ref{ib:sec:readouts} are integral.
In fact the signs, copies, affine and product tests use the row
congruences, and the remaining tests use the three extra types of
congruences imposed on $n$.
\section{Two integrality conditions over the rationals}\label{two:sec}
\begin{prop}\label{prop:two}
For the set $\mathcal K$ of Proposition~\ref{ib:source}
there is a fixed finite system with input $a\in\N$, three free rational
coordinates $U,E,x$, and three rational outputs $u,v,\tau$.
The operations in the system are rational arithmetic, successive choices
of rational roots of monic polynomials of fixed positive degrees, and
finite conjunctions and disjunctions of equality and nonvanishing tests.
They have the following properties.
\begin{enumerate}
\item If $a\in\mathcal K$, there is a choice satisfying the system with
$u,v,\tau\in\Z$ and $\tau>0$.
\item For every choice satisfying the system, $u,v\in\Z$ implies
$U,E,x,\tau\in\Z$. If also $\tau\ge0$, then $a\in\mathcal K$.
\end{enumerate}
\end{prop}

\subsection{The two expressions}
Take $u=A$ as the first output. Keep the slow and fast equations
\eqref{ib:slow}, \eqref{two:fast}, requiring $D_{\rm all}\ne0$ and
excluding by nonvanishing tests all values of $A$ in a fixed finite
interval of integers containing $-1,0,1$. The interval is chosen below.

In addition require, for a fixed even integer $b\ge2$,
\begin{equation}\label{two:power}
 \mathcal Z=Y+\omega U=(y+\omega t)^b,\qquad y^2-\Delta t^2=1 .
\end{equation}
These conditions use only successive roots. First choose $y$ satisfying
$T_b(y)=Y$, dividing the equation by its leading coefficient $2^{b-1}$,
then choose $t$ satisfying $t^2=(y^2-1)/\Delta$, and compare both
coefficients in \eqref{two:power}. This works because the half-traces
of powers of a norm-one element satisfy the recurrence of
Lemma~\ref{ib:pell} with base equal to its half-trace.

For each measurement outside the set $\mathcal P$ of product
measurements write the fraction from Section~\ref{ib:sec:readouts}
as $(L_\nu-E)/m_\nu$. For $\nu\in\mathcal P$ denote the target index
of the product by $k_\nu=1+b'(s-1)$, with the prescribed coefficient
$b'$. Then $T_{k_\nu}$ is the first coordinate of
$\lambda\mathcal Z^{Cb'}$. In like manner the boundary measurement
uses $\lambda^2\mathcal Z^{C/2}$. Each $L_\nu$ and $T_{k_\nu}$ is
therefore an integral polynomial in $U,Y,X,W$ with $W$ retained.
Put
\begin{align}
 \Psi_0&=\frac{SX-E}{B}
       +\sum_{\nu\notin\mathcal P}\frac{L_\nu-E}{m_\nu},&
 \Psi_1&=\sum_{\nu\in\mathcal P}\frac{W^2-T_{k_\nu}^2}{m_\nu}.
 \label{two:fractions}
\end{align}
Define
\[
 C_N=Q\prod_{\nu\in\mathcal P}M_\nu,\qquad
 G=E+C_N\Psi_0+\Psi_1.
\]
For fixed positive integers $m_x,m_U$ take the remaining two outputs
\begin{align}
 v&=x^{m_x}+U^{m_U}+G,\label{two:second}\\
 \tau&=(R-C_0D(a)^8)B^2-16E^2R^{2(\kappa-J)} .
 \label{two:sign}
\end{align}
We have
\begin{equation}\label{two:numerator}
 G=\frac{P_{\rm den}(U,Y,E,X,W,a)}{D_{\rm all}(U,Y)},\qquad
 P_{\rm den}\in\Z[U,Y,E,X,W,a].
\end{equation}
Indeed $D_{\rm all}/B$ and $D_{\rm all}/m_\nu$ are integral
polynomials since $M_\nu/m_\nu$ is a fixed integer. These degrees
are independent of $a,b,m_x,m_U$.

\subsection{Height control and the fast Pell equation}
Suppose $A,v\in\Z$. We first bound $U,E$ without using the sign of $\tau$.
Let $d_0'=C(m\kappa+b_*)$. The total degree of $D_{\rm all}(U,Y)$
is at most $d_0'$, since each factor of size $r$ has degree at most
$Cr$ by \eqref{ib:slow}. The product
\[
 N(U)=D_{\rm all}(U,Y)D_{\rm all}(U,-Y)
\]
is in $\Z[U]$ on replacing $Y^2$ by $1+\Delta U^2$ and has degree
at most $2d_0'$. Equality follows by taking $U=D_j$, $Y=T_j$ as
$j\to+\infty$. The units $\mathcal Z^C$ on the two branches are
$\lambda^{Cj}$ and $\lambda^{-Cj}$. Hence a factor of size $r$
has absolute value bounded above and below by positive constants
times $\lambda^{Crj}$ on either branch, by the explicit expressions
for the Pell coordinates. Thus $|N(D_j)|$ is bounded below by a positive
constant times $\lambda^{2d_0'j}$ and $D_j\le\lambda^j$.

Write $\operatorname{den}(z)$ for the positive reduced denominator
of $z\in\Q$. As $Y\operatorname{den}(U)$ has integral square, its
denominator is one. Also $|Y|\le1+\sqrt\Delta |U|$.
Writing $Y,U$ over the common denominator $\operatorname{den}(U)$
therefore gives
\[
 h(D_{\rm all})\le d_0'h(U)+O(1),\qquad
 h(A_i)\le (\deg A_i)h(U)+O(1)\quad(i=1,2)
\]
by homogenizing each polynomial and clearing fixed coefficients.
For a zero polynomial the corresponding bound is simply zero.
Choose $z_0$ as above of degree greater than $d_0'$. For every fixed
nonconstant $f\in\Z[T]$ of degree $d$,
$h(f(U))=d h(U)+O_f(1)$. In fact, for $U=i/j$ in lowest terms,
$j>0$, the gcd of the homogenized numerator $j^df(i/j)$ with $j$
divides the leading coefficient. Its gcd with $j^d$ is therefore
bounded by the absolute value of that coefficient to the power $d$.
For bounded $|U|$ use the size of the denominator, and for sufficiently
large $|U|$ use the leading term of $f$. This proves both inequalities.
Write $s_1=D_{\rm all}z_0=r/t_0$ and $s_2=D_{\rm all}E=q/t_0$
with $t_0>0$, $\gcd(r,q,t_0)=1$, and set $H_0=\max(|r|,|q|,t_0)$.
Thus $h(s_i)\le\log H_0$. By the elementary height inequalities,
\[
 (\deg z_0-d_0')h(U)\le h(s_1)+O(1),\qquad
 h(E)\le h(s_2)+h(D_{\rm all}).
\]
It follows from \eqref{two:base} that
\begin{align*}
 h(U)+h(E)&\le C_1\log H_0+O(1),\\
 h(s_1^k+s_2^k)&\le h(A)+C_2(h(U)+h(E))+O(1).
\end{align*}
Here $C_1,C_2$ are independent of $k,a$. By Lemma~\ref{lem:powerheight},
\[
 (k-6)\log H_0\le6h(s_1^k+s_2^k)+O(1).
\]
Take an even $k\ge8$ with $k>6+6C_1C_2$. Substitution gives
\begin{equation}\label{two:height}
 h(U)+h(E)\le C_A(1+h(A))
\end{equation}
with a constant independent of the input.
By \eqref{two:fast} and the integrality of $A$,
\[
 \operatorname{den}(W)\mid\operatorname{den}(X)
 \mid\operatorname{den}(x),\qquad
 \operatorname{den}(Y)\mid\operatorname{den}(U).
\]
For instance $W\operatorname{den}(X)$ has integral square and so is
an integer. Let $d$ be the total degree of $P_{\rm den}$ in $X,W$ jointly
in \eqref{two:numerator}.
For fixed $m_U$, clearing denominators in that formula gives
\begin{align*}
 m_x\log\operatorname{den}(x)
  &=\log\operatorname{den}(U^{m_U}+G)\\
  &\le d\log\operatorname{den}(x)
             +C_{m_U}(1+h(U)+h(E)).
\end{align*}
The equality holds because the sum in \eqref{two:second} is an
integer and two rationals with integral sum have the same reduced
denominator. For the inequality, use the common denominator
$\operatorname{den}(x)^d$ for all $X,W$ monomials, and similarly use
fixed powers of $\operatorname{den}(U)$ and $\operatorname{den}(E)$
for the other variables. Division by $D_{\rm all}$ adds at most
$h(D_{\rm all})$ to the logarithmic bound. No denominator is introduced
by the integer $a$. After fixing $m_U$ as below take
$m_x>d+8C_{m_U}(1+C_A)$. Thus
\begin{equation}\label{two:small}
 \operatorname{den}(X)\le\operatorname{den}(x)\ll |A|^{1/8},
\end{equation}
uniformly in $a$ and in the exponent $b$ of \eqref{two:power}.

Set $\Delta_A=A^2-1$ and
$\alpha=|A|+\sqrt{\Delta_A}$. Multiply $W+X\sqrt{\Delta_A}$ by an integral
power of $\alpha$ so that the absolute value of the product belongs to
$[\alpha^{-1/2},\alpha^{1/2}]$. Its conjugate belongs to the same
range in absolute value since their product is one. The new coefficient
of $\sqrt{\Delta_A}$ consequently has absolute value at most
$\sqrt\alpha/\sqrt{\Delta_A}\ll |A|^{-1/2}$. Its denominator divides
$\operatorname{den}(X)$, since $\alpha^{\pm1}\in\Z[\sqrt{\Delta_A}]$.
By \eqref{two:small} the product of these bounds is $O(|A|^{-3/8})$.
For sufficiently large $|A|$ the reduced numerator therefore has
absolute value less than one and the coefficient vanishes. The remaining coefficient is $\pm1$. Multiplying back
gives
\begin{equation}\label{two:fastint}
 W,X\in\Z,\qquad \operatorname{den}(x)\mid Q .
\end{equation}
This determines the finite exclusion in \eqref{two:base} independently
of any individual input.

\subsection{The slow coordinate}
Choose $b$ even and sufficiently large that
\begin{equation}\label{two:matrix}
 \begin{pmatrix}s&-1\\1&0\end{pmatrix}^{b}
     \equiv I\pmod{2\Delta V_*}\qquad(s\in\Z).
\end{equation}
The matrices are invertible and there are only finitely many residues,
so we may take $b$ divisible by all their orders. Further lower bounds
on $b$ will be given presently.

For a prime $p$ extend $v_p$ to nonzero rationals by subtracting
the valuation of the denominator from that of the numerator. Set
$v_p(0)=+\infty$. A rational is integral at $p$ if its valuation
is nonnegative. In a sum a unique term of least valuation determines
the valuation of the sum, by dividing through by this term and reducing
modulo $p$. Write $\nu=v_p$.
If $\nu(2y)\ge0$, then $2\Delta y$ and $2\Delta t$ are integral at
$p$, the latter since $(2\Delta t)^2=\Delta((2y)^2-4)$.
Multiply both coefficients of $(y+\omega t)^j$ by $2\Delta$.
Each resulting sequence is integral at $p$ and obeys the recurrence
with coefficients $2y,-1$. In \eqref{two:matrix} take an integer
representative of $2y$ modulo the $p$-part of $2\Delta V_*$. Comparing
the terms of index $b$ and zero and dividing by $2\Delta$ gives
\begin{equation}\label{two:good}
 \nu(U)\ge\nu(V_*),\qquad \nu(Y-1)\ge\nu(V_*).
\end{equation}

Suppose instead that $\nu(2y)<0$. By the recurrence, $2T_b(y)$ is a
monic integral polynomial of degree $b$ in $2y$. Hence
$\nu(2Y)=b\nu(2y)$, and $Y^2=1+\Delta U^2$ gives
\[
 d_p=-\nu(U)=-b\nu(2y)+\nu(2)+\tfrac12\nu(\Delta)\ge b .
\]
Take $b$ larger than every prime valuation of the leading coefficient
$c_N$ of $N$. Its leading term has strictly smallest valuation, since
$d_p>\nu(c_N)$ and the coefficients are integral. Thus
$\nu(N)=-2d_0'd_p+\nu(c_N)$. Moreover $\nu(Y)\ge-d_p$ by the
slow equation, so $\nu(D_{\rm all}(U,-Y))\ge-d_0'd_p$. Subtracting
gives
\[
 \nu(D_{\rm all}(U,Y))\le-d_0'd_p+\nu(c_N)<0 .
\]
There is a fixed $c\ge1$, independent of $p,b$, for which the valuations
of $A_1,A_2,z_0$ are at least $-c d_p$. One may take the largest
degree plus the largest prime valuation of any coefficient denominator,
increased by one. If $t_E=-\nu(E)>2(c+1)d_p$, then
\[
 \nu((D_{\rm all}E)^k)\le-kt_E<-c d_p-t_E\le\nu(A_2E).
\]
This term also has strictly smaller valuation than $A_1$ and
$(D_{\rm all}z_0)^k$, contradicting the integrality of $A$.
Thus $\nu(E)\ge-2(c+1)d_p$. Since $\nu(Y)\ge-d_p$, equations
\eqref{two:numerator} and \eqref{two:fastint} give $\nu(G)\ge-c'd_p$,
where $c'$ is the maximum of $i+j+2(c+1)r$ over the monomials
$U^iY^jE^rX^sW^ta^w$ of $P_{\rm den}$. In particular $c'$ is independent of
$m_U,m_x,b,p$ and the input.

Fix $m_U>c'$, choose $m_x$ as in \eqref{two:small} with
$m_x>2v_2(Q)$, and impose $b>m_x v_2(Q)$ in addition to the previous
requirements. By \eqref{two:fastint} and the fact that $Q$ is a power
of two, $\nu(x^{m_x})\ge-m_x v_2(Q)>-b$. But
$\nu(U^{m_U})=-m_U d_p<\min(\nu(G),\nu(x^{m_x}))$.
This unique term of smallest valuation contradicts the integrality
of $v$. Consequently \eqref{two:good} holds at every prime and
\begin{equation}\label{two:slowint}
 U\in V_*\Z,\qquad Y\in\Z .
\end{equation}
\subsection{The remaining denominators}
By \eqref{two:slowint}, $B$ and all $M_\nu$ are pairwise coprime odd
positive integers. Consequently $C_N$ is coprime to $B$ and to each
$m_\nu$ with $\nu\notin\mathcal P$. Every prime divisor of $D_{\rm all}$
divides $B$, some $m_\nu$ or $C_N$.
Suppose $v_p(E)=-t_E<0$ and put $r_D=v_p(D_{\rm all})$. If
$t_E>r_D$, the integrality of $A$ implies $k(t_E-r_D)\le t_E$,
since otherwise $(D_{\rm all}E)^k$ would have strictly smaller
valuation than all the other terms in \eqref{two:base}.
In either case
\[
 p\mid D_{\rm all},\qquad t_E\le k r_D/(k-1).
\]
At $p=2$ we have $r_D=v_2(Q)$, since the unstripped moduli are
odd as well. All denominators in \eqref{two:fractions} are odd,
and the terms of their numerators other than $-E$ are integral by
\eqref{two:fastint} and \eqref{two:slowint}. Thus
$v_2(G)\ge-2v_2(Q)$, a bound also valid if $E$ is integral at two.
If $v_2(x)<0$, then $x^{m_x}$ has valuation at most $-m_x<-2v_2(Q)$,
contradicting \eqref{two:second}. Equation~\eqref{two:fastint} now
implies $x\in\Z$.

We rule out every prime with $v_p(E)=-t_E<0$.
\begin{enumerate}
\item If $p$ divides $B$ or a nonproduct denominator $m_\nu$,
then exactly one term in $\Psi_0$ has denominator of positive
valuation $s$. Its numerator has valuation $-t_E$. Since $p\nmid C_N$,
the corresponding summand of $C_N\Psi_0$ has valuation $-t_E-s$.
All other terms in \eqref{two:second} have valuation at least $-t_E$.
\item If $p\mid m_\nu$ for $\nu\in\mathcal P$, then $A_2$ is a unit
at $p$ by the formula following \eqref{two:residues}. If $t_E\le r_D$, only $A_2E$ in
\eqref{two:base} has negative valuation. Thus $t_E>r_D$.
Now $v_p(\Psi_1)\ge-r_D>-t_E$ and
$v_p(C_N\Psi_0)>-t_E$ since $p\mid C_N$ and the denominators of
$\Psi_0$ are units. The term $E$ in $G$ has strictly smallest valuation.
\item In the remaining case $p\mid C_N$ and all denominators in
\eqref{two:fractions} are units. Again $E$ has strictly smallest
valuation.
\end{enumerate}
All three cases contradict the integrality of $v$, so $E\in\Z$.
At each prime dividing a denominator in \eqref{two:fractions} all
other terms of $v$ are integral, and the coefficient of the fraction
with that denominator is a unit. Thus each individual fraction in
\eqref{two:fractions} is integral. In particular
\[
 \ell=(SX-E)/B\in\Z.
\]
Equation~\eqref{two:sign} gives $\tau\in\Z$.

\subsection{Choice of constants and the two implications}
To impose $Cb\mid L_0$ in addition to $CP_V\mid L_0$, include a
further fixed list of primes in Section~\ref{ib:sec:forward}.
The support of $2\Delta V_*$ is determined before $M$.
For each prime $p$ of that support include all prime factors of
the orders of the matrices in \eqref{two:matrix} modulo $p$ as
$s$ runs over the residues. Passing from $p^j$ to $p^{j+1}$ requires
at most multiplying the exponent by $p$, by expansion of
$(I+p^j T)^p$ for $j\ge1$.

For this enlarged list choose $M$, the gains, interpolation coefficients,
$D_{\rm amp}$, $V_*$ and $C_0$ as in Section~\ref{ib:sec:forward}.
Then choose $z_0,k$ and the constants $c,c'$ above, followed by
$m_U$ and $m_x$. Finally choose an even common multiple $b$ for
\eqref{two:matrix}, increasing it by a power of two to meet the size
conditions. Take
\[
             L_0=C\lcm(P_V,b)\prod_{f\in\mathcal F}k_f .
\]
This is divisible by $CP_V$ and $Cb$, and $C$ covers $Q,2\Delta$
and all nonzero differences of row slopes as required in
Lemma~\ref{ib:sieve}.
The bound in \eqref{two:small} fixes the finite exclusion of small $A$
independently of $a$.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:two}]
Suppose $u=A$ and $v$ are integral. We have proved that
$U,E,x,\tau$ are integral, $U\in V_*\Z$, $Y,W\in\Z$ and $A>1$.
The argument after \eqref{two:fast} gives a fast index $n\equiv1\bmod Q$
with $X\equiv D_n\bmod N_i$ on every row.
If $\tau\ge0$, then $\mathfrak A\ge0$ by \eqref{two:sign}.
The integrality of $\ell$ permits us to apply Lemma~\ref{ib:window},
giving $E=E_0$ and the outer bound \eqref{ib:window-out}.
The individual fractions in \eqref{two:fractions} are integral.
Thus Section~\ref{ib:sec:readouts} recovers every relation of the table,
giving $F(Z_1,\ldots,Z_d)=0$ with $Z_1=a$. By
Proposition~\ref{ib:source}, $a\in\mathcal K$.

Conversely for $a\in\mathcal K$ take an integer zero of $F$
with $Z_1=a$. In Section~\ref{ib:sec:forward} take $\xi$
large enough to ensure that the base $A$ exceeds the exclusion
threshold. As $j=\xi/C$ is a multiple of $b$,
$y+\omega t=\lambda^{j/b}$ realizes \eqref{two:power}.
That section gives integral $x,U,E,A$, rational roots $Y,W,w$,
positive $\tau$ and integrality of all fractions in
\eqref{two:fractions}. Thus $v\in\Z$ as required.
\end{proof}

\section{Number fields and the chord law}\label{sec:fields}
\subsection{Embeddings and integral bases}
For an arbitrary base field well order
its nonconstant polynomials, adjoin a root of each in order by quotienting by an irreducible factor and take
unions at limit stages. Repeat this operation countably many times.
The union is algebraic and algebraically closed since the coefficients
of any given polynomial occur together at a finite round.
In characteristic zero an irreducible
polynomial is relatively prime to its derivative. At each step of a
finite tower of simple extensions an embedding into an algebraic
closure thus has as many extensions as the degree of that step. The
product of these degrees is the dimension over the base, by taking
products of bases. A linear combination of the generators with
coefficients $1,h,h^2,\ldots$ separates all the embeddings for some
integer $h$, since each pair excludes just finitely many $h$. The
combination has at least as many conjugates as the dimension and so
generates the field. This argument works over any characteristic zero
base. Adjoining all the conjugates gives a finite normal extension in
which the embeddings over the base are automorphisms. Their common
fixed field is the base, since every conjugate of any element occurs
under an embedding.

Let $H/\Q$ have degree $b$. There are $b$
complex embeddings. For the root property of $\mathbb C$, the
modulus of a nonconstant polynomial tends to infinity at infinity,
hence attains a minimum. If the minimum is positive, translation and
division by the value there give $1+cz^r+O(z^{r+1})$ with $c\ne 0$.
For small $z$ on a ray with $cz^r<0$ real, the modulus decreases.

Scale a primitive element by a common
denominator of its monic equation to get an integral generator $\theta$.
Write $A$ for the elements of $H$ satisfying monic equations over
$\Z$. The ring generated over $\Z$ by finitely many such elements is
spanned over $\Z$ by the products of powers with exponents less than
the respective degrees. Multiplication by any element of the ring
is represented on this spanning list by an integer matrix. Subtract
the element times the identity and multiply by the adjugate. The
determinant annihilates the list, including $1$. This proves
integrality throughout the ring, hence also closure of $A$ under
the ring operations. The same argument works in any common extension.
A rational integral element is an integer by clearing a reduced
denominator in its equation.

The embedding matrix of the power basis of $\theta$ is Vandermonde,
with nonzero determinant. It diagonalizes multiplication, so that
trace and norm are the sum and product over all embeddings.
For $x\in A$ the characteristic polynomial of multiplication has
rational integral coefficients, hence lies in $\Z[X]$. Conversely
an integral characteristic polynomial suffices by the determinant
argument. The matrix $T=(\Tr(\theta^{i+j}))_{0\le i,j<b}$ is the
transpose of the embedding matrix times that matrix. Pairing with
the powers of $\theta$ gives
\[
 \Z[\theta]\subset A\subset (\det T)^{-1}\Z[\theta].
\]
Testing the finite coset representatives on the right modulo
$\Z[\theta]$ gives generators of $A$. To obtain a basis, clear the
common denominator, use integer division to obtain the positive
generator of the first coordinate ideal, eliminate that coordinate
and proceed by induction on the rest. Hence $A$ has a computable
integral basis $a_1,\ldots,a_b$. The field discriminant
$\Delta_H=\det(\Tr(a_i a_j))$ is a nonzero integer independent of
the basis, since a change of integral basis has determinant $\pm1$.

Retain each real embedding and take the real and imaginary parts
of one embedding from each complex conjugate pair. The image of $A$
is a full lattice in $\mathbb R^b$. The square of the determinant
before taking real and imaginary parts was $\Delta_H$. The map
$(z,\bar z)\mapsto((z+\bar z)/2,(z-\bar z)/(2i))$ multiplies the
absolute value of the determinant by $1/2$ for each pair. Thus the volume $V$ of a basis
parallelepiped is $2^{-r_2}\sqrt{|\Delta_H|}$, where $r_2$ is the
number of complex conjugate pairs.

\subsection{Local components}
For a prime $p$, the compatible sequences of residues modulo $p^j$
form $\Z_p$. The position of the first nonzero digit gives the
order, with $v_p(p)=1$, and units have compatible inverses. This
gives the absolute value $|x|_p=p^{-v_p(x)}$ on its fraction field
$\Q_p$. Truncations give density of $\Q$ and stabilization of each
digit gives completeness. A bounded sequence of vectors over $\Q_p$
has a convergent subsequence. After scaling to integral coordinates,
successively retain infinite subsequences agreeing modulo each
$p^j$ and take the diagonal subsequence.

On a degree $d$ extension $B/\Q_p$ take a coordinate maximum norm
$\|\,\cdot\,\|$ and put
\[
 |x|_B=|\det(m_x)|_p^{1/d},
\]
where $m_x$ denotes multiplication by $x$. This is multiplicative
and restricts to $|\,\cdot\,|_p$. On the coordinate unit sphere it
is continuous and bounded above and away from zero by the subsequence
property. Scaling by powers of $p$ yields
$c\|x\|\le |x|_B\le C\|x\|$ for positive $c,C$. Expanding powers gives
\[
 |x+y|_B^j\le C\|(x+y)^j\|
 \le (C/c)\max(|x|_B,|y|_B)^j.
\]
Indeed each binomial coefficient has absolute value at most one.
Taking $j$th roots and passing to the limit proves the ultrametric
inequality. These fields are complete. On passage to a larger finite
extension the determinant is raised to the relative degree, as one
sees on a relative basis. Thus the absolute values are compatible
with all embeddings. The order $v_B=-\log_p|\,\cdot\,|_B$ has value
group between $\Z$ and $d^{-1}\Z$. Write it as $e^{-1}\Z$.
The integer $e$ is the ramification index. A uniformizer has order
$1/e$ and generates the ideal of positive-order elements, since
division by it preserves nonnegative order on that ideal. Elements
of order zero have inverses in the ring of nonnegative orders, so
this ideal is maximal. The quotient by this ideal is called the residue field.

The ring $\mathcal O_B=\{x:|x|_B\le1\}$ consists of the elements
integral over $\Z_p$. For one inclusion, an element of larger
absolute value would give a unique dominant term in a monic
equation. For the other, norm comparison places the ring between
$p^j\Z_p^d$ and $p^{-j}\Z_p^d$ for some $j$. It has a basis over
$\Z_p$ by coordinate elimination, choosing a nonzero coordinate of
least order at each step. Multiplication on this lattice gives the
monic equation.

Factoring the minimal polynomial of $\theta$ over $\Q_p$ and
using the Euclidean identities for the distinct factors gives
\[
 H\otimes_{\Q}\Q_p=\prod_i B_i,\qquad
 d_i=[B_i:\Q_p],\qquad \sum_i d_i=b .
\]
The trace is the sum of the component traces. Moreover,
\begin{equation}\label{sha:localbasis}
 \sum_{j=1}^b\Z_p a_j=\prod_i\mathcal O_{B_i}.
\end{equation}
The inclusion from left to right follows by integrality. Approximate
a vector on the right by $y\in H$ in rational basis coordinates.
Sufficiently close approximants lie on the right, so their
multiplication polynomials have coefficients in $\Q\cap\Z_p$.
A common denominator $m$ prime to $p$ gives $my\in A$, hence $y$
lies on the left. This lattice is closed, proving equality.
We call $B_i$ unramified if its value group is $\Z$, and $H$
unramified at $p$ if this holds for each $B_i$.

\subsection{A bound using the trace dual}
For a component $B$ of degree $d$, let
\[
 \mathcal O_B^*=\{x:\Tr_{B/\Q_p}(x\mathcal O_B)\subset\Z_p\},
 \qquad j=1+v_p(d).
\]
If $x$ belongs to the dual and $v_B(x)\le-j$, then
$p^{-j}/x\in\mathcal O_B$, whereas
$\Tr_{B/\Q_p}(x\cdot p^{-j}/x)=d p^{-j}$ has order $-1$.
Consequently
\[
 p^j\mathcal O_B^*\subset\{x:v_B(x)>0\}\subsetneq\mathcal O_B.
\]
In an integral basis let $T_B$ be the trace matrix. It is invertible
by the embedding argument over a splitting field. The dual has
coordinate lattice $T_B^{-1}\Z_p^d$, so $p^jT_B^{-1}$ is integral
with nonunit determinant, since a unit determinant would give an
integral inverse. Thus $v_p(\det T_B)\le dj-1$. By
\eqref{sha:localbasis},
\begin{equation}\label{sha:discbound}
 v_p(\Delta_H)\le \sum_i\big(d_i(1+v_p(d_i))-1\big)
 \le b(1+\lfloor\log_p b\rfloor)-1 .
\end{equation}

In fact $p\nmid\Delta_H$ exactly when $H$ is unramified at $p$.
In an unramified component the positive-order elements are precisely
$p\mathcal O_B$, so $\mathcal O_B/p\mathcal O_B$ is a field of
dimension $d$ over $\F_p$. A finite field is generated by one
element. In its multiplicative group take, for each prime, the
highest prime power occurring in an element order, and extract an
element of that order by raising to the complementary power. Their
product has order the least common multiple $m$ of all orders,
by coprimality. All elements of the group satisfy $X^m=1$, so this
product generates the group. Its minimal polynomial over $\F_p$ is
separable, since an irreducible polynomial with zero derivative
would be a $p$th power. The embedding matrix argument now gives a
nonsingular trace pairing in the residue field, which is the
reduction of the integral trace pairing by reduction of multiplication
matrices. In a ramified component some element has order strictly
between zero and one, after multiplying by a power of $p$. Its
residue modulo $p\mathcal O_B$ is nonzero and nilpotent. Its product
with every residue is nilpotent and has trace zero, since the
successive kernels of powers of a nilpotent operator give a basis in
which it is strictly triangular. The reduced pairing is then singular.
Taking the product proves the claim.

\subsection{Unramified extensions and simple roots}
Let $B/\Q_p$ be unramified with residue field $\kappa$. Given a
finite extension $\kappa'/\kappa$, lift the monic minimal polynomial
of a generator to a monic $f\in\mathcal O_B[X]$. In $B[X]/(f)$
use the maximum absolute value of coefficients in the power basis.
It is multiplicative. Indeed, after scaling two nonzero elements by
powers of $p$ to norm one, their reductions have nonzero product in
$\kappa'$. Thus the quotient is a field. This norm equals the
determinant absolute value, since both are comparable with a
$\Q_p$ coordinate norm and one can compare arbitrary powers and
take roots. The field is unramified with residue field $\kappa'$.

A simple residue root of an integral polynomial $g$ lifts uniquely.
Starting with a representative $x$ of that root, if $g(x)$ is in
$p^j\mathcal O_B$ then $x-g(x)/g'(x)$ differs from $x$ by an
element of this ideal and has residual error in $p^{2j}\mathcal O_B$
by expansion. The derivative stays a unit. Completeness gives a
root, and the divided difference at two lifts is a unit, proving
uniqueness. Thus finitely many monic integral polynomials with
separable reductions split in a common unramified extension, by
first lifting a splitting field of the reductions. Every unramified
$B/\Q_p$ itself is generated by a root of such a polynomial. Lift the
minimal polynomial of a residue generator over $\F_p$ and lift its
root inside $B$. The preceding quotient construction shows that the
root generates an extension of degree $[\kappa:\F_p]=[B:\Q_p]$.
It follows that any finitely many such fields, with all their
conjugates, lie in one unramified extension. The same holds after
successive simple-root adjunctions. Subfields are unramified by
inclusion of value groups.

\subsection{The group law on a short cubic}\label{cur:law}
Over an algebraically closed field $k$ of characteristic different
from two and three let $E$ have equation
\[
            y^2=f(x)=x^3+ax+b
\]
with $f$ squarefree. Its projective closure has one point
$O=[0:1:0]$ at infinity. Since $f$ has simple roots it cannot be a
square in $k(x)$. Every rational function on $E$ has a unique
expression $A(x)+yB(x)$ with $A,B\in k(x)$.
A nonzero function has only finitely many zeros and poles. Away from
the poles of $A,B$ its finite zeros lie over zeros of
$A^2-fB^2\ne0$.

At $(c,d)$ with $d\ne0$ use $x-c$ as parameter, solving for $y$
coefficient by coefficient with multiplier $2d$. At $(c,0)$ use
$y$, solving for $x-c$ with multiplier $f'(c)$, so $x-c$ has
order two there. At $O$ use $u=-x/y$ and $v=-1/y$.
The equation $v=u^3+a u v^2+bv^3$ determines $v$ recursively
starting with $u^3$. Thus $x=u/v$ and $y=-1/v$ have orders $-2,-3$.
The order of a nonzero function is the first exponent of its Laurent
expansion in the given parameter. The expansion is nonzero since
multiplication by the conjugate reduces this assertion to a nonzero
rational function of the nonconstant series $x$.

A function regular at all finite points has $A,B$ polynomial.
Indeed, adding and subtracting its conjugate under $y\mapsto-y$
shows that $A$ and $yB$ are both regular. Even at a root of $f$
a pole of $B$ would have order at least two, whereas $y$ vanishes
to order one. The pole orders $2j$ and $2j+3$ of the monomials
$x^j$ and $x^j y$ are distinct, counting the constant with order
zero. In particular no function has a single simple pole at $O$
and no other pole. The same holds at any finite point $(c,d)$.
The function $(y+d)/(x-c)$ has a simple pole there, is regular
at every other finite point and has a simple pole at $O$.
For $d=0$ use the orders one and two. For $d\ne0$ the numerator
cancels the simple zero at $(c,-d)$. Subtracting a suitable
nonzero multiple would move a sole simple pole to $O$.

Form the free abelian group on the points modulo the vectors
$\sum_P\ord_P(g)P$ of nonzero rational functions $g$. These vectors
form a subgroup by multiplication. The map $P\mapsto[P-O]$
is injective by the simple pole calculation. The divisor of $x-c$
is $P+P'-2O$ with $P'=(c,-d)$ when $P=(c,d)$.
The function $y-mx-l$ has a triple pole at $O$ and its zeros have
the multiplicities of the roots of $f(x)-(mx+l)^2$. At nonzero
ordinate the other factor $y+mx+l$ is a unit. At zero ordinate
the polynomial has a simple root, and $y$ has order one while
$x-c$ has order two. Thus the three intersections sum to zero
in the indicated classes. Taking the tangent for repeated points
shows that the image is closed under addition as well as negatives.
This gives the abelian group law with identity $O$. A tangent has
slope $(3x^2+a)/(2y)$ if $y\ne0$ and is vertical otherwise.
These formulas preserve every field of definition.

Translation $\tau_T$ by $T=(h,l)$ is given generically by
\[
 m=\frac{y-l}{x-h},\qquad x'=m^2-x-h,\qquad y'=m(x-x')-y .
\]
Any rational projective coordinate formula on $E$ can be evaluated
locally after removing the common order in a local parameter. In
fact in the affine or infinity chart with parameter $s$ given by
one coordinate difference, the other difference is $s$ times a
polynomial quotient with denominator nonzero at the point. Expand
the equation in the two differences and collect terms divisible by
the second one, whose linear coefficient is nonzero. Hence any
polynomial vanishing at the point is divisible by $s$ with a quotient
of the same local kind. Repetition up to the order of vanishing
proves the assertion also for fractions, over the field of definition
of the formula and the point. Two extensions agree since the
two-row minors of their triples vanish identically.

At $T$ with $l\ne0$, use
$m=(x^2+hx+h^2+a)/(y+l)$ to obtain the tangent. At $-T$ the
slope has a pole, also when $l=0$, so the image is $O$. The inverse
formula, translation by $-T$, sends $T$ to $O$. As the composites
are the identity off finitely many points, the same holds everywhere
by the minors argument. Thus $O$ maps to $T$.

Addition has regular formulas near any given pair. Translate the
arguments separately so that they are affine with distinct abscissas,
use the ordinary slope formulas, and translate the result back by
the negative sum of the two constants. There are infinitely many
geometric points from which to choose the translations. At $(O,O)$
the result in the parameter $u=-x/y$ has linear part $u_1+u_2$,
by setting each argument equal to $O$ in turn. Thus multiplication
by $n\ge1$ has linear term $nu$ at $O$.
Write $[n]$ for repeated addition, using inversion for negative $n$
and $[0]P=O$. Translation carries a local parameter to a parameter,
since its inverse undoes the substitution and the positive orders
of the two substitutions multiply to one.

An isomorphism between short equations preserving $O$ likewise
preserves orders at $O$. Hence the possible pole orders above force
the pullbacks to be
\[
 x'=A x+B,\qquad y'=C y+D x+H,\qquad AC\ne0 .
\]
Substitution in the target equation and comparison in the basis
$1,y$ over $k(x)$ gives $D=H=0$. Comparing the quadratic and cubic
terms gives $B=0$, $C^2=A^3$. With $w=C/A$ we get $x'=w^2x$,
$y'=w^3y$ and $a'=w^4a$, $b'=w^6b$. Conversely such a scaling
preserves lines and hence the group law.

\section{A family of twists}\label{sec:twists}
\begin{prop}\label{prop:rank}
For every positive squarefree integer $D\equiv5\bmod 8$,
the group of rational points of $E_D:y^2=x^3-D^2x$ maps onto $\Z$.
\end{prop}

We compute the sign of a theta transformation and apply \textup{(B)}.
First we record the analytic facts used here and in the prime estimates.
If a function is complex
differentiable on a disk, its integral on the boundary of any triangle inside
is zero. In fact, dividing into four similar triangles and retaining one
whose integral has modulus at least one fourth of the original gives nested
triangles converging to a point $z$. Subtract the affine linear approximation
at $z$. The integral on the $n$th triangle now has bound
$o(2^{-n})O(2^{-n})$, proving the assertion. For $w$ inside the disk,
$(f(z)-f(w))/(z-w)$, filled in by $f'(w)$ at $w$, also has zero integral
on triangles. Split those meeting $w$ at that vertex, cut off triangles of
vanishing perimeter there and use continuity. Integration along segments
from a fixed point therefore gives a primitive. Integrate on a circle and
expand the kernel $1/(z-w)$ as a geometric series about its center.
This gives $2\pi i f(w)=\int f(z)\,dz/(z-w)$ and the Taylor expansion on
the open disk bounded by that circle. In particular agreement on an open
disk propagates along intersecting disks in a connected open set, since
a first nonzero Taylor coefficient makes a zero isolated.

\subsection{Characters}

Put $e(x)=\exp(2\pi i x)$ and $\epsilon(u)=(-1)^{(u-1)/2}$ for odd $u$.
For each odd prime $p$, let $\chi_p$ be the quadratic character,
extended by zero at multiples of $p$. Put $\chi_D=\prod_{p\mid D}\chi_p$.
Cyclicity of $\F_p^\times$ gives $\chi_p(a)\equiv a^{(p-1)/2}\bmod p$
for $p\nmid a$. For $1\le j\le(p-1)/2$, replace $ja$ by its
representative in $[-(p-1)/2,(p-1)/2]$. The absolute values are
distinct since $p\nmid a$ and $j+j'<p$. Multiplication gives
$\chi_p(a)=(-1)^h$ where $h$ counts the negative representatives.
For $a=2$ this count is $(p-1)/2-\lfloor p/4\rfloor$, giving
$\chi_p(2)=(-1)^{(p^2-1)/8}$, and $\chi_p(-1)=\epsilon(p)$.
For odd positive $a$ prime to $p$, the ordinary residues sum modulo two to
$\sum_j j-\sum_j\lfloor ja/p\rfloor$. Folding each negative
representative to its absolute value changes this parity once, so
$h\equiv\sum_j\lfloor ja/p\rfloor\bmod 2$.
For distinct odd primes $p,q$, the two sums for $(p,q)$ and
$(q,p)$ count the two sides of $jq=kp$ in the rectangle
$1\le j\le(p-1)/2$, $1\le k\le(q-1)/2$. Thus
\[
 \chi_p(q)\chi_q(p)=(-1)^{(p-1)(q-1)/4}.
\]
Multiplication over $q\mid D$ yields $\chi_p(D)=\chi_D(p)$ for
$p\nmid 2D$ since $D\equiv1\bmod4$, and $\chi_D(2)=-1$ since
the sign $(-1)^{(u^2-1)/8}$ is multiplicative on odd integers.

For a nontrivial character $\alpha$ on $\F_p^\times$ extended by
zero put $G(\alpha)=\sum_x\alpha(x)e(x/p)$. The sum of the
character vanishes by multiplication by a unit on which its value
differs from one. Substituting $x=ty$ in the squared absolute value gives
\[
 |G(\alpha)|^2=\sum_t\alpha(t)\sum_{y\ne0} e((t-1)y/p)=p.
\]
For $G=G(\chi_p)$, conjugation gives $G^2=p\chi_p(-1)$.
If $\alpha,\beta,\alpha\beta$ are nontrivial then
\[
 J(\alpha,\beta)=\sum_t\alpha(t)\beta(1-t)
   =G(\alpha)G(\beta)/G(\alpha\beta),\qquad |J(\alpha,\beta)|^2=p .
\]
Indeed in the product of the sums the terms with $x+y=0$ cancel.
For each $z=x+y\ne0$ put $x=zt$ and $y=z(1-t)$.

\subsection{Euler factors}
The local polynomials in \textup{(B)} are defined using a minimal
integral equation. Over $\Q$ the prime ideals of $\Z$ other than $(0)$
are $(p)$, and completion leaves the residue field $\F_p$
unchanged. At good reduction the trace is $p+1$ minus the number
of points including infinity. At positive orders of both $\Delta$
and $c_4$ the local polynomial is $1$. The coefficient at $p^j$
is the coefficient of $T^j$ in the reciprocal local polynomial.
The coefficient at $n$ is the product of these coefficients over
the exact prime powers of $n$, since the other constant terms are one.
Write a general Weierstrass equation as
\[
 y^2+a_1xy+a_3y=x^3+a_2x^2+a_4x+a_6.
\]
Put $b_2=a_1^2+4a_2$, $b_4=a_1a_3+2a_4$, $b_6=a_3^2+4a_6$ and
$4b_8=b_2b_6-b_4^2$. Expanding the last difference shows divisibility
of all coefficients by four. Completing the square gives the cubic
$x^3+(b_2/4)x^2+(b_4/2)x+b_6/4$. Sixteen times the product of the
squared root differences is
\[
 \Delta=-b_2^2 b_8-8b_4^3-27b_6^2+9b_2b_4b_6 ,
\]
as follows by substituting the coefficients in
$u^2v^2-4v^3-4u^3w-27w^2+18uvw$ for $x^3+ux^2+vx+w$,
obtained by multiplying the three squared differences.
Under $x=u^2x'+r,\ y=u^3y'+su^2x'+t$ these differences show
$\Delta'=\Delta/u^{12}$. This is also the general change preserving
infinity, by completing the square, removing the quadratic term
and applying Section~\ref{cur:law} to the short equations.

For $E_D$, $\Delta=64D^6$ has valuation zero or six at each prime.
No integral change of model can lower this valuation since a smaller
one would be negative. Between minimal integral models $u$ is a unit.
The transformed coefficients show that
$2s,3r-s^2,2t,r^3-D^2r-t^2$ are integral.
If $v_p(r)<0$, the term $r^3$ has order at most $-3$, strictly below
those of $D^2r$ and $t^2$, an impossibility. Now $3r-s^2$ and the
constant term give integrality of $s,t$ in turn. Thus the reductions
are isomorphic. Moreover $b'_2=12r/u^2$,
$b'_4=2(3r^2-D^2)/u^4$, so $c'_4=(b'_2)^2-24b'_4=48D^2/u^4$.
At $p\mid 2D$, both $c'_4$ and $\Delta'$ have positive order, giving
local polynomial one. At $p\nmid 2D$ we get $1-a_pT+pT^2$ with
\[
 a_p=p+1-\#E_D(\F_p)=-\chi_D(p)\sum_z\chi_p(z^3-z),
\]
by setting $x=Dz$ and counting the square roots.
For $p\equiv3\bmod4$, opposite summands cancel.
For $p\equiv1\bmod4$, choose $\psi$ of order four. Then
$\sum_{z^2=t}\chi_p(z)=\psi(t)+\bar\psi(t)$ since $\psi^2=\chi_p$
and $\chi_p(-1)=1$. Substitution in
$\sum_z\chi_p(z)\chi_p(z^2-1)$ gives untwisted trace
$-2\operatorname{Re}J(\psi,\chi_p)$, where the Jacobi sum is a
Gaussian integer of norm $p$.

We determine its sign for $p\equiv1\bmod4$. The group law on
$E_1$ over $\F_p$ is given by the same chord and tangent formulas
(see also Section~\ref{sec:local}). The four points killed by two
are rational. Choose $i^2=-1$ in $\F_p$.
The point $(i,1-i)$ belongs to $E_1$ since $(1-i)^2=-2i$.
Its doubled abscissa $(i^2+1)^2/(4(1-i)^2)$ is zero, so its
double is $(0,0)$. The four points killed by two and their
translate by this point form a subgroup of order eight.
Thus for untwisted trace $2a$ we have $a\equiv(p+1)/2\bmod4$.
Writing $p=a^2+b^2$ from the Jacobi sum, $a$ is odd and $b$ even.
If $p\equiv1\bmod8$, then $a\equiv1$, $b\equiv0\bmod4$.
If $p\equiv5\bmod8$, then $a\equiv3$, $b\equiv2\bmod4$.
In both cases $a+b\equiv1\bmod4$.

Gaussian integers are Euclidean by rounding both coordinates of a
quotient, leaving squared distance at most $1/2$. Division and
back substitution give B\'ezout's identity, hence the prime divisor
property and unique factorization by induction on norm. At odd norm
a unique associate $a+ib$ has $a$ odd, $b$ even and $a+b\equiv1\bmod4$.
Call it primary. Primary elements multiply, since $2bb'$ vanishes
modulo four. The factorization of $p\equiv1\bmod4$ just obtained gives
two conjugate primary primes, distinct up to units since $a,b$ are
nonzero and unequal in absolute value. For $p\equiv3\bmod4$ norm $p$
is impossible modulo four, so $p$ stays prime, with primary associate
$-p$. These exhaust the odd Gaussian primes since each divides its
rational norm.

Sum over primary $z$ with weight $z\chi_D(z\bar z)$ and denominator
$(z\bar z)^s$. At a split prime the two geometric series give
denominator $1-2a\chi_D(p)p^{-s}+\chi_D(p)^2p^{1-2s}$.
At an inert prime the element $-p$ of norm $p^2$ gives denominator
$1+\chi_D(p)^2p^{1-2s}$. Thus every prime dividing $2D$ contributes
one. By unique factorization the coefficient at each norm is
precisely that of the Dirichlet series in \textup{(B)}. Conjugation
cancels the imaginary parts of the weights. Taking both signs and
using $\epsilon(a+b)$ to select the primary associate gives
\[
 L(E_D,s)=\tfrac12\sum_{a\ \mathrm{odd},\ b\ \mathrm{even}}
 \frac{a\epsilon(a+b)\chi_D(a^2+b^2)}{(a^2+b^2)^s}
 \qquad(\Re s>3/2).
\]
The shell $\max(|a|,|b|)=j$ contains $O(j)$ points, which proves
absolute convergence.

\subsection{Central zero}
Put $m=4D$, $c=2/m^2$. Set
$f(a,b)=\epsilon(a+b)\chi_D(a^2+b^2)$ for $a$ odd and $b$ even
and $f(a,b)=0$ otherwise. Introduce
\[
 F(y)=\sum_{a,b\in\Z} a f(a,b)\exp(-\pi y(a^2+b^2))
 \qquad(y>0).
\]
We first calculate
\[
 \sum_{a,b\bmod m}f(a,b)e((ka+lb)/m)
 =\begin{cases}
 m i^k\chi_D(k^2+l^2)& k,l\text{ odd},\\
 0&\text{otherwise}.
 \end{cases}
\]
By the Chinese remainder decomposition, the factor at four is
$\sum_{a=1,3}\sum_{b=0,2}i^{a+b-1+ka+lb}$ since $D\equiv1\bmod4$.
This is $4i^k$ for odd $k,l$ and zero otherwise.
At $p\mid D$ write $u$ for the inverse of $m/p$ modulo $p$ and
$e_p(x)=e(x/p)$ on $\F_p$. The two frequencies become $uk,ul$.
For $G=G(\chi_p)$,
\[
 \chi_p(z)=G^{-1}\sum_{t\ne0}\chi_p(t)e_p(tz),\qquad
 \sum_x e_p(tx^2)=\chi_p(t)G\quad(t\ne0)
\]
by substitution and by counting square roots, respectively.
Expand $\chi_p(a^2+b^2)$ by the first identity, complete the two
squares and apply the second. The factor at $p$ becomes
\[
 G\sum_{t\ne0}\chi_p(t)e_p\big(-u^2(k^2+l^2)/(4t)\big)
 =p\chi_p(k^2+l^2)
\]
by substituting $1/t$ and using $G^2=p\chi_p(-1)$.
This calculation includes $k^2+l^2=0$ in the residue field.

With kernel $e(-x\xi)$ the transform of $\exp(-\pi yx^2)$ is
$y^{-1/2}\exp(-\pi\xi^2/y)$. The value at zero follows by squaring
the integral and using polar coordinates. Differentiating the transform
and integrating by parts gives its derivative as $-2\pi\xi/y$ times
itself. Multiplication by $x$ on the original side thus adds the factor
$-i\xi/y$ on the transform side. Periodize the product Gaussian
times its first coordinate on $m\Z^2$. Splitting the integral into
translated squares gives its Fourier coefficients at $(k,l)$ as
\[
 -\frac{ik}{m^3 y^2}\exp\big(-\pi(k^2+l^2)/(m^2y)\big).
\]
The periodization and the Fourier series converge uniformly on
compact boxes by Gaussian decay. To check equality, convolve their
difference in each rescaled coordinate with
$n^{-1}|\sum_{r=0}^{n-1}e(rt)|^2$. These kernels have integral one
and are uniformly $O(1/n)$ outside any fixed neighborhood of zero
modulo one by the geometric sum. Uniform continuity gives convergence
of the convolutions to the difference. Each convolution is zero since
the difference has all Fourier coefficients zero and the kernels are
finite sums.

Evaluating the series on the residue classes with weights $f$ gives
\[
 F(y)=\frac{1}{m^2 y^2}\sum_{k,l\ \mathrm{odd}} k\epsilon(k)\chi_D(k^2+l^2)
 \exp(-\pi(k^2+l^2)/(m^2y)).
\]
Put $k=a+b,l=a-b$. Exactly the pairs of opposite parity occur.
Swapping $a,b$ changes the sign of $l$ and preserves the summand,
so it suffices to double the part with $a$ odd and $b$ even.
There $\epsilon(a-b)=\epsilon(a+b)$, so the $b$ term of $k$ cancels
on reflection of $b$. Now $k^2+l^2=2(a^2+b^2)$ and $\chi_D(2)=-1$,
giving
\[
 F(y)=-c y^{-2}F(c/y).
\]
Thus $F$ decays exponentially at infinity and faster than every
power at zero. Its integral on $(0,\infty)$ is its own negative
by the substitution $y=c/t$, hence zero. For $\Re s>3/2$ termwise
integration by absolute convergence gives
\[
 \int_0^\infty F(y)y^{s-1}\,dy=2\pi^{-s}\Gamma(s)L(E_D,s),
 \qquad\Gamma(s)=\int_0^\infty e^{-t}t^{s-1}\,dt.
\]
Indeed the sum of the absolute integrals is bounded by a constant
times the absolutely convergent lattice sum with numerator $|a|$ at
$\Re s$. The same decay of $F$ makes the left side entire, since the
power series for $\exp((s-s_0)\log y)$ is absolutely dominated on
$|s-s_0|\le R$ by $\max(y^R,y^{-R})$. The corresponding expansion
with $R<\Re s_0$ gives holomorphy of $\Gamma$ on the right half-plane.
The identity continues there by \textup{(B)} and uniqueness of power
series. At $s=1$ we get $L(E_D,1)=0$ since $\Gamma(1)=1$.
The Dirichlet series tends to one on the positive real axis by
absolute convergence at $s=2$. Its order of vanishing at one is
therefore a positive integer.
By \textup{(B)}, the torsion quotient of $E_D(\Q)$ has a basis
of positive size. The quotient map followed by projection to the
first basis coordinate proves Proposition~\ref{prop:rank}.\qed

\section{Two square classes}\label{sec:squares}
For an odd prime $p$ and a rational $p$-adic unit $u$ put
$[u/p]=(1-\chi_p(u))/2$ in $\F_2$, reducing $u$ modulo $p$ and
dividing the integer numerator by two before taking its parity.
For a positive odd squarefree denominator add the bits at its prime
divisors. For $u,v\in\Q^\times$ write $u\sim v$ if $u/v$ is a
square in $\Q^\times$, and let $\sfq(v)$ be the unique signed
squarefree integer in its class, obtained from the sign and the
primes of odd order.

Let $b\in\Q^\times$, $\tau\in\Q$, and let $M>1$ be an integer. Set
$\Lambda=1+M\tau$, $g=1+M\Lambda$ and $W=\Lambda g$, with $W\ne0$.
Use rational $s,t$ and require
\begin{equation}
 W(1-b)(s^4-b^2)(t^4-b^2)\sim1,\qquad
 (s^2+b)(t^2+b)\sim\Lambda. \label{eq:squaretest}
\end{equation}
If $v_p(W)=0$, then $v_p(b)$ cannot be negative and odd. Otherwise
$1-b$ has odd order, whereas $s^4-b^2$ and $t^4-b^2$ have even
orders since the two orders in each difference are distinct.
If $\tau$ is an integer at most $-1$, then $\Lambda,g<0$ and $W>0$.
For $b>0$ the product in the second test is positive. For $b<0$
divide the first product by the positive number
$W(1-b)(s^2-b)(t^2-b)$ to obtain the same conclusion. Thus the
tests imply $\tau\ge0$ whenever $\tau\in\Z$.

\begin{lem}\label{lem:squares} Suppose $0<b<1,\ \Lambda,g>0$ and the three positive integers
\[
 j=\operatorname{sf}(b),\qquad k=\operatorname{sf}(g(1-b)),\qquad d=\operatorname{sf}(\Lambda)
\]
are pairwise coprime, congruent respectively to $7,1,1$ modulo eight. Require
\[
 [k/p]=[d/p]=0\ (p\mid j),\quad [j/p]=0\ (p\mid k),\quad
 [-j/p]=[k/p]=0\ (p\mid d).
\]
Then \eqref{eq:squaretest} has a solution in $\Q^2$.
\end{lem}
The proof occupies the rest of this section.

\subsection{A one-sided descent}
For a positive squarefree $D\equiv5\bmod8$ choose a point mapping
to one by Proposition~\ref{prop:rank}. Adding a point killed by two
leaves this image unchanged. Write $e_1=0,e_2=D,e_3=-D$.
For such a point $(x,y)$ take the square classes of $x,x-D$.
Translation by $(e_i,0)$ changes $x$ to
\[
 x'=e_i+\frac{(e_i-e_j)(e_i-e_k)}{x-e_i},
 \qquad \{i,j,k\}=\{1,2,3\},
\]
by the chord formula. The multiplier on $x-e_i$ up to squares is
$(e_i-e_j)(e_i-e_k)$, and on $x-e_j$ it is $e_i-e_j$ since
\[
 \frac{x'-e_j}{x-e_j}
 =\frac{(e_i-e_j)(x-e_k)}{(x-e_i)(x-e_j)}\sim e_i-e_j.
\]
Thus the three translations multiply the two classes by
$(-1,-D),(D,2),(-D,-2D)$, respectively.
The signs of $x,x-D$ agree since $x>D$ or $-D<x<0$. Moreover
$v_2(x)$ is even. A negative order occurs three times in
$x(x-D)(x+D)$, and a positive order occurs only in $x$.
Translation by $(0,0)$ if needed therefore makes both classes
positive, and translation by $(D,0)$ if needed makes the second
order even at two. At every odd prime outside $D$ the three orders
are either equal and negative or at most one is positive. The product
is a square, so the normalized representatives $B,C$ both divide $D$.

They cannot both be one. Otherwise all three $x-e_i$ are squares.
Choose $r_i^2=x-e_i$ with $r_1r_2r_3=-y$ and put
$S=\sum_i r_i$, $T=\sum_{i<j}r_ir_j$. Then
\[
 x+T-e_i=(r_i+r_j)(r_i+r_k),\qquad
 (r_1+r_2)(r_2+r_3)(r_3+r_1)=ST+y.
\]
The factors are nonzero since the $e_i$ are distinct.
Hence $(x+T,-y-ST)$ is a point on the curve. The line of slope
$-S$ through $(x,-y)$ is tangent there. Indeed $S^2=3x+2T$ and
$T^2=\sum_{i<j}(x-e_i)(x-e_j)-2Sy=3x^2-D^2-2Sy$, so
\[
 (x+z)^3-D^2(x+z)-(-y-Sz)^2=z(z-T)^2.
\]
The original point would be a double, contrary to its image in $\Z$.

Write $B=\prod p^{a_p}, C=\prod p^{c_p}$ over $p\mid D$ and form
binary matrices
\[
 A_{pv}=[v/p]\ (p\ne v),\qquad A\mathbf1=0,\qquad
 Y=\operatorname{diag}([-1/p]),\qquad Z=\operatorname{diag}([2/p]).
\]
Here $A\mathbf1=0$ specifies the diagonal by requiring zero row sums.
We claim that
\begin{equation}
 Aa=Yc,\qquad Ac=Yc+Za. \label{eq:bits}
\end{equation}
Fix $p\mid D$. If $v_p(x)<1$, the three factors have the same
leading term, so the orders are even and the unit parts are squares
modulo $p$. If $v_p(x)\ge1$, exactly one of $x,x-D,x+D$ has order
greater than one. Two cannot, by subtraction, and three orders one
would sum to an odd number. The other two orders are one and the
remaining one is even. On dividing the two factors of order one
by $D$, their residues are $-1,1$ when $x$ has higher order,
$1,2$ when $x-D$ does, and $-1,-2$ when $x+D$ does.
The third square class follows from the product. This gives
the following classes of units modulo $p$.
\[
\begin{array}{c|cc|cc}
 \text{case}&a_p&c_p&B/D^{a_p}&C/D^{c_p}\\\hline
 v_p(x)<1&0&0&1&1\\
 v_p(x)>1&0&1&-1&-1\\
 v_p(x-D)>1&1&0&1&2\\
 v_p(x+D)>1&1&1&-1&-2
\end{array}
\]
The bits of the last two columns are $(Aa)_p,(Ac)_p$, since
$[B/D^{a_p}\,/p]=\sum_{v\ne p}[v/p](a_v+a_p)$ and likewise for $C$.
The table proves \eqref{eq:bits}. It follows that the system has a
nonzero solution realized by a point. If its nonzero solution is
unique, that solution is realized.

\subsection{Forcing the vector on both curves}
Let $J,K,R$ be the prime sets of $j,k,d$. Choose $p_*\in J$,
possible since $j\equiv7\bmod8$. Put $y_p=[-1/p]$ and $z_p=[2/p]$.
Any specified residue class among the units modulo eight and
quadratic characters at finitely many distinct odd primes can be
realized by arbitrarily large primes. At each odd prime both signs
occur by cyclicity. Combine the chosen residues by B\'ezout's
identity and apply Lemma~\ref{lem:ap} to that fixed progression.

Choose successively three new primes $q_i\equiv3\bmod8$ with
$[q_j/q_i]=0$ for $i<j$, prescribing
\[
\begin{array}{c|ccc}
 & [q_1/p] &[q_2/p] &[q_3/p]\\\hline
 J\setminus\{p_*\}&1+y_p&0&0\\
 \{p_*\}&\text{chosen so }[q_1/j]=1&0&0\\
 K&0&0&[d/p]\\
 R&y_p&0&0
\end{array}
\]
Use the four groups $J,\{q_1\}\cup K,\{q_2\}\cup R,\{q_3\}$,
numbered from zero and centered at $p_*,q_1,q_2,q_3$, respectively.
For each noncentral prime $p$, choose a distinct new prime
$\ell_p\equiv1\bmod8$ with bit one against $p$ and its center,
and zero against the other primes of the four groups and all
preceding auxiliary primes. These bits are symmetric by reciprocity.
Define
\[
 n=j q_1q_2q_3\prod_p\ell_p,\qquad D_\nu=n(kd)^\nu\quad(\nu=0,1).
\]
Both numbers are squarefree and $5\bmod8$. For $D_0$ omit $K,R$
from the groups but retain every $\ell_p$.

In a row of $Av$ write the sum as $\sum_{u\ne p}[u/p](v_u+v_p)$.
The row of $\ell_p$ in both equations has right side zero.
If $p$ is present, this equates the two entries at $p$ to those at
its center. If $p$ is absent, it equates the entries at $\ell_p$ to
the center's. For present $p$ the row of $p$ determines the two
entries at $\ell_p$ since these occur with coefficient one.
It remains to sum the rows within each group. The internal differences
vanish. The two contributions from $\ell_p$ cancel for present $p$,
and for absent $p$ the single contribution vanishes. Together with
the noncentral rows the four sums recover the four central rows.

The six aggregate bits above the diagonal, in order $01,02,03,12,13,23$,
are $1,0,0,0,0,0$. For the first three this follows from $[q_1/j]=1$,
$[q_2/j]=[q_3/j]=0$ and the hypotheses at $J$. For $12$ the extra
terms when $\nu=1$ are
\[
 [d/q_1]=[-1/d]=0,\qquad [q_2/k]=0,\qquad [d/k]=[k/d]=0
\]
by reciprocity and the prescribed bits. For $13,23$ they are
$[q_3/k]=[d/k]=0$ and $[q_3/d]=0$.
Each group product is $3\bmod4$, so the reverse bits are complementary.
The four products modulo eight are $7,3,3,3$. Thus the reduced matrices are
\[
 A'=\begin{pmatrix}1&1&0&0\\0&0&0&0\\1&1&0&0\\1&1&1&1\end{pmatrix},
 \quad Y'=I,\qquad Z'=\operatorname{diag}(0,1,1,1).
\]
Since $(A')^2=A'$, substitution of $c'=A'a'$ gives $Z'a'=0$.
The unique nonzero choice is $a'=(1,0,0,0)^t$, $c'=(1,0,1,1)^t$.

The next table gives the two left sides at each present
noncentral $p$ after inserting the indicated entries at $\ell_p$.
\[
\begin{array}{c|c|cc}
 p&(a_{\ell_p},c_{\ell_p})&(Aa)_p&(Ac)_p\\\hline
 J\setminus\{p_*\}&(0,z_p)&1+y_p+1&1+y_p+1+z_p\\
 K &(0,0)&[j/p]&[j/p]+[q_2/p]+[d/p]+[q_3/p]\\
 R &(0,1)&[j/p]&[q_1/p]+[k/p]
\end{array}
\]
In the $R$ row the first entry is $y_p$ since $[-j/p]=0$.
The pairs of left sides are therefore
$(y_p,y_p+z_p),(0,0),(y_p,y_p)$, exactly the required right sides.
The absent-prime rule gives the same auxiliary entries.
The two curves consequently realize
\[
 B=j,\qquad C_\nu=j q_2q_3 d^\nu
 \prod_{p\in J\setminus\{p_*\}}\ell_p^{z_p}\prod_{p\in R}\ell_p .
\]
At the point on $E_{D_\nu}$ write $x=bu^2$ and set
$s_\nu=y/(u(x-D_\nu))$. Then
\[
 s_\nu^2=b\,\frac{x+D_\nu}{x-D_\nu},\qquad
 s_\nu^4-b^2=\frac{4b^2 xD_\nu}{(x-D_\nu)^2}\sim bD_\nu,\qquad
 s_\nu^2+b=\frac{2bx}{x-D_\nu}\sim2C_\nu .
\]
Take $s=s_0,t=s_1$. Since $D_0D_1\sim kd\sim W(1-b)$ and
$C_0C_1\sim d\sim\Lambda$, both tests \eqref{eq:squaretest} hold.
Empty products for $K$ or $R$ equal one. This proves
Lemma~\ref{lem:squares}.\qed

\section{Two cyclic groups}\label{sec:points}
Write $F=\Q(\sqrt2)$ and let $\sigma$ be its nonidentity automorphism. Fix
\[
 \delta=75-53\sqrt2,\qquad E_0:\ y^2=x^3-25x,\qquad
 E:\ y^2=x^3-\delta^2x .
\]

\begin{lem}\label{lem:cyclic}
There are positive integers $m_Q,m_E$ and points $Q,P$ of infinite order with
\[
 [m_Q]E_0(\Q)=\Z Q,\qquad [m_E]E(F)=\Z P.
\]
For either generator $T$, the logarithmic height of $x([n]T)$ is
$c_T n^2+O(1)$ with $c_T>0$, counting $x(O)$ as infinity.
\end{lem}

\begin{proof}
For $b\ne0$ put $C_b:y^2=x^3+bx$ with the law of Section~\ref{cur:law}.
Consider
\[
 f_b:C_b\longrightarrow C_{-4b},\quad
 (x,y)\longmapsto(x+b/x,y(1-b/x^2)).
\]
The square of the second coordinate is $(x+b/x)(x-b/x)^2$.
Send $O$ and $(0,0)$ to $O$. We verify additivity by following
the three intersections with a line, counted with multiplicity.
Opposite points map to opposite points. For a line $y=mx$ the
other two abscissae satisfy $x^2-m^2x+b=0$. Their images have
abscissa $m^2$ and opposite ordinates $m(x-b/x)$. At a double
root $x=b/x$, the common ordinate is zero.

For a line $y=mx+t$ with $t\ne0$ put $v=m+t/x$ at an intersection.
Its image $(X,Y)$ satisfies
\[
 X=v^2,\qquad Y=v(x-b/x)
   = (m-b/t)X+t+bm^2/t .
\]
Indeed $Y-mX=t-b(v+m)/x=t-b(v^2-m^2)/t$.
Substituting $x=t/(v-m)$ into $v^2=x+b/x$ gives
\[
 v(v^2+2bm/t)=(m+b/t)v^2+t+bm^2/t.
\]
Let $G(v)$ be the left side minus the right side, and put
$P(x)=x^3+bx-(mx+t)^2$. Multiplication gives
\[
 (v-m)^3P(t/(v-m))=-t^2G(v),\qquad G(m)=-t.
\]
Since $x\ne0$ and $dv/dx=-t/x^2\ne0$, multiplicities are preserved.
For the three values $v_j$ the
polynomial $\prod_j(X-v_j^2)$ is therefore
\begin{align*}
 &X(X+2bm/t)^2-\big((m+b/t)X+t+bm^2/t\big)^2\\
 &\hspace{2em}=X^3-4bX-\big((m-b/t)X+t+bm^2/t\big)^2.
\end{align*}
The first expression follows by multiplying the monic cubic in $v$
by its negative at $-v$ and setting $X=v^2$. Thus the three images
are exactly the intersections with the indicated line, including
multiplicities. The chord and tangent law proves additivity.

Follow $f_{-4b}$ by division of the two coordinates by $4,8$, a
scaling back to $C_b$, and call the result $g_b$. Substitution gives
\[
 x(g_bf_b(x,y))=\frac{(x^2-b)^2}{4y^2}
 =\left(\frac{3x^2+b}{2y}\right)^2-2x .
\]
Both $g_b f_b$ and doubling send $O$ and the three points of
ordinate zero to $O$. Elsewhere they agree up to sign. Thus
for every $R$ one of $R,-R$ maps to $2R$, giving
$\operatorname{im}(g_b f_b)=2C_b$. The formula for $f_{-4b}$
also gives $\ker g_b=\{O,(0,0)\}$.

The following elementary computation gives the index of doubling.
For either curve use the homomorphism to square classes given by $x$,
with values $1,b$ at $O,(0,0)$ on $C_b$. Indeed, a line $y=rx+t$
cuts out three abscissae of product $t^2$ for $t\ne0$. For $t=0$
the two nonzero ones have product $b$, and vertical lines give
inverse pairs. On $C_{-4b}$ the kernel equals $\operatorname{im} f_b$.
The image has square abscissa $(y/x)^2$ when this is nonzero, and
a point $(X,Y)$ with $X=u^2\ne0$ lifts via
$x=(X+Y/u)/2$, $y=ux$, since $(X+Y/u)(X-Y/u)=4b$.
The point $(0,0)$ lifts exactly when $-b$ is square, equivalently
when its class $-4b$ is trivial. Interchanging the curves gives
the same assertion for $g_b$, since division by four preserves
square classes. For $b=-D^2$, both $(\pm D,0)$ map to $(0,0)$,
so $\ker g_b\subset\operatorname{im}f_b$. Consequently
\[
 [C_b:2C_b]=[C_b:\operatorname{im}g_b]\,
 [C_{-4b}:\operatorname{im}f_b],
\]
the product of the two square class image sizes. Indeed $g_b$
identifies the second quotient with $\operatorname{im}g_b/2C_b$.
All groups in this computation are taken over the field in question.

The ring $\Z[\sqrt2]$ is Euclidean for the absolute norm. Rounding
the two coefficients of a quotient leaves absolute norm at most
$1/4+2/4<1$. Division gives unique factorization as for integers.
Its units are $\pm(1+\sqrt2)^j$. Adjust a unit to $[1,1+\sqrt2)$
by such factors. Its conjugate has absolute value at most one.
The coefficient of $\sqrt2$ has absolute value at most one.
If it is $1$, the integer part must be zero, giving norm $-2$.
If it is $-1$, the conjugate is too large. The remaining unit is $1$.
In particular totally positive units are squares.

Take $b=-D^2$, first with $D=\delta$ over $F$, then with $D=5$
over $\Q$. Here and in the common factor estimate below, valuations
at prime elements are their exponents in the Euclidean ring. Thus
$v_{\sqrt2}(2)=2$. For $B=b,-4b$ all prime valuations of $B$ are even. An odd valuation of
$x$ on $C_B$ forces $2v(x)=v(B)$, since otherwise the terms of
$x^3+Bx$ have unequal odd orders. For $D=\delta$ both embeddings are
positive and the norm is $7$. On $C_b$ the image therefore has at
most eight classes, represented by products of $-1,1+\sqrt2,\delta$
with exponents zero or one. Indeed $\delta$ is prime by its norm,
and no other prime can occur with odd order. The points killed by two give $\{\pm1,\pm\delta\}$.
For $\beta=-5+4\sqrt2$ the identity $\beta^3-\beta=-8\delta$
gives $(-\delta\beta)^3-\delta^2(-\delta\beta)=8\delta^4$.
The point $(-\delta\beta,2\sqrt2\,\delta^2)$ has abscissa of
opposite signs in the two embeddings. Its class times the four
preceding classes gives four further classes. This gives
all eight. On $C_{4\delta^2}$
nonzero abscissae are totally positive. At $\sqrt2$ the required
valuation for an odd order would be two. At $\delta$ it would be
one, requiring $(x/\delta)^2+4=0$ modulo $\delta$. The quotient by
$\delta$ has seven elements since multiplication by $\delta$ on
$\Z[\sqrt2]$ has determinant seven. But $-4\equiv3\bmod7$ is a
nonsquare in $\F_7$. All valuations are
therefore even, and the residual unit is totally positive, hence a
square. Thus the second image is trivial.
For $D=5$ over $\Q$ the first image is $\{\pm1,\pm5\}$.
The second is contained in $\{1,2,5,10\}$ and includes $5$ by
$(20,100)$. If $x=2r^2/s^2$ with $\gcd(r,s)=1$, then
$(ys^3/(2r))^2=2r^4+50s^4$. The left side is the square of an integer.
Modulo five we get $5\mid r$ and divisibility of that integer
by five. Division by $25$ and reduction again give $5\mid s$, a
contradiction since $2$ is nonsquare modulo five. The class $10$
would also give the class $2$ after multiplication by $5$.
The index of doubling in both groups is therefore eight.

For primitive coordinates $[r:s]$ over the indicated Euclidean ring
let $h$ be the average of $\log\max(|r|,|s|)$ over the real embeddings.
The norm of a unit has absolute value one, so this is well defined.
It is nonnegative since the product of the absolute values of a
nonzero coordinate is a positive integer.
In the quadratic case multiply by a unit to bring the difference of the
two logarithms within $2\log(1+\sqrt2)$ of zero. Bounded height now
bounds both embeddings and hence both integer coefficients. In either
field bounded height gives a finite set. Let $h_x$ be $h$ of the
abscissa, with $[1:0]$ at $O$.

For abscissae $[r:s],[t:u]$ of $T,R$, the abscissae of $T+R,T-R$
are the roots of
\[
 (ru-ts)^2X^2-2(ru+ts)(rt+bsu)XY+(rt-bsu)^2Y^2 .
\]
For distinct finite $x,x'$ the sum of the roots is
$2(y^2+y'^2)/(x-x')^2-2(x+x')=2(x+x')(xx'+b)/(x-x')^2$.
Their product follows by subtracting $4y^2y'^2/(x-x')^4$
from the squared half-sum, using
$(x+x')^2(xx'+b)^2-4xx'(x^2+b)(x'^2+b)=(x-x')^2(xx'-b)^2$.
The equal and infinite cases follow by doubling and the identity law.
For example at the same finite abscissa $x$ the leading coefficient
vanishes, and the form is
$Y\big((x^2-b)^2Y-4x(x^2+b)X\big)$ up to a scalar, accounting also
for a double root at infinity when the ordinate is zero.
At a real place the largest coefficient is bounded above and below by
positive constants times $\max(|r|,|s|)^2\max(|t|,|u|)^2$.
Normalize both maxima to one and use compactness. Simultaneous
vanishing would give equal finite abscissae $x$ with $x^2=b$ and
$-8bx=0$. Thus also only primes dividing $2b$ can divide all coefficients.
At a fixed such prime, divisibility by its $2k$th power would give
equal projective coordinates modulo its $k$th power. They must belong
to the finite chart since otherwise $rt-bsu$ is a unit.
Then $x\equiv x'$, $x^2\equiv b$ modulo that power, and for $k>v(b)$
the middle coefficient up to a unit is $-8bx$ modulo the same power
with $v(x)=v(b)/2$. This bounds $k$. Removing a common factor changes
the average logarithm by a bounded amount, since its norm is bounded.
Conversely the product of primitive linear factors is primitive by
reduction modulo primes, and its largest coefficient at each real place
is comparable with the product of the two maxima by compactness. Thus
\[
 h_x(T+R)+h_x(T-R)=2h_x(T)+2h_x(R)+O_b(1).
\]
Taking $R=T$ gives convergence of $\widehat h(T)=\lim_{j\to\infty}
4^{-j}h_x([2^j]T)$ with bounded error from $h_x$, since successive
differences are $O_b(4^{-j})$. The limiting identity is exact.
Its second difference along multiples of $T$ is $2\widehat h(T)$,
hence $\widehat h([n]T)=n^2\widehat h(T)$. Height zero is equivalent
to torsion by the finiteness just proved.

Choose eight representatives $R$. Write $T=R+2T'$.
Then $\widehat h(T')\le(\widehat h(T)+\widehat h(R))/2$, by the
parallelogram identity and nonnegativity. Iteration enters the finite
set of height at most one plus the largest representative height.
These points and the representatives generate. A relation subgroup
of $\Z^r$ is finitely generated by projecting on one coordinate, taking
a lift of its positive generator if nonzero, and inducting on the kernel.
Integer row and column division diagonalizes the relation matrix.
A nonzero remainder gives a smaller positive pivot until its row and
column can be cleared, after which one proceeds on the remaining block.
This expresses the group as a direct sum of a finite group and copies
of $\Z$. For the finite summand the index of doubling is the size of
its kernel, here four by $0,D,-D$ and $O$. The index eight
leaves one infinite cyclic summand. Multiplication by the order of
the finite summand proves the lemma.
\end{proof}

\subsection{Reduction at a good prime}\label{sec:local}
Work over a finite extension of $\Q_p$ with normalized valuation
$v(p)=1$, where $p>3$ and $v(b)=0$. The group formulas of
Section~\ref{cur:law} preserve points defined over the base.
Reduce integral affine points coordinatewise.
When $v(x)<0$, one has $2v(y)=3v(x)$ and the reduction is $O$.
Put $z=-x/y$, $w=-1/y$. On the kernel of reduction $v(z)>0$
and $w=z^3+bzw^2=z^3+O(z^7)$ by coefficient recursion.
Here $z=w=0$ at $O$. The series converges, and the solution of
positive valuation is unique since $bz(w_1+w_2)$ has positive valuation.
With $\rho=1/x$ and $\rho(O)=0$ we have $v(\rho)=2v(z)$.
For two such points the line $w=az+c$ has
$a=(w(z)-w(z'))/(z-z')$, $c=w(z)-az$. These are integral power
series of total orders at least two and three. The intersection cubic is
$(1+ba^2)z^3+2bacz^2+(bc^2-a)z-c$, so the sum has parameter
\begin{equation}\label{eq:formal}
 z+z'+\frac{2bac}{1+ba^2}.
\end{equation}
Indeed the three parameters sum to $-2bac/(1+ba^2)$ by the
coefficient of $z^2$, and negation changes the sign of $z$.
The quotient defining $a$ specializes to the derivative on the diagonal.
The correction in \eqref{eq:formal} has total order at least five.

For addition to an integral point $(r,s)$ the expansions
$x=z^{-2}+O(z^2),\ y=-z^{-3}+O(z)$ give slope
$-z^{-1}-rz-sz^2+O(z^3)$ and sum $(r+2sz+O(z^2),s+O(z))$.
When two integral points reduce to the same abscissa, use
$m=(x_1^2+x_1x_2+x_2^2+b)/(y_1+y_2)$ if the ordinates agree and
are nonzero in the residue field. Opposite nonzero ordinates give
a pole of the ordinary slope. If both reduce to zero, the alternative
numerator is a unit by simplicity of the root, and again the slope has
a pole. In the last two cases the sum reduces to $O$, as it does for
a vertical line. Other pairs use the usual formula. Thus reduction
preserves addition. Every residue point lifts by fixing one coordinate
and solving for the other with unit derivative. For a uniformizer
$\pi$, adding $\pi^j a$ changes the error modulo $\pi^{j+1}$ by
$\pi^j a$ times the derivative for $j\ge1$. Each digit is determined
and completeness gives the lift. This transfers the group identities to the residue field.

In an unramified extension, for $v(z)=t\ge1$ we get
$[p]z=pz+O(z^5)$ and $v([p]z)=t+1$. Hence
\[
 \lambda(T)=\lim_{j\to\infty}p^{-j}z([p^j]T),\qquad
 v(\lambda(T)-z(T))\ge 2t .
\]
Consecutive differences have valuation at least $5t+4j-1$.
Applying \eqref{eq:formal} to the two $p^j$-multiples and passing
to the limit proves additivity. For a general point multiply into
the kernel of reduction and divide the logarithm by that integer. Such a multiple exists
because the residue group is finite.
Common multiples show independence and additivity. Its kernel is the
torsion subgroup since $v(\lambda(T))=v(z(T))$ on the reduction kernel.

Put $\gamma^2=\delta^\sigma/5$, $i^2=-1$ and $K'=F(\gamma,i)$.
The norm of $\delta^\sigma/5$ is $7/25$, a nonsquare. Both values
of $\delta^\sigma$ are positive, so $F(\gamma)$ is totally real
and $[K':\Q]=8$. Here $\sqrt2$ is already in $\Q(\gamma)$ since
$5\gamma^2=75+53\sqrt2$. The maps
\[
 [i](x,y)=(-x,iy),\qquad
 \phi:E_0\longrightarrow E^\sigma,\quad(x,y)\longmapsto
 (\gamma^2x,\gamma^3y)
\]
preserve lines, tangency and $O$, hence addition.
They scale $z$ and therefore $\lambda$ by $i,\gamma^{-1}$ respectively.
The equality $[i]^2=[-1]$ defines an action of the Gaussian integers
on $E_0$. At primes away from $2,5,7$ all these quadratic adjunctions
are unramified. Each unit square root either lifts from the residue
field or gives an unramified extension by adjoining a residue root.

\section{Six primes and a simultaneous comparison}\label{sec:slope}

We give the prime assertion first. Put $H_0=9000$ and
$\epsilon=1/2000$. For positive integers $e>c$ and $W\ge1$ set
\[
 D_0=W^2,\quad B_a=ac+a^2e\ (1\le a\le H_0),\quad
 B_*=c/D_0,\quad b_i=D_0B_i,\quad R_0=B_{H_0}.
\]
Put $\Sigma_0=\{2,3,5,7\}$ and require $\gcd(W,210)=1$. Take $w$ large
enough to include these primes and all prime factors of $ceW$, the
$b_i$ and their nonzero differences. Here and below the index
$i$ ranges over $1,\ldots,H_0,*$, so $b_*=c$. Let $U$ have exactly the prime
factors $p\le w$, each with exponent two except that $2,7$ have exponent
twelve and $p\mid W$ has exponent $2v_p(W)$. Take units $r,s$ modulo
$U$ such that
\[
 r\equiv1\bmod8,\qquad r\equiv3\bmod7,\qquad
 r\not\equiv\pm1\bmod p\quad(p\mid U,\ p>1000),\quad
 \gcd(r-B_*Us,U)=1 .
\]
For a scale $X$ use integer pairs $x,q$ in
\begin{equation}\label{eq:box}
 \frac X4<x<\frac X2,\qquad
 \frac{\epsilon X}{R_0U}<q<\frac{2\epsilon X}{R_0U},\qquad
 (x,q)\equiv(r,s)\pmod U.
\end{equation}
Write $L_i=x-B_iUq$. All $B_i U$ are integers since $W^2\mid U$. A triple $(x,q,S)$ consists of such a pair and a
five-element subset $S$ of $\{1,\ldots,H_0\}$ for which $L_i$ is prime
for $i\in S\cup\{*\}$. Call the five primes with $i\in S$ ordinary.

Each ordinary $p$ is $1\bmod8$ and $3\bmod7$. Thus $i$ and $\sqrt2$
can be chosen in $\Q_p$. Exactly one of the two images of $\delta^\sigma/5$
is square there, since their product $7/25$ is a nonsquare by reciprocity.
Use that embedding of $F$ and extend it to $K'$ in $\Q_p$.
Write $d_p^+,d_p^-$ for the orders of $E,E^\sigma$ over $\F_p$,
and $I_p^-$ for the index of the subgroup generated by the reduction
of $P^\sigma$ in the latter group. For the Euler totient $\varphi$ put
\[
 \mathcal B_X=\frac{\epsilon X^2}{4R_0U^3}
       \left(\frac{U}{\varphi(U)\log X}\right)^6.
\]
\begin{prop}\label{prop:pattern}
There are fixed positive integers $C_0,C_1$ and
a constant $\kappa_0>0$ with the following property. For every $e>c>0$ and $W\ge1$ as above, for all
$w\ge w_0(c,e,W)$, for each allowed pair $r,s\bmod U$
and for arbitrarily large $X$, at least $\kappa_0\mathcal B_X$ triples
satisfy the following requirements.
\begin{enumerate}
\item Each ordinary prime $p$ is coprime to $d_{p'}^\pm$ for every
ordinary $p'$, including $p'=p$.
\item The gcd of the orders at any two distinct positions in the
ten-term list $(d_p^+,d_p^-)_{p\ {\rm ordinary}}$ divides $C_0$.
\item Each $I_p^-$ divides $C_1$.
\end{enumerate}
\end{prop}
We prove the proposition in Sections~\ref{sec:lower}--\ref{sec:sieve}.
For fixed data any finite list of forbidden values of $x/(cUq)$
removes $O(X)$ pairs, which is $o(\mathcal B_X)$.

\subsection{Reading two indices at one place}
Set $C=C_0C_1$. For two rational candidates $u,v$ write $\zeta=u+iv$.
Choose three points $N_1,N_2,L$ in $[m_Q]E_0(\Q)$ and two points
$H,T$ in $[m_E]E(F)$ with $L,H\ne O$.
Write
\[
 N_j=[n_j]Q,\qquad L=[l]Q,\qquad H=[h]P,\qquad T=[k]P,\qquad
 \nu=n_1+in_2 .
\]
Only the points occur in the equations. Put
\[
 N=N_1+[i]N_2,\qquad V=H^\sigma-[C]\phi(Q),\qquad
 V'=T^\sigma-[C]\phi(N).
\]
Conjugation fixing $F(i)$ and changing the sign of $\gamma$ negates
$\phi(Q),\phi(N)$. Thus if $V$ were torsion then $[2C]\phi(Q)$ would
be torsion. Likewise torsion of $V'$ forces $N$ torsion and hence
$\nu=0$ on applying $[\bar\nu]$. Then $T=O$ and $V'=O$.
All nonidentity points used in the following coordinates are therefore
nontorsion, so their $x,y$ are nonzero. With $\rho(O)=z(O)=0$ put
\begin{equation}\label{eq:seven}
 (\xi_0,\ldots,\xi_6)=
 \left(\rho(L),\frac{\rho(H)}{z(L)^2},\frac{\rho(T)}{z(L)^2},
 \frac{z(T)/z(H)-\zeta}{z(L)},\frac{\rho(V)}{z(L)},
 \frac{\rho(V')}{z(L)},\frac{(z(V')/z(V)-\zeta)^2}{z(L)}\right).
\end{equation}

\begin{lem}\label{lem:compare}
At any prime $p\nmid 210C$, if all seven entries have positive
valuation at one place above $p$, then $\zeta-\nu$ has valuation
at least one at that place. Conversely, when $\zeta=\nu$,
for the five ordinary primes of any triple in Proposition~\ref{prop:pattern}
avoiding $210C$, we can choose $L,H,T$ so that all seven entries
have positive valuation at each of the five chosen places.
\end{lem}

\begin{proof}
Write $v_p$ for the chosen valuation, $v_p(0)=+\infty$,
and note that positive order of $\rho(D)$ implies reduction of $D$
to $O$, since $x(D)$ then has a pole unless $D=O$. For $L$ and
then for each of $H,T,V,V'$ apply this observation and the identity
$v_p(\rho(D))=2v_p(z(D))$. All the orders are integral or infinite
by unramifiedness. Put $t=v_p(z(L))\ge1$ and $t'=\lfloor t/2\rfloor+1$.
For $(D_1,D_2)=(T,H)$ take $a=t+1$ and for $(V',V)$ take $a=t'$.
In each case $t_j=v_p(z(D_j))\ge a$ and the ratio
$z(D_1)/z(D_2)$ differs from $\zeta$ by an element of order at least $a$.
Inserting $(z(D_1)/z(D_2))\lambda(D_2)$ and using the error in the
formal logarithm gives
\[
 v_p(\lambda(D_1)-\zeta\lambda(D_2))
 \ \ge\ \min(2t_1,t_1+t_2,a+t_2).
\]
For the first pair put $s_0=v_p(\lambda(P))$. As $h,k$ are
integers, $s_0\le\min(t_1,t_2)$. Each term in the minimum is
at least $t+1+s_0$, since both $t_j\ge t+1$. Dividing by
$\lambda(P)$ gives $v_p(k-\zeta h)\ge t+1$. For the second pair $2t'\ge t+1$ gives
\[
 v_p\big((k-\zeta h)\lambda(P^\sigma)
       -C\gamma^{-1}(\nu-\zeta)\lambda(Q)\big)\ge t+1 .
\]
For the first pair, if $T=O$, the terms involving $t_1$ in the
minimum are infinite. The same convention applies to $V'=O$ in
the second pair. In both pairs the denominator point is nonzero.
The residue field of $F$ at the chosen place has at most
$p^2$ elements. The reduced group has order at most $2p^2+1$
and a subgroup of order four, so its order is not divisible by $p^2$.
Multiplying $P^\sigma$ by the residue group order therefore raises
the order of its logarithm by at most one and puts the point in
the reduction kernel. Thus $v_p(\lambda(P^\sigma))\ge0$.
It follows that $C\gamma^{-1}(\nu-\zeta)\lambda(Q)$ has order
at least $t+1$. Since $\lambda(L)=l\lambda(Q)$ has order $t$ and
$C,\gamma$ are units, $v_p(\nu-\zeta)\ge1$.

For the converse take $l$ equal to the least common multiple of
the ten orders. At each ordinary prime, $\phi$ identifies the reduction
of $E_0$ with that of $E^\sigma$, and $p\nmid l$. Thus
$t=v_p(\lambda(Q))=v_p(z(L))\ge1$.
There are integer indices $\mu_p,\mu'_p$ for $[C_1]\phi(Q)$ and
$[C_1]\phi(N)$ modulo $p$ relative to the reduction of $P^\sigma$,
since $I_p^-\mid C_1$. Choose a common nonzero $h$ satisfying
\[
 h\equiv0\pmod{d_p^+},\qquad h\equiv C_0\mu_p\pmod{d_p^-},
 \qquad h\equiv0\pmod{p^{t+1}}
\]
for the five primes. The orders have pairwise gcd dividing $C_0$,
and the five primes are coprime to every order. Thus the congruences
are compatible. Indeed at each prime power in the least common
multiple use a prescription of maximal exponent. The pairwise
conditions imply all weaker ones, and the distinct prime powers
combine by B\'ezout's identity. A multiple of the common modulus can
be added to avoid zero. These congruences place $H,V$ in the reduction kernel. The
logarithms of $P,P^\sigma$ have order at least one since the
respective group orders are prime to $p$. It follows that
$v_p(z(H))\ge t+2$ and $v_p(z(V))=t$.

Next choose $k$ with the first two congruences using $\mu'_p$ in place
of $\mu_p$, and $k\equiv h\nu\bmod p^{A_p}$, where
$A_p>v_p(z(H))+2t+2$. Here $\nu$ is reduced in the chosen copy of
$\Z_p$. The same compatibility applies. Both $T,V'$ reduce to $O$.
For the first pair the logarithmic difference is
$(k-\nu h)\lambda(P)$, and for the second it is
$(k-\nu h)\lambda(P^\sigma)$ since $\zeta=\nu$. Both have order
at least $A_p$.
Since $\nu$ is integral at this place and $A_p>t_2$, we get $t_1\ge t_2$.
Replacing both logarithms by their parameters and dividing by $z(D_2)$
gives order at least $\min(t_2,A_p-t_2)$ for the error in the ratio.
This is at least $t+1$ in the first pair and $t\ge t'$ in the second,
as required.
\end{proof}

\section{A height bound for five lines}\label{sec:contact}
\subsection{A common height}
Choose $\alpha\in K'$ with valuation one in local uniformizer units
at every place over $2,7$. Indeed, at each of these two primes
the product decomposition of Section~\ref{sec:fields} gives a
tuple of uniformizers. Approximate the two tuples in a common rational
basis. A coefficient can be approximated at both primes by clearing a
common denominator and solving two integer congruences. Sufficient
accuracy preserves every required order. Only finitely
many primes admit a place at which $\alpha$ is not a unit, by
clearing integral denominators of $\alpha$ and $\alpha^{-1}$.

From Proposition~\ref{prop:two} retain only $u,v,\tau$ and their
defining tests. The symbols $M,W,A$ below are local to the present
construction. Fix $M>1$ divisible by $56$, by all primes at most
$1000$ and by every prime where $\alpha$ fails to be a unit.
Take $\Lambda,g,W$ as in Section~\ref{sec:squares} and impose
$W\ne0$. Choose $N_1,N_2$ as in Section~\ref{sec:slope}. Let $H_*$ be the largest height of the five entries
\[
 (r_1,\ldots,r_5)=(\rho(N_1),\rho(N_2),u,v,\tau)
\]
and put $T_1=r_1$, $T_j=T_{j-1}^{12}+r_j^{12}$ for
$2\le j\le5$. Define
\[
 T_*=W T_5^4,\qquad K_0=2+\frac{T_*^2}{1+T_*^2},\qquad
 A=K_0^{48+24i'},\quad i'\in\N.
\]
We shall use only a fixed finite range of $i'$. For the positive
coprime integers $e,c$ with $A=e/c$, both are $24$th powers and
\begin{equation}\label{eq:amplify}
 d_A=\log e=h(A)\ge96H_*-O_M(1).
\end{equation}
Indeed, by Lemma~\ref{lem:powerheight} with $k=12$,
\[
 h(T_j)\ge\max(h(T_{j-1}),h(r_j))-O(1).
\]
The common numerator and denominator bound there dominates the
reduced heights of both summands before taking powers. Iteration
gives $h(T_5)\ge H_*-O(1)$.
Since $h(W)\le2H_*+O_M(1)$, we have $h(T_*)\ge2H_*-O_M(1)$.
For $T_*=r/s$ reduced, $K_0=(2s^2+3r^2)/(s^2+r^2)$ is reduced too.
Hence $h(K_0)\ge2h(T_*)$, proving \eqref{eq:amplify}. In particular
the bound is independent of the integer input. At any odd prime with
$v_p(W)$ odd, $v_p(T_*)$ is nonzero or infinite, so $K_0$ is integral
there and $p\nmid c$.

\subsection{Simple divisors}
Choose a five-element set $S$ as in Section~\ref{sec:slope}, now by
finite disjunction, and set
\[
 [X:Y:Z]=[\eta:1:A]=[x:cy:ey],\qquad
 \ell_a=X-aY-a^2Z\quad(a\in S).
\]
Here $\eta$ is a free rational variable. In estimates use primitive
coordinates, possible by writing $c\eta=x/y$ in lowest terms.
Use \eqref{eq:voj} with $r=2$, $m=8$ and $\varepsilon=1/8$. The three coordinate forms and the five $\ell_a$ satisfy the hypothesis
of \eqref{eq:voj}. Among three new forms the determinant is a Vandermonde
product. With one coordinate form it is, up to sign, a difference of
two indices, a difference of squares or the product of the indices
times their difference. With two coordinate forms it is a nonzero
coefficient. Multiply the exceptional polynomials in \eqref{eq:voj}
over all choices of $S$ to obtain $G$. Restrict $0\le i'\le\deg G$
and require
\[
 G(X,Y,Z)XYZ\prod_{a\in S}\ell_a\ne0,\quad
 W^2 X\ne Y,\qquad W^2(a+a^2 A)\ne1\quad(a\in S).
\]
For fixed outputs and $N_j$, at least one index $i'$ makes the
restriction of $G$ to $Z=AY$ nonzero. Indeed $K_0>1$, and distinct
linear factors $Z-AY$ dividing $G$ number at most $\deg G$.
On the chosen line $G$ then excludes only finitely many $\eta$.

Put $H'=\log\max(|x|,e|y|)$.
Then $H'\ge d_A$ and $h(\eta)\le H'$. Fix a finite set $\Sigma$
consisting of the primes dividing $210CM$. Select the primes outside $\Sigma$ with
\[
 p\nmid xcey,\quad v_p\left(\prod_{a\in S}\ell_a(x,cy,ey)\right)=1,
 \quad v_p(W)=0,\quad v_p(u),v_p(v)\ge0,\quad
 v_p(W^2 x-cy)=0.
\]
Writing $\mathcal P$ for this selection, we claim
\begin{equation}\label{eq:mass}
 \sum_{p\in\mathcal P}\log p\ge
 \tfrac1{20}H'+\tfrac13d_A-\tfrac{74}5H_*-O(1).
\end{equation}
Indeed the radical of $xcey$ costs at most
$H'+d_A/12+H'-d_A$ in logarithms, since $c,e$ are $24$th powers.
From \eqref{eq:voj} we start with $(5-1/8)H'-O(1)$.
After deleting the coordinates, double the remaining weight and
subtract the log of the absolute product of the five forms, at most
$5H'+O(1)$. This counts at most the weight with multiplicity one,
since $2-j\le0$ for $j\ge2$. The result is at least
$3H'/4+11d_A/6-O(1)$. Removing the zeros and poles of $W$ and
denominators of $u,v$ costs at most $2h(W)+2H_*$.

Write $W=m/n$ reduced. Each remaining prime meeting the extra
factor divides $m^2x-n^2cy$ and also some
$m^2(ac+a^2e)-n^2c$ with $a\in S$, by substitution for $x$ modulo
$p$ and cancellation of $y$. All these integers are nonzero by
the imposed tests. The cost is bounded by both
$H'+2h(W)+O(1)$ and $5d_A+10h(W)+O(1)$. Taking weights
$7/10,3/10$ gives cost at most
$7H'/10+3d_A/2+44H_*/5+O(1)$, proving \eqref{eq:mass}.

\section{A single equation over the rationals}\label{sec:finish}

\subsection{One norm}
Using \eqref{eq:seven} and the coordinates of Section~\ref{sec:contact}, put
\begin{align}
 \Pi&=X^{-5}\prod_{a\in S}\ell_a,\qquad
 \lambda_*=1-\frac{Y}{W^2X},\qquad
 J=(X/Y)^2\lambda_*\Pi,\notag\\
 D&=\alpha W\lambda_*\Pi,\qquad R=\frac{\Pi X}{\lambda_*Y},\qquad
 S_0=\sum_{j=0}^6 D^j\xi_j^8,\notag\\
 F_0&=\frac{S_0}{(1+R^8)S_0+D^7},\qquad
 b=\frac{7J}{(1-\Norm_{K'/\Q}(F_0)-J)^2}.\label{eq:normtest}
\end{align}
We require every denominator to be nonzero, and impose the two tests
\eqref{eq:squaretest}. For a valuation $v_p$ on $K'$ use
$v_p(p)=1$, and write $e_p$ for the ramification index there. Suppose
$e_pv_p(D)$ is odd and $v_p(R)\ne0$. In the denominator of $F_0$
the nonzero terms have distinct orders in uniformizer units modulo
eight, namely $j e_pv_p(D)$ for $0\le j\le7$, since
$v_p(1+R^8)=\min(0,8v_p(R))$. Thus the denominator is nonzero.
If $v_p(R)<0$ we obtain $v_p(F_0)\ge-8v_p(R)>0$, also when $S_0=0$.
If $v_p(R)>0$, $v_p(D)=1$ and $e_p=1$, then
\[
 F_0\equiv
 \begin{cases}
 0&\text{if all seven entries have positive order},\\
 1&\text{otherwise}
 \end{cases}
 \pmod{\mathfrak m_p},
\]
where $\mathfrak m_p$ is the local maximal ideal. Indeed $v_p(S_0)\ge8$
in the first case and $v_p(S_0)\le6$ in the second. In this calculation
the norm multiplies the eight images in a common local splitting field.
When all eight images are integral, one zero residue makes the norm
zero modulo $p$, and eight residues equal to one make it one modulo $p$.

\subsection{The reverse implication}
For every $p\in\mathcal P$ in \eqref{eq:mass}, $X,Y,Z,W,\alpha,\lambda_*$
are units and $\Pi$ has order one. Thus $D,J,R$ have order one.
The calculation applies to all eight embeddings. If at each embedding
at least one of the seven entries has nonpositive order, $\Norm(F_0)$ is congruent
to one. The parenthesis in the denominator of $b$ has positive
order, giving $v_p(b)$ negative and odd, contrary to
\eqref{eq:squaretest}. Consequently Lemma~\ref{lem:compare}
applies at some embedding. Both $u,v$ are integral there, so
$u-n_1-i(v-n_2)$ is integral there too. Every such $p$ divides
the reduced numerator of
\[
 (u-n_1)^2+(v-n_2)^2 .
\]
If this is nonzero, the sum of $\log p$ is at most
$4H_*+O(\log(2+H_*))$. Indeed write $u=a_1/b_1$, $v=a_2/b_2$ in lowest
terms. Before cancellation the numerator is
$((a_1-n_1b_1)b_2)^2+((a_2-n_2b_2)b_1)^2$, and
$\log(2+|n_j|)=O(\log(2+H_*))$ by Lemma~\ref{lem:cyclic}.
Combining \eqref{eq:mass} with \eqref{eq:amplify} bounds $H_*$
absolutely since $96/3>74/5+4$. Then $H'$ is also bounded.
Exclude once and for all the finite set of rational $\eta$ up to
this height. Every remaining solution has $u=n_1,v=n_2$.
Proposition~\ref{prop:two} now gives $\tau\in\Z$.
The real signs in \eqref{eq:squaretest} force $\tau\ge0$, and
the same proposition gives $a\in\mathcal K$ for the integer input $a$.

\subsection{The forward implication}
For $a\in\mathcal K$ choose witnesses as in Proposition~\ref{prop:two}
with integral $u,v,\tau$ and $\tau>0$. Take $N_1=[u]Q,N_2=[v]Q$.
Choose $i'$ as in Section~\ref{sec:contact}. The differences
$W^2(a'+(a')^2A)-1$ are positive for every candidate index $a'$.
We now have positive coprime $\Lambda,g$ and $W=\Lambda g$.
Write $d=\sfq(\Lambda)$, $f=\sfq(g)$. They are coprime,
$1\bmod8$ and squares modulo seven, since $56\mid M$.

Fix $w\ge w_0(c,e,W)$ and form $U$ as in Section~\ref{sec:slope}.
In Proposition~\ref{prop:pattern} denote the residues by $r_0,s_0$. At $p\mid df$ we
have $p>1000$, $v_p(W)$ odd, $p\nmid c$ by the construction of $A$,
and $B_*U=cU/W^2$ a unit. Choose $r_0$ modulo $p$ a nonzero square
different from $\pm1$. Choose the class $r_0-B_*Us_0$ to be a different
nonzero residue in the square class of $-7$ if $p\mid d$ and of $7$
if $p\mid f$. There are $(p-1)/2$ choices before excluding $r_0$.
This gives a unit $s_0$. At any other prime of $W$, when $B_*U$ is
a unit take the extra residue nonzero and distinct from $r_0$.
When $B_*U$ vanishes modulo $p$, any unit $s_0$ works.
At all primes dividing $W$ choose $r_0$ outside $\{0,1,-1\}$ modulo $p$.
At the remaining primes choose the prescribed units, avoiding $\pm1$
for $r_0$ at the large ones. At $2,7$ impose $r_0\equiv1\bmod8$,
$r_0\equiv3\bmod7$. All congruences lift to the required prime powers.
Proposition~\ref{prop:pattern} supplies six distinct primes $p_i=L_i$
outside $\Sigma$ and prime to $ceW$, avoiding the finitely many
forbidden slopes. Set $y=Uq$ and $\eta=x/(cy)$.
The coordinates $[x:cy:ey]$ are primitive since a prime dividing
$x,q$ would divide all the $L_i$ and $\gcd(x,U)=1$.
None of the six primes divides $x$. Indeed each $B_iU$ is an integer
supported on primes dividing $U$, so a common divisor $p_i$ of $L_i$
and $x$ would divide $q$. Consequently $\lambda_*=p_*/x$ and
$\Pi=\prod_{i\in S}(p_i/x)$ are defined at all six primes.
By Lemma~\ref{lem:compare} choose $L,H,T$ satisfying all five
comparisons.

At an ordinary prime $\Pi$ has order one and $\lambda_*$ is a unit.
The norm therefore has positive order by the chosen embedding.
At $p_*$ the orders of $D,R$ are $1,-1$, so the same conclusion
holds. All six primes give order one for $J$ and hence for $b$.
At $p\mid14df$, both $\Pi$ and $\lambda_*$ are units, and
$v_p(R)=-v_p(cy)<0$. At $2,7$, $W$ is a unit so that $D$ has
uniformizer order one. At $p\mid df$ the extension is unramified
and $v_p(D)=v_p(W)$ is odd. Thus the norm again has positive order.
Now $v_p(J)=-2v_p(cy)<0$ and
$v_p(b)=v_p(7)+2v_p(cy)>0$, in particular $v_2(b)\ge24$.
For the real place $0<B_*<B_a\le R_0$ gives
\[
 J\ge\left(\frac{R_0}{8\epsilon c}\right)^2(1-8\epsilon)^6>16.
\]
Since $K'$ has no real embeddings, the norm is a product of squared
complex absolute values. Thus $(1-\Norm(F_0)-J)^2\ge(J-1)^2>7J$,
so $0<b<1$. All required denominators are nonzero.

It remains to check Lemma~\ref{lem:squares}. Each of the six primes
is $1\bmod8$ and $3\bmod7$. Since the six factors in $\lambda_*\Pi$
are $p_i/x$, the squarefree representative of $b$ is
$j=7p_*\prod_{a'\in S}p_{a'}\equiv7\bmod8$.
At $p\mid d$ the class of $-j$ is square, and at $p\mid f$ the
class of $j$ is square by the residue choices. Conversely $d,f$ are
square units at all primes dividing $j$. For the ordinary primes
use reciprocity and the square choice of $r_0$ at all primes in $df$.
For $p_*$ the two symbols are the products of the symbols for $-7$
at the primes of $d$ and for $7$ at the primes of $f$, respectively.
Both products are one by reciprocity, since $d,f$ are $1\bmod4$
and squares modulo seven.

Put $k=\sfq(g(1-b))$. At primes dividing $d$, $g$ is congruent to
one and $b$ vanishes. At primes dividing $j$, $g$ is in the square
class of $f$ and $b$ again vanishes. Thus $k$ is a square unit
at these primes. Also $k\equiv1\bmod8$ since an odd rational unit
squared is one modulo eight. Every pole of $b$ has even order since
all primes of $j$ have positive order. Hence if $p\mid k$ and
$p\nmid f$, then $v_p(1-b)$ is positive and $b\equiv1\bmod p$,
so $j$ is square there too. This proves all the requirements, and
Lemma~\ref{lem:squares} supplies $s,t$ in \eqref{eq:squaretest}.

\subsection{One variable for all the roots}
Consider finitely many alternatives, each using rational operations,
successive choices of rational roots of monic polynomials of fixed
positive degrees, equalities and nonvanishing tests. The coefficients
may depend on earlier choices. One further rational unknown suffices
for a single polynomial equation expressing acceptance.

Fix the free coordinates temporarily. Start with the algebra $\Q$.
Keep all computed elements in a commutative unital finite dimensional
$\Q$-algebra $B$. A choice of a root of $f$ replaces $B$ by
$B[T]/(f)$, free on $1,T,\ldots,T^{\deg f-1}$ by monic division.
A test $b=0$ replaces $B$ by $B/bB$. For $b\ne0$ put $d=\dim B$
and pass to
\[
                       B/\ker(m_b^d),
\]
where $m_b$ is multiplication by $b$. The kernel is an ideal.
The increasing sequence of kernels stabilizes by the $d$th step,
since equality at one step implies equality at the next. Hence
$m_b$ is injective and thus bijective on this quotient. In particular
division by $b$ is now possible. A homomorphism $B\to\Q$ sending
$b$ to a nonzero number kills this kernel. Conversely every unital
homomorphism out of the quotient sends $b$ to a unit. Apply this
test before each division. Induction shows that rational choices
on the branch correspond exactly to unital homomorphisms from the
final algebra to $\Q$. Discard the zero algebra.

To handle repeated roots, form the pairing
$(x,y)\mapsto \Tr(m_xm_y)$ on the final algebra.
Over an algebraic closure $\overline\Q$ of $\Q$ the multiplication
matrices for a basis are
simultaneously upper triangular in a suitable basis. Indeed restrict
to an eigenspace of each matrix in turn, since it is preserved by
the others. This gives a common eigenvector, and induction applies
on the quotient by its span. The distinct diagonal maps
$\sigma_1,\ldots,\sigma_k$ are unital homomorphisms since sums
and products of upper triangular matrices act entrywise on the
diagonal. Their joint image after scalar extension is $\overline\Q^k$.
For each $i$ and each $j\ne i$ choose an element with different
$i$th and $j$th values, subtract its $j$th value and divide by the
difference. The product over $j\ne i$ has value vector the $i$th
coordinate vector.

The pairing is the sum of $\sigma_i(x)\sigma_i(y)$ weighted by
the positive multiplicities of the maps. Its kernel thus consists
of elements with all diagonal entries zero. Each is nilpotent since
its multiplication matrix is strictly upper triangular. Hence the
kernel is an ideal killed by every map to $\Q$. Quotient by it over
$\Q$. The resulting algebra has dimension $k$ and splits as
$\overline\Q^k$ over $\overline\Q$, since row reduction of a rational
matrix computes its kernel over both fields.

The dimensions are bounded by the product of the degrees of the
monic equations on a branch. Images, kernels, quotient bases,
multiplication matrices and inverses are computed by linear systems,
splitting into cases according as each scalar pivot vanishes or not.
Every coefficient on a fixed case is a rational function of the free
coordinates. The case is specified by finitely many polynomial
equalities and nonvanishing tests after clearing denominators
already tested.

For dimension $k>0$ and basis $b_1,\ldots,b_k$ take
$\theta=\sum_{j=1}^k t^{j-1}b_j$. Among the first
$1+(k-1)\binom{k}{2}$ positive integers $t$, one separates the $k$
homomorphisms to $\overline\Q$, since each pair excludes at most $k-1$
values. This can be tested by independence of the first $k$ powers
starting at one, by the Vandermonde determinant after applying the
homomorphisms. The algebra is the quotient by the monic relation of
$\theta$, since its first $k$ powers then form a basis and the next
one gives the relation. The projections of $\overline\Q^k$ are all its
unital maps to $\overline\Q$ as an algebra over that field, since the
coordinate idempotents sum to one and are pairwise orthogonal.
Thus a rational root of the relation is equivalent to a map to $\Q$.
Try both $\theta$ and $\theta+1$ as separate branches so
that any rational homomorphism survives with a nonzero image in at
least one of them. The second relation is obtained by substituting
$T-1$ for $T$ in the first. Write the chosen relation as
$T^k+\sum_{j=1}^k(B_j^*/D)T^{k-j}=0$ and let $H$ be the product of
all required nonzero scalar pivots and denominators, written as
polynomials in the free coordinates after clearing denominators
already included in $H$. Tests involving the chosen roots have been
incorporated in the successive quotients. Then
\[
 1+\sum_{j=1}^kB_j^*D^{2j-1}H^jY_{\rm aux}^j=0
\]
forces $DHY_{\rm aux}\ne0$ and is precisely the relation after putting
$T=1/(D^2HY_{\rm aux})$ and dividing by $T^k$. Add squares of the required
equalities and of this left side, then multiply the resulting equations
over alternatives, reusing $Y_{\rm aux}$. Clear numerical denominators.
A rational sum of squares vanishes precisely when every summand
vanishes, and a product vanishes precisely when one factor does.
An empty list of alternatives gives $1=0$.

\begin{proof}[Proof of Theorem~\ref{thU}]
In the equations evaluate projective tests and degree-zero quotients
at $[\eta:1:A]$. The primitive representatives and the primes in
the estimates are used only to prove the two implications.
For each of $N_1,N_2,L$ choose a preimage under multiplication
by $m_Q$ using its abscissa and one square root. For $H,T$ use two
rational components of the abscissa of a preimage under $[m_E]$.
If the square of its ordinate is $b_0+b_1\sqrt2$ with $b_1\ne0$,
write the ordinate as $r+d\sqrt2$. Equating the two components
gives $2rd=b_1$ and $r^2+2d^2=b_0$. Thus $r\ne0$,
$d=b_1/(2r)$ and
$r^4-b_0r^2+b_1^2/2=0$. If $b_1=0$, use either a rational or a
pure $\sqrt2$ multiple, with the corresponding square root. In every
case $O$ is a separate branch. The group formulas are rational with
their indicated finite cases. In $K'$ use the basis
$1,\sqrt2,\gamma,\gamma\sqrt2$ and their multiples by $i$, with
division by matrix inversion and norm by determinant. Expand field
operations into rational components before elimination. Equality to
zero requires every component to vanish. Nonvanishing is equivalent
to a nonzero multiplication determinant at a rational specialization. Each square
condition uses just a monic quadratic and a nonzero test. Thus the
number of free coordinates including the common root is
\[
 \underbrace{3}_{\text{arithmetic table}}+
 \underbrace{3}_{N_1,N_2,L}+\underbrace{4}_{H,T}+
 \underbrace{1}_{\eta}+\underbrace{2}_{s,t}+\underbrace{1}_{Y_{\rm aux}}=14.
\]
The height exceptions and the constants appearing in the algebraic
tests are fixed before the input. The threshold $w_0(c,e,W)$ and
the six primes may depend on the witnesses. They occur only in the
existence proof for the forward implication.
The two implications therefore give a single
$F\in\Z[a,X_1,\ldots,X_{14}]$ representing $\mathcal K$ for $a\in\N$.
For each such $a$ the specialization is a nonzero polynomial, since
$\eta=0$ fails the test $XYZ\ne0$ in every branch. Multiplication by
$1+\sum_{j=1}^{14}X_j^2$ thus makes every variable occur and leaves
the zero set unchanged.

For each exponent vector of the fourteen variables, evaluate its
fixed coefficient polynomial at the tally input $a$. Repeated
addition gives multiplication. The block scans of
Section~\ref{ib:sec:source} suffice for addition, sign changes and
conversion to binary. Drop zero coefficients. Thus each fixed finite
coefficient list gives a machine for specialization. Composing it
with a decision procedure for $\HT_{14}(\Q)$ would decide
$\mathcal K$, contradicting Proposition~\ref{ib:source}.
\end{proof}

\section{A lower bound for six prime values}\label{sec:lower}

\begin{prop}\label{prop:lower}
Use the data and triples of Section~\ref{sec:slope}, before imposing
the three group conditions of Proposition~\ref{prop:pattern}.
There is an absolute $\kappa_{\mathrm L}>0$ such that, for every
$c,e,W$ as there, all sufficiently large $w$ and every allowed $r,s$,
there are arbitrarily large $X$ for which
\[
 \binom{H_0}{5}^{-1}\#\{(x,q,S)\text{ triples}\}
       \ \ge\ \kappa_{\mathrm L}\mathcal B_X .
\]
One may require all six primes to lie in $(X/4,X/2)$.
\end{prop}

We first compute the ordinary means conditional on the value at $*$.
After weighting by the prime at $*$, the sum of the means over
all $H_0$ ordinary indices exceeds four. We choose one function
with values in $[0,1]$ for each index. The replacements preserve the
weighted first moments and the mixed moments on every five-element
subset up to $o(1)$. We then sum over ordered choices of five
distinct indices.

\subsection{Progressions and scales}

Write
\[
 K=U/D_0,\qquad A=UK,\qquad Z_0=D_0 R_0,\qquad
 h=\epsilon/Z_0,\qquad \beta=\frac{\varphi(U)}{U}=\frac{\varphi(A)}A .
\]
The integer $K$ exists by the exponents at $p\mid W$.
The last equality follows by counting units prime power by prime power,
since $A$ and $U$ have the same prime divisors. Take $X=AN$, with $N$
coprime to every difference $b_i-b_j$ for $i\ne j$, including $*$.
These differences are nonzero since $B_*<B_1<\cdots<B_{H_0}$.
For example, $N$ may be one more than any positive multiple of their
product in absolute value. Take least nonnegative representatives of
$r,s$ and write
\[
 x=An+Ut+r,\qquad q=U\ell+s,\qquad 0\le t<K .
\]
This representation of pairs in the prescribed residue classes is unique.
For each fixed $t$ use division with remainder to define
\[
 Ut+r-B_iUs=Ae_i+d_i,\qquad 0\le d_i<A .
\]
Here $B_iU=b_iK$ is integral. The units required in
Section~\ref{sec:slope} give $(d_i,A)=1$, and $|e_i|\le 1+|b_i|$ since
$0\le Ut+r<A$ and $B_iUs/A=b_i s/U$. Consequently
\begin{equation}\label{eq:lowerlift}
 L_i=A(n-b_i\ell+e_i)+d_i .
\end{equation}

Work first in $G=\Z/N\Z$, using representatives in $[0,N)$, and write
$u_i=n-b_i\ell+e_i$ in $G$. We shall verify the passage from $u_i$ to
the integer in \eqref{eq:lowerlift} on the support of the count.
Write $\mathbb E$ for the uniform average, with independently varying
arguments unless a constraint is shown. A subscript $\mathrm{fix}$ on
an error permits dependence on all data fixed before $N$, including $w$,
and $o_{\mathrm{fix}}(1)$ tends to zero as $N$ tends to infinity for
such data.
An unqualified $o(1)$ in this section tends to zero in the sense
\[
 \lim_{w\to\infty}\limsup_{N\to\infty}
       \ \max_{r,s,t}|\text{error}|=0 ,
\]
where $c,e,W$ stay fixed and the maximum is over allowed choices.
Finite lists depending on the $b_i$ may also be included in the maximum.
Thus $h$ is fixed and positive in both limits. For a nonnegative
weight $M$, we use
$|\mathbb E Mfg|^2\le(\mathbb E M|f|^2)(\mathbb E M|g|^2)$.
This follows by minimizing $\mathbb E M|f-t\bar g|^2$ over $t\in\CC$
when $\mathbb E M|g|^2>0$. In the other case both sides vanish.
The same argument works for integrals.

\subsection{Divisor weights}

Set $\gamma=1/2000$, $R=N^\gamma$ and $T=\log R$. We choose once and
for all a smooth real even function $\chi$, supported in $[-1,1]$,
with $\chi(0)=1$ and
\[
 1\le C_\chi=\int_0^\infty |\chi'(x)|^2\,dx\le (1-2\eta)^{-1},
 \qquad \eta=1/100 .
\]
Indeed, take the even function equal to one on $[0,\eta]$, linear
down to zero at $1-\eta$ and zero thereafter on the positive axis.
Convolve it with a nonnegative even smooth function of integral one
supported on $[-\eta,\eta]$. One such kernel is a constant times
$\exp(-1/(\eta^2-x^2))$ for $|x|<\eta$ and zero elsewhere, since the
exponential dominates every power of the denominator after differentiation.
The convolution is smooth by differentiation of the kernel. Its first
derivative is also the convolution of the piecewise derivative with
that kernel, by integration by parts on the linear pieces.
Squaring an average is bounded by the average of the squares.
Integrating on the line and dividing by two gives the upper bound.
The lower bound follows by squaring $\int_0^1\chi'=-1$.
In particular
\begin{equation}\label{eq:lowergain}
 \theta=\gamma/C_\chi,\qquad H_0\theta\ge 4.41>4 .
\end{equation}

For $0<d<A$, $(d,A)=1$, set
\[
 \nu_d(u)=\frac{\beta T}{C_\chi}
   \left(\sum_{m\mid Au+d}\mu(m)\chi\left(\frac{\log m}{T}\right)\right)^2 .
\]
Here the divisors are positive, $\mu(m)=0$ on multiples of prime
squares and $\mu(m)=(-1)^j$ on products of $j$ distinct primes.
When $Au+d$ is prime and exceeds $R$, the sum is one.

\begin{lem}\label{lem:lowerweights}
Let $1\le k\le192$, and let $P_i$ be integral affine forms in $b$
variables with fixed linear parts and arbitrary constants. For each
prime $p\nmid U$ suppose the linear parts modulo $p$ are nonzero and
pairwise nonproportional. Repetitions among the reduced residues $d_i$
are allowed. Then
\[
 \mathbb E_{z\in G^b}\prod_{i=1}^k \nu_{d_i}(P_i(z))
   =1+O(1/w)+o_{\mathrm{fix}}(1)
\]
with absolute constant in the first error and both errors uniform in
the affine constants.
\end{lem}

\begin{proof}
Reduce the constants modulo $N$. Partition $[0,N)^b$ by the multiples
of $N$ subtracted from the forms to take representatives. The resulting
half-open polytopes have bounded number and bounded number of faces
for fixed linear parts. On one such polytope write $P_i^0$ for the forms
after subtraction. In the expansion of the squares, let $m_i,m_i'$
be the two divisors at $i$. We may suppose that they are squarefree
and at most $R$. Their least common multiple $D$ is squarefree and at
most $R^{2k}$. For $p\mid D$ let $S_p=\{i:p\mid m_i m_i'\}$ and let
$\alpha_p(S)$ be the probability over uniform $z\bmod p$ that
\[
 AP_i^0(z)+d_i=0\bmod p\qquad(i\in S).
\]
For $S=\varnothing$ the probability is one. For nonempty $S$ it is
zero if $p\mid U$. Otherwise it is $1/p$ for a singleton and at most
$1/p^2$ for two or more indices. Indeed, one can solve for one variable
in the first case and for two using an invertible minor in the second,
disregarding any further equations for the upper bound.

In each full half-open grid cube of side $D$ with corners in $D\Z^b$,
the fraction of lattice points satisfying the congruences for these
affine expressions is exactly $\prod_{p\mid D}\alpha_p(S_p)$.
Reduction modulo the distinct primes gives a bijection by injectivity
and equality of the finite cardinalities. Cubes meeting the boundary
have total volume $O_{\mathrm{fix}}(DN^{b-1})$ and the same bound for
their total number of lattice points. In fact they lie within
$O_{\mathrm{fix}}(D)$ of the supporting hyperplanes in an enlarged box
of side $N+2D$. For each hyperplane fix all coordinates except one
with a nonzero normal component. The remaining coordinate ranges over
length $O_{\mathrm{fix}}(D)$. This argument also covers any convention
for the faces of the partition. Thus for each tuple of divisors we may
use the local product times the volume fraction of the polytope, with
normalized error $O_{\mathrm{fix}}(D/N)$. The total error is
\[
 O_{\mathrm{fix}}\big(T^k R^{4k}/N\big)=o_{\mathrm{fix}}(1),
 \qquad 4k\gamma\le 768/2000 .
\]
Thus for each polytope, uniformly in the subtracted multiples, it
remains to evaluate
\[
 \left(\frac{\beta T}{C_\chi}\right)^k
 \sum_{\substack{1\le m_j,m'_j\le R\\1\le j\le k}}
 \left(\prod_{p\mid D}\alpha_p(S_p)\right)
 \prod_{j=1}^k \mu(m_j)\mu(m'_j)
       \chi\left(\frac{\log m_j}{T}\right)
       \chi\left(\frac{\log m'_j}{T}\right).
\]

Define
\[
 \psi(v)=\frac1{2\pi}\int_{\RR}\chi(x)\exp((1+iv)x)\,dx,\qquad
 \chi(x)=\int_{\RR}\psi(v)\exp(-(1+iv)x)\,dv .
\]
For the inversion, repeated integration by parts first gives
$|\psi(v)|\ll_j(1+|v|)^{-j}$ for every $j$. Insert a factor
$\exp(-\delta |v|)$, $\delta>0$, into the latter integral. After
multiplication by $\exp(x)$ and substitution of the first formula
this is the convolution of $\exp(x)\chi(x)$ with $\delta/(\pi(\delta^2+x^2))$,
by the two elementary exponential integrals on the half-lines.
This kernel has integral one and integral tending to zero off any
neighborhood of zero, by the arctangent formula. Uniform continuity
gives convergence to $\exp(x)\chi(x)$, and the rapid decay permits removal
of the factor. In these formulas $i$ in an exponential denotes the
imaginary unit.

Apply inversion to all divisor factors. The two powers at position
$j$ become $m_j^{-z_j}$ and $(m_j')^{-z_j'}$, where
\[
 z_j=(1+iv_j)/T,\qquad z_j'=(1+iv_j')/T .
\]
Extend the sums over $m_j,m_j'$ to all positive integers, since the
inversion gives zero when either exceeds $R$. To justify interchanging
the integrals and the extended sums, observe that the sum of absolute
values, including the local probabilities and the powers of the
divisors, is at most
\[
 \prod_p(1+4^k p^{-1-1/T})
 \ \le\ \zeta(1+1/T)^{4^k}\ \le\ (1+T)^{4^k}.
\]
At a prime there are at most $4^k$ nonempty choices of divisor slots,
with probability at most $1/p$ and at least one factor $p^{-1/T}$.
Here $\zeta(s)=\sum_{n\ge1}n^{-s}$ for $\operatorname{Re}s>1$.
Its product follows by expanding geometric series and using unique
factorization, and the last bound follows by integral comparison.
This majorant times the product of $|\psi|$ is integrable, justifying
the interchange by absolute convergence. It also allows restriction
to $|v_j|,|v_j'|\le\sqrt T$ with error $o(1)$ even after multiplication
by $(\beta T/C_\chi)^k$, by taking a sufficiently high fixed power
in the decay estimate.

Let $E_p$ be the factor at $p$ after the interchange. For $p\mid U$
it is one. For $p\nmid U$, collecting the three nonempty choices at a
single index gives
\[
 E_p=1+\frac1p\sum_{j=1}^k
       (-p^{-z_j}-p^{-z_j'}+p^{-z_j-z_j'})+O_k(p^{-2}) .
\]
All choices involving more than one index are covered by the error.
Set
\[
 Q_p=\prod_{j=1}^k
 \frac{(1-p^{-1-z_j})(1-p^{-1-z_j'})}{1-p^{-1-z_j-z_j'}} .
\]
The geometric expansion gives the same terms of orders zero and one
in $1/p$, and $|Q_p|\ge (1-1/p)^{2k}/(1+1/p)^k$.
Hence $E_p/Q_p=1+O_k(p^{-2})$ outside $U$. These ratios have product
$1+O_k(1/w)$ since $\sum_{n>w}n^{-2}\ll1/w$ and the absolute difference
from one of a product of $1+a_j$ is at most $\exp(\sum |a_j|)-1$.
On the restricted frequencies all $z_j,z_j'$ tend uniformly to zero.
Thus $\prod_{p\mid U}Q_p^{-1}=(1+o_{\mathrm{fix}}(1))\beta^{-k}$.

For $\operatorname{Re} z>0$ and $|z|\le 1/2$ one has
$\zeta(1+z)=1/z+O(1)$. Subtract $\int_1^\infty x^{-1-z}\,dx$,
bounding the difference on $[n,n+1]$ by $2/n^2$ using the derivative.
Consequently on our frequency box,
\[
 \prod_p Q_p
 =\prod_{j=1}^k\frac{\zeta(1+z_j+z_j')}
                       {\zeta(1+z_j)\zeta(1+z_j')}
 =(1+o_{\mathrm{fix}}(1))\prod_{j=1}^k\frac{z_jz_j'}{z_j+z_j'} .
\]
After cancellation of $\beta^k$, each factor $T z_jz_j'/(z_j+z_j')$
has absolute value at most $(1+|v_j|)(1+|v_j'|)$. The product of these
bounds times the absolute Fourier factors has bounded integral,
independently of the fixed data. This converts the multiplicative
errors to absolute errors $O(1/w)+o_{\mathrm{fix}}(1)$ in the
normalized sum and allows extending the main integral to all frequencies.
For each pair the integral is
\[
 \iint_{\RR^2}\psi(v)\psi(v')
       \frac{(1+iv)(1+iv')}{2+i(v+v')}\,dv\,dv'
   =\int_0^\infty \chi'(x)^2\,dx=C_\chi .
\]
Indeed insert the integral of $\exp(-(2+i(v+v'))x)$ from zero to infinity
for the reciprocal denominator and differentiate the inversion formula.
All integrals converge absolutely by the rapid decay. The result is real
since $\chi$ is real. This cancels every $C_\chi$ in the normalization,
and the volume fractions of the pieces sum to one.
\end{proof}

\subsection{Replacing weights on six forms}

Take a set $I$
of six indices, namely $*$ and five distinct ordinary indices.
For independent uniform $y_j\in G$ put
\[
 (n,\ell)=\sum_{j\in I}y_j(b_j,1),\qquad
 u_i=e_i+\sum_{j\ne i}(b_j-b_i)y_j .
\]
Fixing all but any two of the $y_j$ gives a bijection from the two
remaining variables to $G^2$, by the unit determinant. Thus averages
of functions of $(n,\ell)$ are unchanged. Write $y_{\widehat i}$ for
the tuple omitting $i$ and set $V_i(y_{\widehat i})=\nu_{d_i}(u_i)$.
Take independent variables $y_j^0,y_j^1$ and, for a string
$\omega\in\{0,1\}^{I\setminus\{i\}}$, put
$V_i^\omega=V_i((y_j^{\omega_j})_{j\ne i})$.
For every subset $\mathcal D$ of the $6\cdot2^5=192$ pairs $(i,\omega)$
we have
\begin{equation}\label{eq:lowercopies}
 \mathbb E \prod_{(i,\omega)\in\mathcal D}V_i^\omega=1+o(1).
\end{equation}
Indeed, for $p\nmid U$ each nonzero linear coefficient is a unit
modulo $p$. The supports of the linear parts distinguish the missing
index and every copy chosen at the other indices. Different supports
exclude proportionality, so Lemma~\ref{lem:lowerweights} applies.
An unreplicated variable can be treated as copy zero.

\begin{lem}\label{lem:lowerreplace}
For each ordinary index choose any $f_i:G\to[0,\infty)$ with
$f_i\le\nu_{d_i}$. There are functions $g_i:G\to[0,1]$, chosen once
for all the sets $I$, with the following property. For $a\in I$ ordinary,
\begin{equation}\label{eq:lowerone}
 \mathbb E_y (f_a-g_a)(u_a)\prod_{i\in I\setminus\{a\}}
                       F_i(y_{\widehat i})=o(1)
\end{equation}
uniformly in factors $F_i$ each satisfying either $|F_i|\le1$ or
$|F_i|\le V_i$. In particular one can replace any number of ordinary
weights $f_i$ in a product by the corresponding $g_i$ with error
$o(1)$ in the average, retaining a factor bounded by $V_*$ at $*$.
\end{lem}

\begin{proof}
We prove the estimate for real factors. Splitting into real and
imaginary parts gives the result for complex factors as well.

\smallskip
\noindent\emph{Choice of a single function.}
Temporarily write $f=f_a$, $\nu=\nu_{d_a}$ and
$\langle f,\phi\rangle=\mathbb E_{s\in G}f(s)\phi(s)$.
On $G$ consider all real tests
\[
 \phi(s)=\mathbb E_{z_1+\cdots+z_5=s}\prod_{j=1}^5 h_j(z_{\widehat j}),
                \qquad |h_j|\le1 .
\]
Each fibre is averaged uniformly. This family contains one, is closed
under changing sign and has a convex hull closed under multiplication.
Indeed, in a product of two such tests use variables $z$ and $z+w'$
with $w'$ uniform on $\sum_j w'_j=0$ independently of $z$. For fixed
$w'$ the product at each index still omits the corresponding variable
and is bounded by one. Averaging over $w'$ proves the assertion,
which extends by distributivity to convex combinations.

We claim that
\begin{equation}\label{eq:lowertest}
 \sup_\phi |\langle \nu-1,\phi\rangle|=o(1).
\end{equation}
Write $D(z)=\nu(\sum_j z_j)-1$. Successively for $j=1,\ldots,5$,
pull all copies of $h_j$ outside the inner average over $z_j$.
They have product bounded by one, so squaring and using
Cauchy--Schwarz bounds the result by the average of the square of
the inner average. Expand this square with two independent copies
of $z_j$. Thus every factor whose index is still unprocessed
and $D$ occur once for each choice of copies of $z_1,\ldots,z_j$.
This gives
\[
 |\langle \nu-1,\phi\rangle|^{32}
 \le \mathbb E\prod_{\omega\in\{0,1\}^5}
       D(z_1^{\omega_1},\ldots,z_5^{\omega_5}) .
\]
Identify the five coordinates with the indices other than $a$ in
any $I$ containing $a$. Multiply $y_j$ by $b_j-b_a$ in each
coordinate and add $e_a$ to one of the resulting coordinates.
These are independent bijections, applied to both copies in the same
way. The sum is now $u_a$. Expanding the right side and using
\eqref{eq:lowercopies}, every subproduct of the $\nu$ factors
has mean $1+o(1)$, and the constant contributions sum to zero.
This proves \eqref{eq:lowertest}.

Choose $0\le g\le1$ minimizing $\sup_\phi|\langle f-g,\phi\rangle|$.
It suffices to use the finite list $\phi_\alpha$ obtained by taking
the values of the $h_j$ to be signs. All tests are convex combinations
of these, by taking independent signs with the prescribed means at
all arguments. The minimum exists on a finite cube by taking a
convergent subsequence of a minimizing sequence, bisecting each
coordinate interval successively. We show that the minimum is $o(1)$.

Fix any $\rho>0$. Suppose there is no $0\le g\le1$ with all
$w_\alpha(g)=\langle f-g,\phi_\alpha\rangle\le\rho$.
Let $w^*$ minimize $\sum_\alpha(w_\alpha-\rho)_+^2$ among attainable
vectors, where $x_+=\max(x,0)$. This minimum is positive and the
attainable set is convex. Put $\lambda_\alpha=(w_\alpha^*-\rho)_+$.
Differentiating along the segment from $w^*$ towards any attainable
$w$ gives
\[
 \sum_\alpha\lambda_\alpha w_\alpha
 \ge\sum_\alpha\lambda_\alpha w_\alpha^*
 >\rho\sum_\alpha\lambda_\alpha .
\]
Thus $\Phi=\sum_\alpha\lambda_\alpha\phi_\alpha/\sum_\alpha\lambda_\alpha$
satisfies $\langle f-g,\Phi\rangle>\rho$ for every admissible $g$.
Putting $g=1_{\{\Phi>0\}}$ and using $0\le f\le\nu$ gives
\[
 \rho<\langle f,\Phi\rangle-\mathbb E\Phi_+
          \le\langle\nu-1,\Phi_+\rangle .
\]
For $-1\le x\le1$ let $B$ be a sum of $m$ independent zero-one
variables with mean $(1+x)/2$ each. Then
$P_m(x)=\mathbb E(2B/m-1)_+$ is a polynomial of degree at most $m$
by expansion over the possible outcomes. It differs from $x_+$ by at
most $1/\sqrt m$, since $2B/m-1$ has mean $x$ and variance
$(1-x^2)/m$ and the positive part has Lipschitz constant one.
The multiplicative property of the convex hull and
\eqref{eq:lowertest} show that
$\langle\nu-1,P_m(\Phi)\rangle=o(1)$ for every fixed $m$, uniformly
in $\Phi$. Also $\mathbb E|\nu-1|\le 2+o(1)$ by
\eqref{eq:lowercopies}. First taking $m$ sufficiently large in terms
of $\rho$ and then using the two limits contradicts the strict
inequality. Since the test list is symmetric in sign, this proves
the asserted bound for the minimum.

Take this minimizing $g$ as $g_a$. Its choice involves only the group,
the function $f_a$ and the five-variable test family. The same
coordinate bijections as above therefore give, for every $I$ containing
$a$ and $D_a=(f_a-g_a)(u_a)$,
\begin{equation}\label{eq:lowerbounded}
 \mathbb E_{y_{\widehat a}}D_a
      \prod_{j\ne a} H_j((y_k)_{k\notin\{a,j\}})=o(1)
                  \qquad (|H_j|\le1) .
\end{equation}

\smallskip
\noindent\emph{An estimate with one variable duplicated.}
Fix $j\in I$. Write $y^{[s]}$ for the tuple with $y_j$ replaced by
$y_j^s$ for $s=0,1$. For arbitrary real functions
$|F_i^s|\le1+V_i$ on the variables omitting $i$, we have
\begin{equation}\label{eq:lowerdouble}
 \mathbb E (V_j-1)
       \prod_{i\ne j}\prod_{s=0}^1 F_i^s(y^{[s]}_{\widehat i})=o(1).
\end{equation}
To see this, successively process each $k\ne j$. At the start of a
step let $B$ be the set of duplicated variables, initially $\{j\}$.
At index $i$ there is one factor for each choice of copies on
$B\setminus\{i\}$. These are $V_j-1$ at $j$, $1+V_i$ at already
processed indices, and $F_i^s$ elsewhere with $s$ the choice at $j$.
Let $J$ be the product of the factors at $k$, and $M$ the product
of the corresponding $1+V_k$ factors. Both are independent of $y_k$.
If $H$ denotes the product at the other indices, then
\[
 \left|\mathbb E J\,\mathbb E_{y_k}H\right|^2
 \le (\mathbb E M)\,\mathbb E M(\mathbb E_{y_k}H)^2 .
\]
Indeed $|J|\le M$ and Cauchy--Schwarz applies with weight $M$.
The first factor is bounded by expansion and \eqref{eq:lowercopies}.
Expanding the square on the right duplicates $y_k$, leaving $M$
in place just once. Thus the second factor has exactly the indicated
form for $B\cup\{k\}$. At the end there is a full set of copies of
$V_j-1$ and of $1+V_i$ for $i\ne j$. Expanding, we encounter only
subsets of distinct pairs in \eqref{eq:lowercopies}. Replacing each
subproduct mean by one gives zero, owing to the factors at $j$.
The remaining errors are $o(1)$, and the inequalities backwards
prove \eqref{eq:lowerdouble} uniformly.

\smallskip
\noindent\emph{Induction on factors bounded by the divisor weights.}
Mark a subset of $I\setminus\{a\}$, using $|F_i|\le V_i$ at marked
indices and $|F_i|\le1$ elsewhere. With no marks, fix $y_a$ and use
\eqref{eq:lowerbounded} to obtain \eqref{eq:lowerone}.
Otherwise choose a marked $j$ and set
\[
 H=\mathbb E_{y_j}D_a\prod_{i\ne a,j} F_i,\qquad
 B'=\mathbb E_{y_j}(1+V_a)
             \prod_{\substack{i\ne a,j\\i\text{ marked}}} V_i .
\]
These are functions of $y_{\widehat j}$ and $|H|\le B'$.
By \eqref{eq:lowercopies},
$\mathbb E B'=2+o(1)$ and $\mathbb E (B')^2=4+o(1)$.
Indeed, squaring duplicates only $y_j$, present in each of the forms
under this average, so the two copies at an index are distinct.
In particular $\mathbb E(B'-2)^2=o(1)$. Next,
\[
 |\mathbb E F_jH|^2
    \le (\mathbb E V_j)\mathbb E V_jH^2
    =(1+o(1))(\mathbb E H^2+o(1)).
\]
The final equality follows by expanding the square with two copies
of $y_j$ and applying \eqref{eq:lowerdouble}, since $|D_a|\le1+V_a$.
Put $H'=\max(-2,\min(2,H))$. Then $|H-H'|\le |B'-2|$ and
$\mathbb E H^2=O(1)$, so Cauchy--Schwarz gives
\[
 \mathbb E H^2=\mathbb E HH'+o(1)=o(1).
\]
For the last equality expand $H$ and use induction with $H'/2$
in place of $F_j$, removing the mark at $j$. This completes the
induction. Replacing one factor at a time proves the last statement
of the lemma. All estimates are uniform since the finite expansions
have bounded lengths, and the choice of $m$ in the polynomial
approximation depends only on the tolerance.
\end{proof}

\subsection{A restriction on the step}

Let $m=\lfloor hN/5\rfloor$, $J=\{0,\ldots,m-1\}\subset G$ and
$\ell_0$ a nearest integer to $3hN/2$. For large $N$ take
\[
 v(\ell)=\frac1m\sum_{y\in G}1_J(y)1_J(y+\ell-\ell_0),
 \qquad \rho_N=\mathbb E_\ell v(\ell)=\frac mN .
\]
Thus $0\le v\le1$. For positive values of $v$, the representative of
$\ell$ lies within $m$ of $\ell_0$ since $h<1/10$, so
$1.2h<\ell/N<1.8h$ for large $N$.

The multiplier $v(\ell)$ can be inserted in \eqref{eq:lowerone}
without an extra form. For $\xi\in G$ write
$\mathbf e_\xi(y)=\exp(2\pi i\xi y/N)$ and
$\widehat H(\xi)=\mathbb E_y H(y)\overline{\mathbf e_\xi(y)}$.
Summing the finite geometric progression gives
$\sum_\xi\mathbf e_\xi(y)=N1_{\{y=0\}}$. Hence
$H=\sum_\xi\widehat H(\xi)\mathbf e_\xi$ and
$\sum_\xi|\widehat H(\xi)|^2=\mathbb E|H|^2$ by expansion.
In particular the definition of $v$ gives
\[
 |\widehat v(\xi)|=\frac{N}{m}|\widehat{1_J}(\xi)|^2,\qquad
 \sum_\xi |\widehat v(\xi)|=1 .
\]
For any two distinct $i,j$ other than the index $a$ being replaced,
\[
 (b_j-b_i)\ell=u_i-u_j-e_i+e_j
\]
in $G$. Thus $\mathbf e_\xi(\ell)$ is a constant of modulus one times
a character in $u_i$ times one in $u_j$, using the inverse of
$b_j-b_i$ in $G$. Absorb these characters into the two factors at
$i,j$ without changing their bounds. The uniformity in
Lemma~\ref{lem:lowerreplace} and the last absolute sum give error
$o(1)$ after multiplication by $v$. The argument includes products
in which some of the other factors are one.

\subsection{The conditional first moment}

\begin{proof}[Proof of Proposition~\ref{prop:lower}]
Take the functions
\[
 \begin{split}
 I_*&=(0.32,0.43),\qquad I_a=(0.30,0.45)\quad(1\le a\le H_0),\\
 f_i(u)&=\theta\beta\log N\,
      1_{\{Au+d_i\text{ prime}\}}\,1_{I_i}(u/N).
 \end{split}
\]
For large $N$ every prime in these supports exceeds $R$, so
$f_i\le\nu_{d_i}$, including $i=*$. Set
\[
 M_*=\mathbb E_{n,\ell}v(\ell)f_*(u_*) .
\]
Since $(n,\ell)\mapsto(u_*,\ell)$ is bijective, the fixed-modulus
prime asymptotic of Lemma~\ref{lem:ap} with modulus $A$ gives
\begin{equation}\label{eq:lowermstar}
 M_*=\rho_N\mathbb E_{u_*} f_*(u_*)
      =\theta |I_*|\rho_N+o_{\mathrm{fix}}(1).
\end{equation}
Indeed the progression has interval length $AN|I_*|$ and
$\beta A/\varphi(A)=1$. Shifting either endpoint by a bounded amount
for fixed $A$ does not affect this asymptotic.

Fix any representative with $u_*/N\in I_*$. On the full interval
$1.2h<\ell/N<1.8h$ the integer
\[
 u_*-(b_a-b_*)\ell+e_a-e_*
\]
divided by $N$ differs from $u_*/N$ by at most
$1.8\epsilon+O_{\mathrm{fix}}(1/N)$ since
$0<b_a-b_*\le Z_0$. Hence it lies after division in $I_a$,
and before division it is the representative of $u_a$.
As $\ell$ runs through this interval, $Au_a+d_a$ therefore runs
down an arithmetic progression of step in absolute value
$P=A(b_a-b_*)$. Every prime divisor of $b_a-b_*$ divides $U$,
so $P$ has precisely the same prime divisors as $A$.
The progression is reduced modulo $P$ because it is $d_a$ modulo
$A$, and $P/\varphi(P)=1/\beta$.

For any fixed subinterval $J'$ of $(1.2h,1.8h)$ it follows that
\[
 \#\{\ell:\ell/N\in J',\ Au_a+d_a\text{ prime}\}
   =\frac{NP|J'|}{\varphi(P)\log N}
          +o_{\mathrm{fix}}(N/\log N)
\]
uniformly in the chosen $u_*$. Here and below $\ell$ in an interval
means its least nonnegative representative. To justify uniformity,
the progression gives all integers in one reduced class between
endpoints separated by $NP|J'|$, up to endpoint conventions.
Both endpoints divided by $N$ stay in a fixed compact subinterval of
$(0,\infty)$ for fixed data. Enclose that interval in a finite grid
of mesh at most $\delta$. Bracket the count by moving each endpoint
to the adjacent grid points on the inside and outside, using zero
as a lower bound for an empty interval. Lemma~\ref{lem:ap} applies
at all grid points and for all the finitely many reduced classes.
The two main terms after normalization by $N/\log N$ differ by
$O_{\mathrm{fix}}(\delta)$. Letting $\delta$ tend to zero proves the
claim.

On this interval $v(\ell)=(1-|\ell-\ell_0|/m)_+$, converging
uniformly as a function of $\ell/N$ to the values of
$(1-5|x-3h/2|/h)_+$. Its limiting integral is $h/5$.
Bracketing this continuous function by step functions on fixed
subintervals gives, using the last count and $\rho_N\to h/5$,
\begin{equation}\label{eq:lowerconditional}
 \mathbb E_\ell v(\ell) f_a(u_a)
       =\theta\rho_N+o_{\mathrm{fix}}(1)
       \qquad (u_*/N\in I_*).
\end{equation}
Indeed the factor $\beta$ cancels $P/\varphi(P)$, and the constant
function on the full interval gives a bounded normalized sum, so
uniform errors in the step approximation tend to zero.

Let $\mathbb E_*$ be expectation on $G^2$ with density
$v(\ell)f_*(u_*)/M_*$ relative to the uniform measure.
Multiplying \eqref{eq:lowerconditional} by $f_*(u_*)$ and averaging,
then dividing by \eqref{eq:lowermstar}, gives
$\mathbb E_* f_a(u_a)=\theta+o_{\mathrm{fix}}(1)$.
Choose the $g_a$ by Lemma~\ref{lem:lowerreplace}. For a single
index $a$ complete $a,*$ to a set $I$ of size six, putting one
at all the unused indices. By the multiplier argument,
\[
 \mathbb E_* g_a(u_a)=\theta+o(1).
\]
Division by $M_*$ is valid in the two limits because it tends for
fixed $w$ to $\theta |I_*|h/5>0$, independent of $w$ for our fixed
$c,e,W$.

Pointwise put $T_0=\sum_{a=1}^{H_0}g_a(u_a)$. Then
\[
 \sum_{\substack{1\le a_1,\ldots,a_5\le H_0\\
                  a_1,\ldots,a_5\ {\rm distinct}}}
       \prod_{j=1}^5 g_{a_j}(u_{a_j})\ \ge\ (T_0-4)_+^5 .
\]
In the ordered sum, after fixing any prefix of at most four distinct
indices the next choice has weight sum at least $(T_0-4)_+$, since
each excluded term is at most one. Apply this from the last choice
backwards. The function $x\mapsto (x-4)_+^5$ lies above every tangent
line since its derivative is nondecreasing. Averaging the tangent at
$\mathbb E_*T_0$ gives a lower bound of
$(H_0\theta-4+o(1))_+^5$ for the expectation of the displayed sum.
Now replace each product of the $g_a$ by that of the $f_a$ in the
expectation, retaining $v f_*$, with total error $o(1)$ since the
number of products is fixed. Using \eqref{eq:lowergain} and dividing
by the number $(H_0)_5=H_0(H_0-1)\cdots(H_0-4)$ of ordered choices
gives
\[
 \binom{H_0}{5}^{-1}\sum_{|S|=5}
    \mathbb E_{n,\ell} v(\ell)f_*(u_*)\prod_{a\in S} f_a(u_a)
 \ \ge\ c_{\mathrm L}\rho_N,\qquad
 c_{\mathrm L}=\frac{\theta |I_*|(H_0\theta-4)^5}{2(H_0)_5}>0 .
\]
Here each subset occurs $5!$ times. The bound holds for all
sufficiently large $w$ and then all sufficiently large admissible $N$,
simultaneously for every $t$ and allowed pair of residues.
Indeed after division by $\rho_N$ the lower bound before absorbing
errors is $2c_{\mathrm L}+o(1)$ in the specified order of limits.

For any nonzero term, $u_*/N\in I_*$ and $v(\ell)>0$ give
$0.31<(u_*+b_*\ell-e_*)/N<0.44$ for large $N$.
Thus the numerator is exactly $n$ in $[0,N)$.
The verification of the representatives of all $u_a$ above now
proves \eqref{eq:lowerlift} with no reduction modulo $N$.
It follows that $x$ and the six primes belong to $(X/4,X/2)$,
since $0\le Ut+r<A$ and $0<d_i<A$. Moreover
$q/(UN)=\ell/N+s/(UN)$ lies in $(h,2h)$, which gives precisely
the step restriction in \eqref{eq:box}. The six primes are distinct
since $q>0$ and all $B_i$ are distinct.

Use $v\le1$, sum over $t$ and multiply by $N^2$.
Removing the six prime weights gives a lower bound for the count
averaged over subsets of
\[
 c_{\mathrm L} K N^2\rho_N(\theta\beta\log N)^{-6}.
\]
No pair is repeated across the layers $t$ by uniqueness of the
representation. Finally
\[
 K N^2\rho_N\sim\frac{\epsilon X^2}{5R_0 U^3},
 \qquad \frac{\log X}{\log N}\longrightarrow1
\]
for fixed $U$. Comparison with $\mathcal B_X$ proves the assertion,
for instance with $\kappa_{\mathrm L}=2c_{\mathrm L}/(5\theta^6)$.
\end{proof}

\section{Primes in fixed progressions and prime ideal norms}\label{sec:analytic}

We need three estimates. The first two allow the threshold for $X$
to depend on all the fixed data. The third will be summed over a
growing family of fields.

\begin{lem}\label{lem:ap}
For a fixed integer $m\ge1$, a reduced residue $a\bmod m$ and fixed
$0\le u<v$,
\[
 \#\{p\text{ prime}:uX<p<vX,\ p\equiv a\bmod m\}
 \sim\frac{(v-u)X}{\varphi(m)\log X}.
\]
Either endpoint may be included. For $m=1$ there is a single
residue class and the unit group is trivial.
\end{lem}

Let $K$ be a number field containing $i=\sqrt{-1}$, of degree
$n=2r$ and absolute discriminant $\Delta=|\Delta_K|$. Write
$\OO=\OO_K$ for its ring of integers and use $\mathfrak p$ for a nonzero prime ideal of $\OO$,
with $\Norm\mathfrak p=\#(\OO/\mathfrak p)$.

\begin{lem}\label{lem:fixed}
Fix $K,m,a,u,v$ as above with $u>0$. Suppose that for each rational
prime $p\mid m$ at least one component of $K\otimes_{\Q}\Q_p$ is
unramified over $\Q_p$. Then
\[
 \limsup_{X\to\infty}\frac{\varphi(m)\log X}{(v-u)X}
 \#\{\mathfrak p:uX\le\Norm\mathfrak p\le vX,\
              \Norm\mathfrak p\equiv a\bmod m\}\ \le\ 2 .
\]
\end{lem}

\begin{lem}\label{lem:vary}
For every number field $K$ containing $i$ and every
$X\ge2$, with an absolute implied constant,
\[
 \Psi_K(X):=\sum_{\substack{\mathfrak p,\ j\ge1\\
                         (\Norm\mathfrak p)^j\le X}}
           \log\Norm\mathfrak p
 \ll X+\sqrt X\,\log^2(2X)(\log\Delta+n).
\]
\end{lem}

\subsection{Ideal arithmetic and lattices}
Take $K$ containing $i$.
By Section~\ref{sec:fields}, the images of $\OO$ under one embedding from
each conjugate pair form a full lattice in $\CC^r$. Write $x_j$ for
the images of $x\in K$ and $N(x)=\prod_j |x_j|^2$ for the field norm.
Every nonzero integral ideal $I$ contains some $(x)$ with $x\ne0$.
The index of $(x)$ in $\OO$ is the absolute determinant of
multiplication by $x$, namely $N(x)$. The index is finite since
the adjugate shows that the image contains $N(x)\OO$. The volume
of a basis cell of a sublattice is its index times the original
volume, by taking one translate of the original cell per coset
and repartitioning into a basis cell by lattice translations. This computes
$\Norm I=[\OO:I]$ by volume ratios and shows it is finite. Thus
every nonzero prime ideal is maximal, since multiplication by a
nonzero element of a finite domain permutes the domain.

For clarity, a nonzero fractional ideal is a nonzero integral
ideal divided by a positive integer. Products are generated by
pairwise products, and $I^{-1}=\{z\in K:zI\subseteq\OO\}$ is a
fractional ideal, as is seen by bounding $I$ between two principal
fractional ideals. Every nonzero proper integral ideal contains a
product of nonzero prime ideals. Indeed, if $bc\in I$ with $b,c\notin I$,
the product of $I+(b)$ and $I+(c)$ lies in $I$, and one can induct on
the index. Given $0\ne a_0\in\mathfrak p$, take a product of minimal
length contained in $(a_0)$. A factor is contained in $\mathfrak p$
by primality, hence equals it. The product of the remaining factors
contains a $b_0\notin(a_0)$, with the empty product understood as
$\OO$. Thus $b_0/a_0\in\mathfrak p^{-1}\setminus\OO$. The integral
ideal $\mathfrak p\mathfrak p^{-1}$ contains $\mathfrak p$ and cannot
equal it, since then multiplication by $b_0/a_0$ would preserve a full
lattice and give a monic integral equation by its matrix. Hence
$\mathfrak p\mathfrak p^{-1}=\OO$. Likewise, for $0\ne I\subseteq
\mathfrak p$, the integral ideal $I\mathfrak p^{-1}$ strictly
contains $I$. Each proper $I$ lies in a maximal ideal by finiteness
of the quotient, and a maximal ideal is prime since the quotient
is a field. Induction gives a factorization, and primality,
maximality and cancellation give uniqueness. On clearing denominators
this also gives invertibility for fractional ideals.

For any such $I$ some $a_1\in I$, $b_1\in I^{-1}$ have product
outside $\mathfrak p$ since $II^{-1}=\OO$. Scaling $b_1$ by an
element of $\OO$ we can take $a_1b_1\equiv1\bmod\mathfrak p$.
Then $z\equiv a_1(b_1z)\bmod I\mathfrak p$ for all $z\in I$, and
$a_1\notin I\mathfrak p$ by multiplication by $b_1$. Thus
$I/I\mathfrak p$ has dimension one over $\OO/\mathfrak p$.
Multiplying indices proves multiplicativity of the norm, extended
by volume ratios to fractional ideals. In particular each
$\mathfrak p$ has norm $p^{f_{\mathfrak p}}$ where $p$ is the
characteristic of its residue field. The latter is a finite
vector space over $\F_p$ of dimension $f_{\mathfrak p}$. We have
\begin{equation}\label{an:degrees}
 \sum_{\mathfrak p\mid(p)} f_{\mathfrak p}\le n
\end{equation}
by taking norms in the factorization of $(p)$. Each distinct
embedding $K\longrightarrow\Q_p$ gives a distinct ideal of norm $p$.
Indeed, such embeddings correspond to distinct linear factors of a
generator polynomial over $\Q_p$, hence to separate $\Q_p$
components. By \eqref{sha:localbasis}, reducing $\OO$ modulo $p$
gives the product of the integral component rings modulo $p$.
Projection to the indicated $\F_p$ factors has distinct kernels.

A box of volume larger than a lattice cell contains two points
differing by a nonzero lattice vector, by partitioning into cells
and translating the parts into one cell. Apply this to $I$ with
a cube of side twice the $n$th root of its cell volume. The resulting
$0\ne\alpha\in I$ satisfies $N(\alpha)\ll_K\Norm I$, so
$(\alpha)I^{-1}$ has bounded norm. There are only finitely many
sublattices of any given index $d$, since they contain $d\OO$
(the order of an element of the quotient divides $d$ by counting
cosets). This proves that the fractional ideals modulo principal
ideals form a finite group.

Write $H=\{y\in\RR^r:\sum_j y_j=0\}$ and
$\lambda(x)=(\log |x_j|)_j$ for $x\ne0$. Unit logarithms belong to
$H$. For $y\in H$ use the box argument on $\OO$ with squares of
sides $C_K e^{y_j}$ in the complex coordinates, choosing $C_K$ large
enough just once. This gives $0\ne\alpha\in\OO$ with
$|\alpha_j|\le\sqrt2 C_K e^{y_j}$. The inequality $N(\alpha)\ge1$
now bounds $\log|\alpha_j|-y_j$ below as well. The ideals
$(\alpha)$ have bounded norm. Dividing $\alpha$ by a fixed generator
of each such ideal gives a unit with logarithm at bounded distance
from $y$. Thus unit logarithms span $H$, since distances to any
proper subspace are unbounded. Choose units whose logarithms form
a real basis of $H$, and let $G$ be the subgroup they generate.
Then $\lambda$ is injective on $G$ and $\lambda(G)$ has a bounded
half-open fundamental parallelepiped $P$ in $H$. Reducing any
unit logarithm into $P$ leaves only finitely many possible units,
by lattice discreteness and boundedness of all the embeddings. Put
$h=[\OO^\times:G]<\infty$. For $r=1$ take $G=\{1\}$, $P=\{0\}$.

\subsection{Counting ideals with a norm character}
Let $m$ satisfy the hypothesis of Lemma~\ref{lem:fixed}. The determinant
of multiplication defines a homomorphism
\begin{equation}\label{an:norm}
 (\OO/m\OO)^\times\longrightarrow(\Z/m\Z)^\times
\end{equation}
which is onto. To see this, use the Chinese remainder decomposition
at the prime powers $p^k\Vert m$, and reduce \eqref{sha:localbasis}
modulo $p^k$. Keep all entries equal to one except at one
unramified component of degree $f$. Its integral basis over $\Z_p$
reduces to a basis of the residue field of size $p^f$. The embeddings
of that field over $\F_p$ are the first $f$ powers of $x\mapsto x^p$,
starting with the identity. They are distinct by the root bound for
$X^{p^a}-X$ when $0<a<f$, and there are at most $f$ by the generator
argument in Section~\ref{sec:fields}. Thus the reduced norm is the
$(p^f-1)/(p-1)$ power, onto by cyclicity. Lift a representative of
the desired nonzero residue, which is a unit since the determinant
is a unit. For $1\le j<k$, multiplying it by $1+p^j t$ changes the
determinant by a factor
\[
 1+p^j\Tr(M_t)\pmod {p^{j+1}},
\]
where $M_t$ is multiplication by $t$, by expanding the determinant.
The reduced trace is the linear map $t\mapsto\sum_{a=0}^{f-1}t^{p^a}$.
It is nonzero by its degree and therefore onto $\F_p$. This corrects
successive digits and proves \eqref{an:norm}, also for $p=2$.

For each ideal class choose an integral representative $J$ coprime
to $m\OO$. Indeed, for an integral representative $I$ choose
$\alpha\in I^{-1}$ outside $\mathfrak p I^{-1}$ for all
$\mathfrak p\mid(m)$, and take $\alpha I$. Each exclusion is
possible by the one-dimensional quotient proved above, and can be
met simultaneously by summing individual choices multiplied by
elements of $\OO$ congruent to one at the designated prime and zero
at the others. Such coefficients are products of elements from the
other primes rescaled modulo the designated one by maximality.
If there are no exclusions take $\alpha=1$.

Integral ideals $I$ of class $[J]^{-1}$ correspond to nonzero
$\alpha\in J$ modulo units by $IJ=(\alpha)$. To count them impose
\[
 t=N(\alpha)^{1/n}\le (X\Norm J)^{1/n},\qquad
 \lambda(\alpha)-(\log t)\mathbf 1\in P .
\]
The first condition says $\Norm I\le X$, and the second counts
each such ideal exactly $h$ times. The region in $\CC^r$ is the
dilate by $(X\Norm J)^{1/n}$ of the bounded region parametrized by
\[
  (t e^{y_j+i\theta_j})_{j=1}^r,\qquad
 0<t\le1,\quad y\in P,\quad 0\le\theta_j<2\pi .
\]
Its volume is positive, since at interior parameters the moduli
recover $t$ and $y$ continuously and the arguments recover the
angles locally. Its boundary lies in the images of the faces of
the closed parameter box, including the origin at $t=0$. In basis
coordinates for $P$ these maps have bounded first derivatives.
Divide each face into $O_K((1+L)^{n-1})$ boxes of side at most
$1/L$ for dilation $L\ge1$. Each dilated image then has bounded
diameter and meets only boundedly many cells of any fixed lattice,
by separation of lattice points. Counting whole cells and allowing
for these boundary cells gives, for each coset of $mJ$ in $J$, a
count equal to the dilated volume divided by the cell volume of
$mJ$, with error $O_{K,m}(1+X^{1-1/n})$.

Reduction identifies $J/mJ$ with $\OO/m\OO$, since $J+m\OO=\OO$
and $J\cap m\OO=mJ$ by multiplying by a decomposition of one.
Furthermore $\Norm J$ is prime to $m$ and
$\Norm I=N(\alpha)/\Norm J$. A residue has unit determinant precisely
when it is a unit, by the multiplication matrix and its inverse.
A character of $(\Z/m\Z)^\times$ is a homomorphism into
$\CC^\times$, so every value has modulus one by finiteness. Extend
it by zero on nonunits. For each such $\chi$, the sum of the weights
$\chi(N(\alpha))\overline{\chi(\Norm J)}=\chi(\Norm I)$ over these cosets
is zero for $\chi\ne\chi_0$, where $\chi_0$ is one on all units.
Indeed \eqref{an:norm} makes all unit norm residues equally frequent,
and multiplication by a unit on which $\chi$ differs from one
annuls the character sum. For $\chi_0$ the sum is positive. Adding
the counts over the chosen representatives and dividing by $h$ gives
\begin{equation}\label{an:ideals}
 A_\chi(X):=\sum_{\Norm I\le X}\chi(\Norm I)
 =c_{K,m}\mathbf 1_{\chi=\chi_0} X + O_{K,m}(1+X^{1-1/n}),
 \qquad c_{K,m}>0 ,
\end{equation}
where ideal sums are over nonzero integral ideals.
For $K=\Q$ we use the same notation with $n=1$. Then
\eqref{an:ideals} follows from periodicity, with
$c_{\Q,m}=\varphi(m)/m$.

\subsection{Boundary values of logarithmic derivatives}
For both cases in \eqref{an:ideals} define for $\Re s>1$
\[
 L_\chi(s)=\sum_I\chi(\Norm I)(\Norm I)^{-s}
 =\prod_{\mathfrak p}(1-\chi(\Norm\mathfrak p)
                          (\Norm\mathfrak p)^{-s})^{-1}.
\]
Absolute convergence follows from the count with $m=1$ by summing
over dyadic intervals, and ideal factorization gives the product.
The series of logarithms obtained from $-\log(1-z)=\sum_{j\ge1}z^j/j$
converges absolutely there, proving nonvanishing. At $m=1$ denote
the ideal Dirichlet series by $\zeta_K(s)$, and write $\zeta(s)$ when
$K=\Q$. The integral
\[
 L_\chi(s)=s\int_1^\infty A_\chi(x)x^{-s-1}\,dx
\]
follows by integrating each summand. Substituting \eqref{an:ideals}
gives $c_{K,m}\mathbf 1_{\chi=\chi_0}s/(s-1)$ plus a function
holomorphic for $\Re s>1-1/n$, since on any compact subset the
integral of the error still converges absolutely with any fixed
power of $\log x$ inserted. Here and below we use the Taylor
expansion and uniqueness argument of Section~\ref{sec:twists}. In particular
a locally uniform limit of holomorphic functions is holomorphic,
by passing to the limit in the circle formula and expanding its
kernel on smaller disks.

Write $F_\chi=-L_\chi'/L_\chi$. For $\Re s>1$ the logarithm series
can be differentiated term by term, giving
\[
 F_\chi(s)=\sum_{\mathfrak p,\ j\ge1}
 \chi((\Norm\mathfrak p)^j)(\log\Norm\mathfrak p)
                  (\Norm\mathfrak p)^{-js}.
\]
No $L_\chi$ vanishes at $1+it$ for real $t\ne0$. In fact
$3+4\cos\theta+\cos(2\theta)=2(1+\cos\theta)^2\ge0$ applied termwise
to the real parts of the logarithm series gives
\[
 |L_{\chi_0}(\sigma)|^3 |L_\chi(\sigma+it)|^4
                        |L_{\chi^2}(\sigma+2it)|\ge1
 \qquad(\sigma>1).
\]
At primes away from $m$ the angle is the argument of
$\chi((\Norm\mathfrak p)^j)(\Norm\mathfrak p)^{-ijt}$, and at primes
over $m$ all terms are zero. A zero of the middle factor at the
limit would force the product to tend to zero as $\sigma\downarrow1$,
since the first factor has only a simple pole before cubing.

A character on a subgroup of a
finite abelian group extends upon adjoining an element $g$ of order
$d$ modulo that subgroup. Choose any $d$th root of the assigned
value at $g^d$ as the value at $g$. The unique representation with
exponent of $g$ in $[0,d)$ verifies the extension law and gives
exactly $d$ choices. Starting with the trivial subgroup gives as
many characters as elements, and starting with a cyclic subgroup
gives a character separating any specified nonidentity element from
one. Multiplication by that character makes the sum over all characters
vanish at this element. Consequently $\sum_\chi F_\chi(\sigma)\ge0$
for real $\sigma>1$. Multiplying by $\sigma-1$ and taking the limit
gives
\begin{equation}\label{an:onezero}
 \sum_{\chi\ne\chi_0}m_\chi\le1,\qquad
 m_\chi=\ord_{s=1}L_\chi(s)\quad(\chi\ne\chi_0).
\end{equation}
Here $\chi_0$ contributes $1$ and each zero contributes the negative
of its multiplicity, by the local power series.

For $K=\Q$ we have $m_\chi=0$ for every nonprincipal character. A nonreal character with a zero at $1$
would also give a zero for its distinct conjugate, contrary to
\eqref{an:onezero}. Suppose a real nonprincipal $\chi$ had a zero at $1$.
Then $D(s)=\zeta(s)L_\chi(s)$ would be holomorphic for $\Re s>0$.
In $\Re s>1$ its coefficients are $b_d=\sum_{e\mid d}\chi(e)$.
They are nonnegative, and $b_d\ge1$ for squares, by multiplying
the local sums $1+\chi(p)+\cdots+\chi(p)^a$ with
$\chi(p)\in\{0,1,-1\}$. The Taylor series at $2$ converges at
$1/2$. Differentiating the absolutely convergent series near $2$,
then summing nonnegative terms, gives
\[
 D(1/2)=\sum_{j\ge0}\sum_{d\ge1}
     b_d d^{-2}\frac{((3/2)\log d)^j}{j!}
 =\sum_{d\ge1} b_d d^{-1/2}.
\]
The squares alone give a divergent harmonic sum, a contradiction.

For our reduced residue $a$ set
\begin{equation}\label{an:residue}
 \begin{aligned}
 F_a^*(s)&=\frac1{\varphi(m)}\sum_\chi\overline{\chi(a)}F_\chi(s)
        =\sum_{d\ge1} c_d d^{-s}\qquad(\Re s>1),\\
 c_d&=\mathbf 1_{d\equiv a\bmod m}
     \sum_{(\Norm\mathfrak p)^j=d,\ j\ge1}\log\Norm\mathfrak p,\qquad
 R_a=\frac{1-\sum_{\chi\ne\chi_0}\overline{\chi(a)}m_\chi}
              {\varphi(m)} .
 \end{aligned}
\end{equation}
The function $F_a^*(s)-R_a/(s-1)$ is holomorphic in a neighborhood
of each compact segment of $\Re s=1$. Thus $R_a$ is real and
nonnegative by the limit of $(\sigma-1)F_a^*(\sigma)$ from the
right. We have $R_a\le 2/\varphi(m)$ by \eqref{an:onezero}, and
$R_a=1/\varphi(m)$ for $\Q$.

\subsection{From the boundary line to intervals}
For either set of coefficients in \eqref{an:residue} and $X>1$,
put $\sigma_X=1+1/\log X$ and define
\[
 M_X(f)=\sum_{d\ge1}c_d d^{-\sigma_X}f(\log(d/X)).
\]
First let $f$ be integrable and admit a representation
$f(y)=\int_{-B}^B h(t)e^{ity}\,dt$ with $h$ continuous. Then
\begin{equation}\label{an:test}
 M_X(f)=R_a\int_0^\infty e^{-x/\log X}f(x-\log X)\,dx+o(1)
 \ \longrightarrow\ e^{-1} R_a\int_{\RR} f(y)\,dy .
\end{equation}
Indeed the absolutely convergent series gives the integral of
$h(t)e^{-it\log X}F_a^*(\sigma_X-it)$. The polar term follows by
writing $(\sigma_X-1-it)^{-1}$ as the integral of
$e^{-(\sigma_X-1-it)x}$ on $x\ge0$. For the remaining term its
amplitude converges uniformly on $[-B,B]$ to a continuous function.
Approximate the latter uniformly by step functions and integrate
$e^{-it\log X}$ on each step to get the $o(1)$. Substitution
$y=x-\log X$ proves the limit in the polar term. The multiplier
on $y\ge-\log X$ is at most one and tends to $e^{-1}$ on every
bounded interval, so integrability controls the tails.

For a nonnegative kernel take $k(y)=(\sin y/y)^2$, filled in by
$k(0)=1$. Squaring the integral of $e^{ity}/2$ on $[-1,1]$ gives
\[
 k(y)=\int_{-2}^2(2-|t|)e^{ity}\,\frac{dt}{4}.
\]
It is integrable by $k(y)\le\min(1,y^{-2})$, and bounded below by
a positive constant for $|y|\le1$. In particular \eqref{an:test}
with $X=Y$ shows that
\begin{equation}\label{an:unitmass}
 \sup_{Y>0}\ \sum_{Y\le d\le eY}\frac{c_d}{d}<\infty .
\end{equation}
For large $Y$, use $d^{-1/\log Y}\ge e^{-2}$ in this interval.
Bounded $Y$ involves only finitely many $d$. Since $d^{-\sigma_X}
\le d^{-1}$, \eqref{an:unitmass} bounds the mass in every unit
interval of the variable $\log(d/X)$ independently of $X$ and the
interval. The bound here may depend on the field and the modulus.

For a continuous compactly supported $f$, put
$k_T(y)=Tk(Ty)/\int_{\RR}k$ for $T\ge1$, and
$f_T(y)=\int_{\RR} f(z)k_T(y-z)\,dz$. These functions $f_T$ are
integrable with $\int f_T=\int f$, and have the required
representation with density on $[-2T,2T]$
\[
 \frac{2-|t|/T}{4\int_{\RR}k}\int_{\RR} f(z)e^{-itz}\,dz .
\]
This follows by substitution in the finite integral for $k$.
Uniform continuity of $f$ gives uniform convergence $f_T\to f$,
since $k_T$ has integral one and its mass outside
$[-\eta,\eta]$ is $O(1/(T\eta))$. If $\operatorname{supp}f\subset
[-D,D]$, then $|f_T(y)|\ll_f T^{-1}(1+|y|)^{-2}$ for
$|y|\ge 2D+2$ by the pointwise kernel bound. Summing suprema over
unit intervals in \eqref{an:unitmass} now gives
$\sup_{X>1}|M_X(f_T-f)|\to0$. Taking $X\to\infty$ first and then
$T\to\infty$ proves \eqref{an:test} for $f$.

For fixed $0<u<v$ take $f(y)=e^{1+y}$ on the interval with endpoints
$\log u,\log v$ and zero outside. Either endpoint convention is
allowed, by squeezing its indicator between continuous piecewise
linear functions with transitions within distance $\eta$ of the
endpoints, multiplying by $e^{1+y}$, and letting $\eta\downarrow0$.
On this interval $d^{-1/\log X}\to e^{-1}$ uniformly. Positivity
therefore gives
\[
 \sum_{uX<d<vX}c_d=R_a(v-u)X+o(X).
\]
The terms with $j\ge2$ have total weight $O_{K,v}(\sqrt X\log X)$.
Indeed their rational primes are at most $\sqrt{vX}$, there are
at most $n$ ideals over each by \eqref{an:degrees}, and all the powers
of one ideal together contribute at most $\log(vX)$. For the first
powers $\log\Norm\mathfrak p=\log X+O_{u,v}(1)$, hence the prime
ideal count is $(R_a(v-u)+o(1))X/\log X$. This proves
Lemma~\ref{lem:fixed} and Lemma~\ref{lem:ap} for positive $u$.
To include $u=0$ in the latter, \eqref{an:unitmass} summed over
$[Ye^{-j-1},Ye^{-j}]$ for $j\ge0$ gives $\sum_{d\le Y}c_d=O_m(Y)$.
The number of primes up to $Y$ in the class is
$O_m(\sqrt Y+Y/\log Y)$, by separating those up to $\sqrt Y$.
This bounds the omitted interval up to $uX$ as $u\downarrow0$
after the limit in $X$, and finishes the proof.\qed

\section{A bound uniform in the number field}\label{sec:uniformideals}

In the proof of Lemma~\ref{lem:vary} let $K$ contain $i$.
We first continue its ideal Dirichlet series. The constants in the
growth bound on large circles may depend on $K$. We shall use this
bound only to pass to the limit on the horizontal sides of a strip.

\subsection{The completed zeta function}
Use on $\CC^r$ the pairing
$\langle x,y\rangle=2\Re\sum_j x_jy_j$ and measure
$\prod_j 2\,d\Re x_j\,d\Im x_j$. The pairing on $K$ is
$\Tr_{K/\Q}(xy)$, and its matrix in real coordinates has blocks
$\operatorname{diag}(2,-2)$. Thus the absolute determinant of a
trace matrix on a lattice basis is the square of the cell volume
in this measure. For a fractional ideal $\mathfrak a$ write
\[
 c_{\mathfrak a}=\sqrt\Delta\,\Norm\mathfrak a,\qquad
 \mathfrak a^\vee=\{x\in K:\Tr(x\mathfrak a)\subseteq\Z\}.
\]
These are its cell volume and its full dual lattice. In fact the
dual basis is obtained using the inverse rational trace matrix
and thus lies in $K$. This gives
$c_{\mathfrak a^\vee}=c_{\mathfrak a}^{-1}$ and
$(\mathfrak a^\vee)^\vee=\mathfrak a$. Also
$\mathfrak a^\vee=\OO^\vee\mathfrak a^{-1}$, since the trace
condition is equivalent to $x\mathfrak a\subseteq\OO^\vee$.
Consequently dualizing permutes the ideal classes.

For $t=(t_1,\ldots,t_r)$ with $t_j>0$ let
\[
 \theta_{\mathfrak a}(t)
 =\sum_{\alpha\in\mathfrak a}\exp\Big(-2\pi\sum_j t_j|\alpha_j|^2\Big).
\]
With coordinatewise inversion we have
\begin{equation}\label{an:poisson}
 \theta_{\mathfrak a}(t)
 =\frac{\theta_{\mathfrak a^\vee}(t^{-1})}
        {c_{\mathfrak a}\prod_j t_j}.
\end{equation}
In one complex coordinate the transform of
$\exp(-2\pi t_j|x_j|^2)$ with kernel
$\exp(-4\pi i\Re(x_jy_j))$ is
$t_j^{-1}\exp(-2\pi|y_j|^2/t_j)$. The two real Gaussian integrals
of Section~\ref{sec:twists} have frequencies $2\Re y_j,-2\Im y_j$
and the measure contributes a factor two. Sum the translated
Gaussian over $\mathfrak a$ as a function of the translation.
In lattice basis coordinates its Fourier frequencies correspond
to $y\in\mathfrak a^\vee$ by the pairing. Integrating over a basis
cell and then translating the pieces to tile all space gives
the Fourier coefficient at $y$ as the transform divided by
$c_{\mathfrak a}$. The translates converge uniformly on the cell
and the Fourier series converges absolutely, since the number of
lattice points up to radius $R$ is $O_{\mathfrak a}((1+R)^n)$
by a basis change, and similarly for the dual. The two continuous
functions with those coefficients agree. As in Section~\ref{sec:twists},
convolution in the $n$ lattice coordinates with the product of
the kernels $M^{-1}|\sum_{b=0}^{M-1}\exp(2\pi i b x)|^2$ gives zero
for their difference, and converges uniformly to it. Evaluating
at zero proves \eqref{an:poisson}.

Put $q=c_{\mathfrak a}\prod_j t_j$ and $d^\times t=\prod_j dt_j/t_j$.
The substitution $t_j\mapsto t_j|g_j|^2$ for $g\in G$ preserves
$\theta_{\mathfrak a},q$ and this measure. Write $\mathcal T$
for the quotient by these substitutions. Concretely take
\[
 \log t_j=\frac{\log q-\log c_{\mathfrak a}}r+y_j,\qquad
 y\in 2P .
\]
This is a fundamental region in logarithmic coordinates, with the
transverse lattice $2\lambda(G)$. The measure is a fixed positive
Jacobian times $dq/q$ and Lebesgue measure in the basis
coordinates of $H$. Denote by $V$ the volume of $2P$ including
this Jacobian, common to all $\mathfrak a$. Translates of $2P$, or
its negative, give the same integral by partition and lattice
translation.

For $\Re s>1$ we claim
\begin{equation}\label{an:unfold}
 \int_{\mathcal T}(\theta_{\mathfrak a}(t)-1)q^s\,d^\times t
 =h\Delta^{s/2}\left(\frac{\Gamma(s)}{(2\pi)^s}\right)^r
       \sum_{[I]=[\mathfrak a]^{-1}}(\Norm I)^{-s}.
\end{equation}
Group the nonzero elements of $\mathfrak a$ in $G$-orbits. Since
the group acts freely, the terms for one orbit of $\alpha$ integrate,
after the above substitutions, over the full positive orthant
exactly once. The integral equals
\[
 c_{\mathfrak a}^s\prod_j\int_0^\infty
  e^{-2\pi t_j|\alpha_j|^2}t_j^{s-1}\,dt_j
 =c_{\mathfrak a}^s N(\alpha)^{-s}
       \left(\frac{\Gamma(s)}{(2\pi)^s}\right)^r .
\]
Here $I=(\alpha)\mathfrak a^{-1}$ is integral of the indicated
class, and each such $I$ has $h$ orbits of generators of
$I\mathfrak a$. Since $N(\alpha)=\Norm I\,\Norm\mathfrak a$,
the factor $c_{\mathfrak a}^s N(\alpha)^{-s}$ is
$\Delta^{s/2}(\Norm I)^{-s}$. This proves the formula, first for real $s>1$
by summing nonnegative integrals. More explicitly, on bounded closed
logarithmic boxes the theta sum converges uniformly. The full integral
is the supremum over such truncations and over finite sets of terms,
and the two suprema commute.
The finite right side by \eqref{an:ideals} at $\Re s$ bounds the
absolute integrals for complex $s$, justifying all interchanges.

Set
\[
 J_{\mathfrak a}(s)=\int_{\mathcal T,\ q\ge1}
             (\theta_{\mathfrak a}(t)-1)q^s\,d^\times t .
\]
In the other part of \eqref{an:unfold} use \eqref{an:poisson}
and invert $t$. Then $q$ becomes $q^{-1}$ for the dual lattice.
The integral of $(q^{-1}-1)q^s$ on $0<q<1$ gives the elementary
term in the following expression for the left side of
\eqref{an:unfold},
\begin{equation}\label{an:split}
 J_{\mathfrak a}(s)+J_{\mathfrak a^\vee}(1-s)
       +V\left(\frac1{s-1}-\frac1s\right).
\end{equation}
Both $J$'s depend only on the respective ideal classes. For
$a\in K^\times$ the change from $a\mathfrak a$ to $\mathfrak a$
uses $t'_j=t_j|a_j|^2$, preserving $q$ with the corresponding cell
volumes. In the chosen fundamental region for $q\ge1$ we have
$t_j\gg_{\mathfrak a}q^{1/r}$ and thus
\[
 0\le\theta_{\mathfrak a}(t)-1
 \ll_{\mathfrak a}\exp(-b_{\mathfrak a}q^{1/r})
 \qquad (b_{\mathfrak a}>0).
\]
Indeed use half the exponent and the positive minimum length of
a nonzero lattice vector, then sum the remaining Gaussian at the
lower bound for $q=1$. This gives locally uniform convergence
even after inserting powers of $\log q$, making each $J$ entire.
For $|s|\le R$ its modulus is at most
$\exp(C_{\mathfrak a}(R+1)\log(R+2))$ by maximizing
$q^R\exp(-b_{\mathfrak a}q^{1/r}/2)$ and integrating the remaining
exponential.

Sum \eqref{an:split} over ideal classes and multiply by $s(s-1)/h$.
By \eqref{an:unfold} the resulting entire function equals
\begin{equation}\label{an:xi}
 \Xi(s)=s(s-1)\Delta^{s/2}
       \left(\frac{\Gamma(s)}{(2\pi)^s}\right)^r\zeta_K(s)
 \qquad(\Re s>1).
\end{equation}
It satisfies $\Xi(s)=\Xi(1-s)$ by the class permutation, is nonzero
at both $0$ and $1$ by the positive constant $V$ in each summand,
and has the bound
\begin{equation}\label{an:growth}
 \max_{|s|\le R}|\Xi(s)|\le
           \exp(C_K(R+1)\log(R+2)).
\end{equation}

To divide by the gamma factors, for $\Re s>0$ integrate by parts
repeatedly to obtain
\[
 \Gamma(s)=\lim_{M\to\infty}\int_0^M x^{s-1}(1-x/M)^M\,dx
 =\lim_{M\to\infty}\frac{M^s M!}{s(s+1)\cdots(s+M)} .
\]
The limit of integrals follows from $(1-x/M)^M\le e^{-x}$.
The reciprocals on the right converge locally uniformly on $\CC$ to
\begin{equation}\label{an:gamma}
 B(s)=s e^{\kappa s}\prod_{k\ge1}(1+s/k)e^{-s/k},
 \qquad
 \kappa=\lim_{M\to\infty}\left(\sum_{k\le M}\frac1k-\log M\right).
\end{equation}
The real limit exists by integral comparison and monotonicity.
On each bounded disk the logarithms of the tail factors are
$O(|s|^2/k^2)$, so the product gives an entire function whose only
zeros are simple at the nonpositive integers. Taking the product
of the two limits gives $B(s)\Gamma(s)=1$ in $\Re s>0$.
Consequently
\[
 \frac{\Xi(s)\Delta^{-s/2}((2\pi)^s B(s))^r}{s(s-1)}
\]
continues $\zeta_K$ holomorphically away from $1$, with a removable
singularity at $0$ because $r\ge1$. The value at $1$ can be set
arbitrarily when regarding this as a function on $\CC$. On
$\Re s>1$, grouping the absolutely convergent sum by norm counts
each nonzero integral ideal exactly once. Thus for $d\ge1$ the
coefficient at $d$ is the number of integral ideals of norm $d$.
The term of index zero in the series of (R) is zero.
On $\Re s>1-1/n$ away from the pole it agrees with the earlier
continuation for $m=1$ by uniqueness. Thus the Euler product and
the boundary calculation exclude zeros for $\Re s\ge1$, $s\ne1$.
We use the assigned value at $1$ only in applying (R).
In what follows $\zeta_K$ denotes the meromorphic continuation,
and $(s-1)\zeta_K(s)$ takes its removable value $c_{K,1}>0$ at $1$.

\subsection{A bound to the right of the critical line}
Put
\[
 D(s)=\frac{(s-1)\zeta_K(s)}{(s+1)^{n+1}},\qquad
 A(t)=\log\Delta+n\log(2+|t|).
\]
We claim that, with an absolute constant $C$,
\begin{equation}\label{an:majorant}
 \log |D(s)|\le C(\log\Delta+n)\qquad(\Re s\ge-1/2).
\end{equation}
At a zero the left hand side means $-\infty$.
For $\Re s\ge3/2$ the series of logarithms of the Euler factors
has absolute sum at most $n\log\zeta(3/2)$ by \eqref{an:degrees}.
This proves \eqref{an:majorant} for $\Re s\ge2$.
On $\Re s=-1/2$, symmetry in \eqref{an:xi} gives
\[
 |\zeta_K(s)|=\Delta^{1/2-\Re s}
 (2\pi)^{r(2\Re s-1)}
 \left|\frac{\Gamma(1-s)}{\Gamma(s)}\right|^r
 |\zeta_K(1-s)|.
\]
Here $\Gamma=1/B$ by \eqref{an:gamma}. Integration by parts and
continuation give $\Gamma(s+1)=s\Gamma(s)$, and $1-s=\bar s+2$
on this line. Since $\Gamma(\bar s)=\overline{\Gamma(s)}$,
the absolute gamma ratio equals $|s(s+1)|=|s+1|^2$.
Now $2r=n$, $|(s-1)/(s+1)|\le3$ and $\Re(1-s)=3/2$,
so \eqref{an:majorant} follows there.

In the intervening strip, \eqref{an:gamma} gives
$\log|B(s)|\le C_1(R+1)\log(R+2)$ for $|s|\le R$ by splitting at
$k=2R+2$, using $\log(1+R/k)+R/k$ before the split and
$O(R^2/k^2)$ after it. Thus \eqref{an:growth} bounds
$\log|D(\sigma+it)|$ above by $O_K(|t|\log |t|)$ in this strip
for $|t|\ge2$. On the rectangle of heights $\pm T$ apply the
maximum principle to $D(s)\exp(\varepsilon s^2)$, $\varepsilon>0$.
Indeed, at an interior maximum of the modulus the mean square on
a small circle equals the sum of the squared moduli of the Taylor
coefficients times the corresponding even powers of the radius,
by integration of the series. All nonconstant coefficients must vanish.
On the horizontal sides the product tends uniformly to zero as
$T\to\infty$, and on the vertical sides the added factor has modulus
at most $e^{4\varepsilon}$. Let $T\to\infty$, then
$\varepsilon\downarrow0$. This proves \eqref{an:majorant}.

By (R) and the boundary calculation, $D$ has no zeros in $\Re s>1/2$,
including at $1$ where the simple pole has been cancelled.
On the disk with center $s_0=2+it$ and radius $3/2$ integrate
the Taylor series of $D'/D$ and choose the constant to give a
logarithm of $D$ at $s_0$. Its exponential equals $D$ since their
quotient has derivative zero. Write the logarithm as
$\sum_{j\ge0} a_j(s-s_0)^j$. On the circle of radius $0<b<3/2$
the real part $u$ of this series has mean $\Re a_0\ge-C' A(t)$
by the Euler product at $s_0$ and $|s_0-1|\ge1$. For $j\ge1$,
\[
 \frac{a_j b^j}{2}
 =\frac1{2\pi}\int_0^{2\pi}
 \big(u(s_0+be^{i\theta})-C(\log\Delta+n)\big)e^{-ij\theta}\,d\theta .
\]
By \eqref{an:majorant} its modulus is at most
$C(\log\Delta+n)-\Re a_0\ll A(t)$. Letting $b\uparrow3/2$
and summing the differentiated series, we obtain
\begin{equation}\label{an:strip}
 \left|\frac{\zeta'_K}{\zeta_K}(s)\right|\ll \delta^{-2} A(t)
 \quad\left(\tfrac12+\delta\le\Re s\le 2,\ |s-1|\ge\tfrac14,\
 0<\delta\le\tfrac14,\ t=\Im s\right).
\end{equation}
Indeed $\sum_{j\ge1} j x^{j-1}=(1-x)^{-2}$ with
$x=|s-s_0|/(3/2)\le1-2\delta/3$, and the two rational terms in
$D'/D-\zeta'_K/\zeta_K$ are $O(n)$ there.

\subsection{A weighted count of prime ideal powers}
For a function holomorphic on and inside
a rectangle except for finitely many simple poles in the interior,
the positively oriented boundary integral divided by $2\pi i$ equals
the sum of the residues.
Subtract the terms $c/(s-s_*)$ of the principal parts. The remainder
integrates to zero by the triangle argument of Section~\ref{sec:twists}.
For each subtracted term, write
$ds/(s-s_*)=d\log|s-s_*|+i\,d\arg(s-s_*)$ along the sides. The
change in $\log|s-s_*|$ is zero and the change in argument is $2\pi$, since from an interior point every
ray meets the rectangle boundary once. This proves the formula
for the contours needed here.

For $u>0$ it follows that
\[
 \frac1{2\pi i}\int_{2-i\infty}^{2+i\infty}
         \frac{u^s}{s(s+1)}\,ds=\max(0,1-1/u).
\]
When $u>1$ close on the left at real part $-T$ and heights $\pm T$.
The poles at $0,-1$ have residues $1,-1/u$. For $u\le1$ close on
the right at real part $T$, enclosing no pole. In either case the
three added integrals are $O_u(T^{-1})$ as $T\to\infty$, by bounding
$|u^s|$ by $u^2$ and the denominator below by a constant times $T^2$.
Termwise integration of the absolutely convergent logarithmic
derivative on the line of real part two now gives, for $Y\ge2$,
\begin{align}
 S_K(Y)&:=\sum_{\substack{\mathfrak p,\ j\ge1\\(\Norm\mathfrak p)^j\le Y}}
   (\log\Norm\mathfrak p)\left(1-\frac{(\Norm\mathfrak p)^j}{Y}\right)
 \notag\\
 &=\frac1{2\pi i}\int_{2-i\infty}^{2+i\infty}
     -\frac{\zeta_K'}{\zeta_K}(s)\frac{Y^s}{s(s+1)}\,ds .
 \label{an:smooth}
\end{align}

Put $\delta=\min(1/4,1/\log(2Y))$. Move the line to
$\Re s=1/2+\delta$ at heights $\pm T$. By \eqref{an:strip}
the two horizontal integrals are
$O(Y^2\delta^{-2} A(T)/T^2)$, which tends to zero for fixed $K,Y$.
Only the simple pole of $\zeta_K$ at $1$ is crossed, giving residue
$Y/2$ of the integrand. The integral on the new line is bounded by
\[
 C Y^{1/2+\delta}\delta^{-2}
 \int_{\RR}\frac{A(t)}{1+t^2}\,dt
 \ll \sqrt Y\log^2(2Y)(\log\Delta+n),
\]
since $Y^\delta\le e$ and $\log(2+|t|)/(1+t^2)$ is integrable.
The constants here are absolute. At $Y=2X$ each power counted in
$\Psi_K(X)$ has weight at least one half in \eqref{an:smooth}.
Thus $\Psi_K(X)\le2S_K(2X)$, proving Lemma~\ref{lem:vary}.\qed

\section{Prime divisors of the reduction index}\label{sec:tail}

The progression estimate must have a constant independent of the
modulus. We include both embeddings of $F$, so the count also
covers $E^\sigma,P^\sigma$. Put $K=F(i)$, $A=\Z[i]$ and
$N\alpha=\alpha\bar\alpha$ for $\alpha\in A$.
The constants in this section may depend on the fixed curve and point.
Outside $\Sigma_0$ $-\delta^2$
is a unit since $\delta\delta^\sigma=7$, so the reduction
arguments of Section~\ref{sec:local} apply. The exponents in
$U$ at primes of $\Sigma_0$ are bounded absolutely.

\subsection{Degrees in the two characteristics}
Use $C_b:y^2=x^3+bx$ with $b\ne0$ over an algebraically closed
field of characteristic zero or over $\overline{\F}_p$, $p>3$.
In the latter case take a finite residue field containing $b$ and
the coordinates of all points in a given group identity. Lift
$b$ to a unit in the corresponding unramified extension and lift
the points as in Section~\ref{sec:local}. Reduction of the identity
in characteristic zero proves it over the residue field.
We use $[i](x,y)=(-x,iy)$ with a chosen root $i^2=-1$ in the field.
It preserves the chord and tangent rule, and $[i]^2=[-1]$.
Thus $[a+ci]=[a]+[c][i]$ gives an action of $A$.

\begin{lem}\label{tail:degree}
For $0\ne\alpha\in A$, the abscissa of $[\alpha]$ is a rational
function of $x$ of degree $N\alpha$. If $e_\alpha$ is the order of
the first nonzero term of $z([\alpha]T)$ in $z(T)$ at $O$,
then every geometric fibre has $N\alpha/e_\alpha$ points.
The linear coefficient is the image of $\alpha$ in the ground field.
\end{lem}

\begin{proof}
We include inseparable maps in the calculation.
At an affine point $(r,s)$ take parameter $x-r$ for $s\ne0$ and
$y$ for $s=0$. In the latter case $x-r$ has order two since the
root is simple. At $O$ take $z=-x/y$, so $x=z^{-2}+O(z^2)$.
The series in each chart follow by solving for the other coordinate
one coefficient at a time with nonzero linear coefficient.
The expansions embed the function field in the Laurent series field.
Indeed $x$ is nonconstant there and $x^3+bx$ is nonsquare in the
rational function field by its simple zeros.

Translation by $(r,s)$ is rational and specializes everywhere to the
group operation. At the translating point with $s\ne0$ the slope
can be written $(x^2+rx+r^2+b)/(y+s)$. At the opposite point the
slope has a pole, also for $s=0$ by the two orders just given.
Its image has a pole in the abscissa and hence parameter $z$ of
positive order. At $O$ the expansion in Section~\ref{sec:local}
gives image $(r,s)$. Translation and its inverse therefore induce
substitutions of order one in the local parameters, as the orders
multiply under composition. Addition near any pair can be computed
by separately translating the arguments to two finite points with
distinct abscissae, applying the usual formula and undoing the sum
of the translations. Such choices exist since the field is
algebraically closed and there are infinitely many points. As in
Section~\ref{cur:law}, one can cancel a common parameter power in
each local quotient. Indeed the other coordinate difference equals
the parameter times a quotient with unit denominator, by collecting
its terms in the curve equation. A polynomial vanishing at the
point is a sum of the two coordinate differences times polynomials,
by subtracting its value one coordinate at a time. This removes
one parameter factor with unit denominator. Iteration removes its
entire order of vanishing.
Consequently the rational formulas for the group operations give
their stated values everywhere, including on composition.
The formal sum at $(O,O)$ has the expansion \eqref{eq:formal},
whose derivation works in either characteristic, and $[i]$ scales
$z$ by $i$. This proves the assertion on the linear coefficient.

For a homomorphism $f=[\alpha]$, commutation with negation gives
$x\circ f=R_f(x)$ by expansion in the basis $1,y$ over the rational
function field in $x$. Use $[1:0]$ for the zero map. A constant
abscissa forces a constant map since the ordinate then has only
constant possibilities in the function field, and the value at
$O$ forces the zero map. Represent $R_f$ by relatively prime
homogeneous polynomials $[r:s]$ of equal degree $d(f)$, zero degree
for the zero map. Use $[t:u]$ for $R_g$. The binary form
\[
 (ru-ts)^2 X^2-2(ru+ts)(rt+bsu)XY+(rt-bsu)^2Y^2
\]
has roots $R_{f+g}$ and $R_{f-g}$ by the algebraic identity in
Lemma~\ref{lem:cyclic}, valid in both characteristics. Roots are
counted with multiplicity. For a zero map the two roots coincide.
Two nonzero maps with identical abscissae agree up to sign, so the
roots are infinity and the abscissa of the double, by the tangent
formula. The three coefficients have no common projective zero. Indeed the two
abscissae would coincide, and at infinity the last coefficient is
nonzero. At a common finite value $x_0$, the last coefficient
forces $x_0^2=b$ and the normalized middle one becomes $-8bx_0$.
The product of the two linear forms obtained from the relatively
prime representations of the roots likewise has no common zero of
its coefficients. The two triples are proportional over the
fraction field and hence differ by a nonzero constant, by cancelling
common factors in the polynomial ring (homogeneous binary forms
split into linear factors). Comparing degrees gives
\[
 d(f+g)+d(f-g)=2d(f)+2d(g).
\]
Write $D(a,c)=d([a+ci])$. Both coordinate second differences are
two since $D(1,0)=D(0,1)=1$. Thus $D(a,c)-a^2-c^2$ is affine
in each variable separately and vanishes on both axes. It is a
constant times $ac$, with constant zero since
$D(1,1)=D(1,-1)$ by multiplication by $i$.

In particular $[\alpha]$ is nonconstant for $\alpha\ne0$.
Solving the abscissa equation on the projective line and changing
sign if necessary gives a preimage of each point. Each fibre is
a translate of the kernel, and translation at source and target
gives the same local order $e_\alpha$ everywhere. The poles of
$R_f$ on the projective line have total order $d(f)$ by its
homogeneous denominator. On the curve the total is doubled, since
above each value there are two simple points or one of order two,
including infinity. Each kernel point contributes $2e_\alpha$
and there are no other poles. This proves the fibre count.
\end{proof}

\subsection{The endomorphism giving the residue group}
Let $p\equiv1\pmod8$ be outside $\Sigma_0$.
Take an embedding $K\hookrightarrow\Q_p$ and let
$G$ be the resulting group of $E$ over $\F_p$. Use a tilde for
reduction. Of the two conjugate Gaussian factors of $p$ one,
say $\pi$, has image zero in $\F_p$. Indeed their product vanishes
and they are coprime by Section~\ref{sec:twists}.
Lemma~\ref{tail:degree} gives $e_\pi>1$ dividing $p$, so
$e_\pi=p$ and the geometric kernel is trivial. The abscissa
function $R$ of $[\pi]$ is a polynomial, since its only pole
is at infinity. Outside the finitely many branch points of the
abscissa and their preimages, $x$ minus its value is a parameter
at source and target. The local order $p$ therefore forces $R'$
to vanish at infinitely many values. Since $\deg R=p$,
$R=c x^p+d$ with $c\ne0$.

Write the ordinate as $y S(x)$ by oddness. In
\[
 R^3-\widetilde\delta^{\,2}R
      =(x^3-\widetilde\delta^{\,2}x)S(x)^2
\]
the three distinct roots on the left have odd multiplicity $p$.
They must be $0,\pm\widetilde\delta$ by parity of orders. Since
these values lie in $\F_p$, the affine map $t\mapsto ct+d$
permutes them. Summing gives $3d=0$, and then $c=\pm1$.
The ordinate is $\pm y^p$ for $c=1$, and $\pm i y^p$ for $c=-1$.
Thus Frobenius $(x,y)\mapsto(x^p,y^p)$ is $[\varpi]$ for an
associate $\varpi$ of $\pi$. Its linear term is zero. The fixed
points are precisely $G$, and $[\varpi-1]$ has nonzero linear
term. Consequently
\begin{equation}\label{tail:order}
 G=\ker[\varpi-1],\qquad
 |G|=N(\varpi-1)=p+1-2a,\qquad p=a^2+b_1^2,\quad \varpi=a+i b_1 .
\end{equation}
The four points killed by two are rational, so $4\mid\#G$ and
$a$ is odd. If $p\equiv3\pmod7$ as well, switching the embedding
of $F$ reverses the trace. Indeed substituting $x=\widetilde\delta t$
in the count by quadratic characters gives the factor
$\chi_p(\widetilde\delta)$ multiplying the character sum for
$t^3-t$, and $\chi_p(7)=-1$ by reciprocity. Hence
\begin{equation}\label{tail:both}
 \{d_p^+,d_p^-\}=\{(a-1)^2+b_1^2,(a+1)^2+b_1^2\}.
\end{equation}
For all sufficiently large $p$, the order in \eqref{tail:order}
is less than $2p$, so it cannot be divisible by $p$.

Let $\ell$ be an odd prime different from $p$. On geometric points
$E[\ell]=\ker[\ell]$ is free of rank one over $A/\ell A$.
Indeed its cardinality is $\ell^2$ by Lemma~\ref{tail:degree}.
For inert $\ell$ the ring is a field of that size. For split
$\ell=\lambda\bar\lambda$ it is the product of two copies of
$\F_\ell$, and the two kernels $E[\lambda],E[\bar\lambda]$
have $\ell$ points each with trivial intersection by coprimality,
giving the two summands. The same proof applies in characteristic
zero.

Suppose $\ell\mid [G:\langle\widetilde P\rangle]$.
Then $G/(\ell G+\langle\widetilde P\rangle)$ is nonzero,
as follows by diagonalizing the finite abelian quotient as in
Lemma~\ref{lem:cyclic}. Counting the kernel and image of $[\ell]$
on $G$ gives $|G/\ell G|=|G[\ell]|$. There are two possibilities.
\begin{enumerate}
\item In dimension two, all of $E[\ell]$ is rational over $\F_p$,
so $\varpi\equiv1\pmod{\ell A}$ by freeness. In particular
$p\equiv1\pmod\ell$.
\item In dimension one, $\widetilde P\in\ell G$. The kernel
of $\varpi-1$ on $A/\ell A$ has size $\ell$, so $\ell$ splits
and, after naming the two factors, $\lambda\mid\varpi-1$ and
$\bar\lambda\nmid\varpi-1$.
Then $E[\lambda]$ is rational over $\F_p$, and if
$\widetilde P=[\ell]R$ with $R\in G$, the entire fibre
$[\lambda]^{-1}\widetilde P=[\bar\lambda]R+E[\lambda]$
is rational there.
\end{enumerate}

\subsection{Fields of the two fibres}
In characteristic zero form the fields generated by coordinates
\[
 T_\ell=K(E[\ell]),\qquad
 T'_\lambda=K(E[\lambda],[\lambda]^{-1}P)
       \quad(\ell=\lambda\bar\lambda\text{ split}).
\]
They are finite by the abscissa equations and normal over $K$,
since every embedding over $K$ permutes the generating sets.
In characteristic zero each embedding of an intermediate
field extends in as many ways as the remaining degree by taking
successive roots of separable minimal polynomials. Thus in a normal
extension all embeddings over the base are automorphisms. An
element fixed by all of them belongs to the base, since each
conjugate over the base is reached by such an embedding.

First consider a local embedding of $K$ at a prime $t\notin\Sigma_0$.
The component is unramified by adjoining the square roots of $2$ and $-1$
as in Section~\ref{sec:fields}. For a Gaussian integer $\alpha$
which is a unit there and a point $D$ over the component, the
fibres of $[\alpha]$ above $D$ and above its reduction both have
$N\alpha$ geometric points. Choose a finite residue extension containing the latter
fibre and lift to an unramified extension as in
Section~\ref{sec:fields}. Lift each residue point to the curve
using Section~\ref{sec:local}. The difference between the target
and the image of the lift is in the reduction kernel. On that
kernel the series for $[\alpha]$ has integral coefficients by
\eqref{eq:formal} and unit linear coefficient $\alpha$.
For any parameter of positive order one can solve for its preimage
in this kernel, correcting one digit at a time since the derivative
is a unit. The parameter determines the point by the equation
for $w$ of Section~\ref{sec:local}. Adding the correction gives
a lift in the desired fibre. Distinct reductions give distinct
lifts, so the count accounts for the entire geometric fibre.
For every embedding into a local algebraic closure, the field
generated by these coordinates over the base component lies in
the unramified extension just constructed. Its value group is $\Z$.

It follows that both fields are unramified outside
$\Sigma_0\cup\{\ell\}$. Also $T'_\lambda$ has an unramified
component at $\ell\notin\Sigma_0$ belonging to the factor
$\bar\lambda$, since $\lambda$ is a unit there. Both choices
of factor occur by the two simple roots of $X^2+1$ in
$\F_\ell$, which lift and admit extensions to $K$ locally.
Return to $p$ with $\ell\ne p$ and $\ell\mid[G:\langle\widetilde P\rangle]$.
Use $T_\ell$ in case 1 and $T'_\lambda$ in case 2.
The corresponding field has all generating
points in $\Q_p$ above the chosen embedding of $K$. Indeed the
residue fibre already consists of $\F_p$-points, and in the second
case the differences of its points supply the entire kernel.
Writing $T$ for this field, all $[T:K]$ extensions of the embedding
thus land in $\Q_p$. They give distinct $\Q_p$ components by the
factorization of a primitive polynomial. These give distinct prime ideals of
norm $p$ by \eqref{sha:localbasis} and reduction in each component.

\begin{lem}\label{tail:fields}
For all sufficiently large $\ell$ the relative degrees over $K$ are
\[
 [T_\ell:K]=|(A/\ell A)^\times|,\qquad
 [T'_\lambda:K]=\ell(\ell-1)\quad(\ell\text{ split}).
\]
In either case the absolute degree $n$ and absolute discriminant
$\Delta$ satisfy $n\asymp\ell^2$ and
$\log\Delta\ll n\log(2\ell)$.
\end{lem}
\begin{proof}
The action over $K$ on $E[\ell]$ commutes with $A$ and is faithful
for $T_\ell$, giving the upper bound by freeness. For the lower
bound, in the split case take a place above $\lambda$ and set
$\alpha=\lambda$. In the inert case take any place above $\ell$
and set $\alpha=\ell$. Put $M=N\alpha$. Here $v(\alpha)=1$
with $v(\ell)=1$. In the split case this uses that $\bar\lambda$
is a unit. After reduction the geometric kernel of $[\alpha]$
is trivial. Indeed the local order exceeds one and divides $M$.
For $M=\ell$ this proves the claim. For $M=\ell^2$ the only
remaining possibility would be a cyclic kernel of size $\ell$,
on which $[i]$ would give a square root of $-1$ in $\F_\ell$,
contrary to inertness.

Every nonzero kernel point in characteristic zero thus reduces
to $O$. By Lemma~\ref{tail:degree} the series
$z([\alpha]T)/z(T)$ in $z=z(T)$ has constant coefficient $\alpha$
and first coefficient which is a unit at degree $M-1$. Indeed the
formal series commutes with reduction by the integral expansions for
addition, inversion and $[i]$, in which all denominators at $O$ are
units.
The remaining coefficients of degrees below $M-1$ have order at
least one because the base component is unramified. For a nonzero
kernel point, $v(z)>0$, so cancellation forces
$v(z)=1/(M-1)$ by comparing the constant term and the term
of degree $M-1$. Hence $1,z,\ldots,z^{M-2}$ are linearly
independent over any unramified local base, since nonzero terms
of a relation would have distinct fractional parts of their orders.
This also gives independence over any number field embedded in
such a base.

For inert $\ell$ this proves a lower bound $\ell^2-1$.
For split $\ell$ the field of $E[\bar\lambda]$ is unramified
at our chosen place by the lifting argument. Adjoining
$E[\lambda]$ to it therefore gives degree at least $\ell-1$.
At the conjugate factor the same argument gives
$[K(E[\bar\lambda]):K]\ge\ell-1$. The product
$(\ell-1)^2$ is the upper bound already obtained. In particular
the action on either kernel of size $\ell$ is the full scalar group.

Choose one point of $[\lambda]^{-1}P$ as origin and identify
$E[\lambda]$ additively with $\F_\ell$. The group for $T'_\lambda$
acts faithfully on the fibre by affine maps of this line with
full scalar part, since embeddings of the kernel field extend.
The subgroup of translations has order one or $\ell$. In the
first case the group has order $\ell-1$. In the affine coordinate
average all $\ell-1$ images of a point under this group, dividing
by $\ell-1$ in $\F_\ell$. Each affine action sends the average to
the average of the permuted list, hence fixes it. This gives a
point $R\in E(K)$ satisfying $[\lambda]R=P$.
For $\lambda=a+ci$, addition of
$[\ell]R=[\bar\lambda]P$ and its complex conjugate gives
\[
 [\ell](R+\overline R)=[2a]P,\qquad R+\overline R\in E(F).
\]
Multiplying by $m_E$ and applying Lemma~\ref{lem:cyclic} shows
$\ell\mid 2a m_E$, since $[m_E](R+\overline R)=[j]P$ for some
integer $j$ and hence $\ell j=2a m_E$. This is impossible for
large $\ell$ since $0<|2a m_E|\le2m_E\sqrt\ell$. Thus the translations
have order $\ell$, giving the second degree formula.
Finally \eqref{sha:discbound} and the ramification support
give
\[
 \log\Delta\le n\sum_{t\in\Sigma_0\cup\{\ell\}}(\log t+\log n)
 \ll n\log(2\ell).
\]
\end{proof}

\subsection{Bounds from prime ideals}
For $p\equiv1\pmod8$ outside $\Sigma_0$ let $\mathcal E_\ell(p)$
be the event that $\ell$ divides the reduction index of $P$ for
at least one embedding. Fix $0<u<v$ and a modulus and residue
$U,r$ of Section~\ref{sec:slope}. For every fixed sufficiently
large $\ell$ we have
\begin{equation}\label{tail:fixed}
 \limsup_{X\to\infty}
 \frac{\varphi(U)\log X}{(v-u)X}
 \#\{p\in[uX,vX]:p\equiv r\bmod U,\ \mathcal E_\ell(p)\}
 \ll \ell^{-2}.
\end{equation}
Indeed remove from $U$ the full powers at $\Sigma_0$, obtaining
$U'$. In particular this removes $2$, which ramifies in $\Q(i)$
since $2=-i(1+i)^2$. Then $\varphi(U)/\varphi(U')$ is bounded independently of
the data. If $\ell\mid U$ the full torsion case is impossible
since $r\not\equiv1\pmod\ell$. Otherwise $T_\ell$ is unramified
at all primes of $U'$. For $T'_\lambda$ there is an unramified
component above each prime of $U'$, including $\ell$ if present.
Apply Lemma~\ref{lem:fixed} with modulus $U'$ to the relevant
fields, all containing $i$. Each counted prime supplies
$\gg\ell^2$ distinct prime ideals in one of these fields, by
Lemma~\ref{tail:fields} and the lifting argument. There are at
most two choices of split factor, and allowing all embeddings of
$K$ costs at most a fixed factor. This proves \eqref{tail:fixed}
with an implied constant independent of $u,v,U,r,\ell$.

For varying $\ell\le\sqrt X$ above the same fixed threshold,
discard congruences other than $p\equiv1\pmod8$.
Lemma~\ref{lem:vary} gives
\begin{equation}\label{tail:vary}
 \#\{\sqrt X<p\le X:\ p\equiv1\bmod8,\ \mathcal E_\ell(p)\}
 \ll \frac X{\ell^2\log X}+
       \frac{\sqrt X\log^2(2X)\log(2\ell)}{\log X}.
\end{equation}
Indeed each prime in the event contributes $\gg\ell^2\log X$
to the weighted prime ideal count of at least one of the fields.
In that field the bound is
$O(X+\sqrt X\log^2(2X)(\log\Delta+n))$ and Lemma~\ref{tail:fields}
applies.

\subsection{An elementary upper sieve}
For use both here and in Section~\ref{sec:sieve} we give the weights
and their errors. Write $t$ for a rational prime and
$\chi(t)=(-1)^{(t-1)/2}$ for odd $t$, extended by zero at $2$.
We use
\begin{equation}\label{tail:products}
 \prod_{t\le y}(1-1/t)\asymp (\log y)^{-1},\qquad
 \sum_{t\le y}\frac{\chi(t)}t=O(1)
 \quad(y\ge3).
\end{equation}
Indeed Lemma~\ref{lem:ap} at modulus one gives
$\pi(y)\ll y/\log y$, so summation on dyadic intervals gives
$\sum_{t\le y}(\log t)/t\ll\log y$. With $s=1+1/\log y$ it
follows that $\sum_{t\le y}(1/t-t^{-s})=O(1)$ by
$1-e^{-x}\le x$ for $x\ge0$. Also
$\sum_{t>y}t^{-s}\ll\int_y^\infty x^{-s}\,dx/\log x=O(1)$.
Indeed write $t^{-s}=\int_t^\infty s x^{-s-1}\,dx$, bound the number
of terms at $x$ by $\pi(x)$ and put $u=\log x/\log y$. The resulting
bound is an absolute multiple of $\int_1^\infty e^{-u}\,du/u$.
Take logarithms of the absolutely convergent Euler products for
$\sum_{n\ge1}n^{-s}$ and $\sum_{j\ge0}(-1)^j(2j+1)^{-s}$,
obtained by expanding at the primes. Terms of degree at least two
in the logarithms sum to $O(1)$ uniformly. The first series is
between $1/(s-1)$ and $1+1/(s-1)$ by integration, the second
between $1-3^{-s}$ and $1$ by alternation. This proves
$\sum_{t\le y}1/t=\log\log y+O(1)$ and the second bound of
\eqref{tail:products}, hence also its first bound. In particular
\begin{equation}\label{tail:split}
 \sum_{t\le y,\ t\equiv1\bmod4}1/t
       =\tfrac12\log\log y+O(1).
\end{equation}

\begin{lem}\label{tail:square}
There is an absolute $L\ge1$ with the following property. Take
$Z\ge2$ and any set of primes $t\le Z^{1/L}$. For each prime specify
a failure condition on a finite set of objects. Suppose the count
failing simultaneously at all divisors $t$ of a squarefree product
$j\le Z^2$ of these primes, including $j=1$, is
$Vg(j)+R(j)$ with $V\ge0$, $g$ multiplicative, $g(1)=1$,
$0<g(t)\le32/t$ and $1-g(t)\ge1/t$. The number with no failure is
at most
\[
 2V\prod_t(1-g(t))+
 Z^4\max_{j\le Z^2}|R(j)| ,
\]
where the maximum uses these same squarefree products.
\end{lem}

\begin{proof}
Use only such products as indices, with the empty product allowed.
Extend $h(t)=g(t)/(1-g(t))$ multiplicatively and put
$H=\sum_{j\le Z}h(j)$, $\mu(j)=(-1)^{\#\{t:t\mid j\}}$.
Define
\[
 w_d g(d)=\frac{\mu(d)}{H}\sum_{j\le Z,\ d\mid j}h(j).
\]
Then $w_1=1$, $w_d=0$ for $d>Z$ and
$|w_d|\le h(d)/g(d)\le d$, by removing $d$ in the sum.
For each object let $b$ be the product of its failure primes.
Its survival indicator is at most $(\sum_{d\mid b}w_d)^2$.
Summing this square, the coefficient of $V$ is
\[
 \sum_{d,e}w_dw_e g(\lcm(d,e))
 =\sum_{j\le Z}\frac1{h(j)}
     \left(\sum_{j\mid d}w_d g(d)\right)^2
 =\frac1H .
\]
The first equality expands $1/g(t)=1+1/h(t)$ at the common primes.
In the second, $\sum_{j\mid d\mid k}\mu(d)$ vanishes for $j\ne k$
and equals $\mu(j)$ for $j=k$ when $j\mid k$.
The error has at most $Z^2$ pairs with $|w_dw_e|\le Z^2$.
To bound $1/H$, give all squarefree products, now unrestricted
in size, probabilities proportional to $h$. Each prime occurs
with probability $g(t)$. The mean logarithm of the product is
$\sum_t g(t)\log t\ll (\log Z)/L$ by the preceding estimate
(and zero for $Z^{1/L}<2$). Choose $L$ so that this is at most
$\frac12\log Z$. At least half the weight is then on products
at most $Z$, whence $H\ge\tfrac12\prod_t(1-g(t))^{-1}$.
\end{proof}

\subsection{The large prime factors}
\begin{lem}\label{tail:index}
For $B$ above a fixed threshold, $0<u<v$ and
$U,r$ as in \eqref{tail:fixed},
\[
 \limsup_{X\to\infty}
 \frac{\varphi(U)\log X}{(v-u)X}
 \#\{p\in[uX,vX]:p\equiv r\bmod U,\
     \mathcal E_\ell(p)\text{ for some prime }\ell>B\}
 \ll B^{-1}
\]
with a constant independent of $B,u,v,U,r$.
\end{lem}

\begin{proof}
First ignore the progression and count $p\le X$ with
$p\equiv1\pmod8$ for which $\mathcal E_\ell(p)$ holds for some
$\ell>Y'$, with $Y'\ge B$ fixed. Discard $p\le\sqrt X$ at a
total cost $O(\sqrt X)$. The characteristic prime itself cannot
divide the index by \eqref{tail:order}. Set
\[
 R_1=\sqrt X/(\log X)^6,\qquad R_2=\sqrt X(\log X)^6 .
\]
For $Y'<\ell\le R_1$ summing \eqref{tail:vary} costs
\[
 O\left(\frac{X}{Y'\log X}+R_1\sqrt X\log^2(2X)\right)
 = O\left(\frac{X}{Y'\log X}+\frac{X}{\log^4 X}\right)
\]
since $\sum_{j>Y'}j^{-2}\ll 1/Y'$ and
$\log(2\ell)/\log X$ is bounded. For $\ell>R_1$ in the full
torsion case, $\varpi=1+\ell\alpha$ for some $\alpha\in A$ with
$0<N\alpha\le4X/\ell^2$. Counting lattice points in the enclosing
square (none if the bound is below one) gives $O(X/\ell^2)$
possibilities. Each gives at most one $p=N\varpi$. Summing costs
$O(X/R_1)=o(X/\log X)$.

For the other case, choose one factor $\lambda$ for each of the
two possible prime ideals over split $\ell$.
When $R_1<\ell\le R_2$, write $\varpi=1+\lambda\alpha$.
Then $\alpha$ lies in the disk of center $-1/\lambda$ and
radius $T=\sqrt{X/\ell}$, with $\log T\asymp\log X$ uniformly.
Use Lemma~\ref{tail:square} with $Z=T^{1/20}$ and the primes
$t\equiv1\pmod4$ up to $Z^{1/L}$, all below $\ell$ and $\sqrt X$
for large $X$. The failure $t\mid N(1+\lambda\alpha)$ occupies
$2t-1$ classes in $A/tA$, since the affine map is invertible and
the norm on $\F_t\times\F_t$ is multiplication.
Thus $g(t)=(2t-1)/t^2$. For a product $j$ the count in the
lemma is
\[
 \pi T^2 g(j)+
 O\left(\prod_{t\mid j}(2t-1)\,(T/j+1)\right).
\]
Indeed each residue lattice of step $j$ has this individual
boundary error $O(T/j+1)$ by enclosing its boundary cells in
an annulus of thickness $O(j)$, or in a disk of radius $O(j)$
when $T<j$. The classes combine by the Chinese remainder theorem.
The product of the class counts is at most $j^2$, so the total
sieve error is $O(Z^6 T+Z^8)$. By \eqref{tail:split},
$\prod_t(1-g(t))=\prod_t(1-1/t)^2\ll1/\log T$. Hence the number
of possibilities giving a prime $p>\sqrt X$ is
$O(T^2/\log T)$. In the range in question
$\sum_\ell1/\ell\ll(\log\log X)/\log X$, by the bound for
$\pi(y)$ on $O(\log\log X)$ dyadic intervals. Summing gives
$o(X/\log X)$.

Finally suppose $\ell>R_2$ in this second case. The Gaussian
integer $\alpha=(\varpi-1)/\lambda$ satisfies
$0<N\alpha\le4X/R_2$, and from $\widetilde P=[\ell]R$ in $G$,
\[
 [\alpha]\widetilde P=[\bar\lambda][\varpi-1]R=O .
\]
We bound the number of primes for a given $\alpha=a+ci$ by a
denominator estimate over $K$. In characteristic zero
$[\alpha]P\ne O$, since composing with $[\bar\alpha]$ gives
$[N\alpha]P$. For $j=a,c$ nonzero, write the abscissa of $[j]P$
as $r_j/s_j$ in the primitive coordinates over $\Z[\sqrt2]$ of
Lemma~\ref{lem:cyclic}. By balancing with units there, both
embeddings of the numerator and denominator are bounded by
$\exp(C(1+j^2))$. The ordinate times $s_j^2$ is integral since
its square is integral, and the curve equation gives the same
bound with a larger $C$. If both $a,c$ are nonzero, the abscissae
of $[a]P$ and $[i][c]P$ are different. Equality would imply
$[a\pm ci]P=O$ for one sign, again impossible after composing
with the conjugate. Thus the slope formula computes the required
abscissa with nonzero denominators. With a zero coefficient, use
only the remaining point.

A bounded number of additions, products and divisions of these
fractions gives an abscissa with integral numerator and nonzero
integral denominator in $K$, all conjugates of each bounded by
$\exp(C'(1+N\alpha))$. This follows inductively by cross
multiplication, interchanging numerator and denominator at a
nonzero inverse. Multiplying by the other conjugates of the
denominator gives a nonzero rational integer denominator of the
same type of bound, since $K$ is biquadratic. Reduction to $O$
requires a pole of the abscissa and therefore divisibility of
this denominator by $p$. There are $O(1+N\alpha)$ such primes
by taking logarithms. Summing over the square containing all these
$\alpha$ costs $O((X/R_2)^2)=o(X/\log X)$.

Thus the unrestricted count, multiplied by $\log X/X$, has
upper limit $O(1/Y')$. Return to the fixed progression. For
$B<\ell\le Y'$ use \eqref{tail:fixed} and sum the finite list.
For $\ell>Y'$ use the unrestricted estimate up to $vX$. The upper
limit in the statement is at most
\[
 \frac{C}{B}+\frac{C'v\varphi(U)}{(v-u)Y'}.
\]
Let $Y'\to\infty$ with $U,u,v$ fixed. This gives the claimed
uniform constant.
\end{proof}

\section{Imposing the group conditions on the six primes}\label{sec:sieve}

Keep $c,e,W,w,U,r,s$ as in Section~\ref{sec:slope}, with $w>1000$.
Fix a five-element subset $S$. The upper bounds for this subset
have constants independent of all prescribed data. Error
terms with subscript $\mathrm{data}$ may depend on these data and
on fixed cutoffs. They will tend to zero after normalization as
$X\to\infty$ for each choice of the data.

Write $\Omega$ for the open rectangle of \eqref{eq:box} at scale one,
ignoring congruences. Its area $V$ and the normalization are
\begin{equation}\label{sieve:unit}
 V=\frac{\epsilon}{4R_0U},\qquad
 \mathcal B_X=\frac{VX^2}{U^2}
          \left(\frac{U}{\varphi(U)\log X}\right)^6 .
\end{equation}
All six forms have integer coefficients since $D_0\mid U$, and
their values on the closed scaled rectangle lie in $[0.24X,0.5X]$
since $B_i\le R_0$ and $2\epsilon=1/1000$. The absolute determinant
of any two rows is $|b_i-b_j|U/D_0$, a positive integer supported
on the primes of $U$. At each prime $t$ the local proportion of
pairs satisfying the prescribed residue conditions there and making
all six values units is
\begin{equation}\label{sieve:sigma}
 \sigma_t=
 \begin{cases}
 t^{-2v_t(U)},& t\mid U,\\
 (1-1/t)(1-5/t),&t\nmid U .
 \end{cases}
\end{equation}
At $t\mid U$ use the unit assumptions on $r$ and $r-B_*Us$.
Elsewhere the six vanishing lines in $\F_t^2$ have only the origin
in common pairwise, leaving $t^2-1-6(t-1)$ pairs.
In particular for fixed $\eta>0$ and $z=X^\eta>w$,
\begin{align}
 \prod_{t\le z}\sigma_t
  &\ll_\eta U^{-2}
          \left(\frac{U}{\varphi(U)\log X}\right)^6,
       \label{sieve:prod}\\
 \prod_{t\le z,\ t\nmid U}(1-5/t)
  &\ll_\eta \left(\frac{U}{\varphi(U)\log X}\right)^5 .
       \label{sieve:sliceprod}
\end{align}
Indeed $1-5/t\le(1-1/t)^5$ for these primes, and
\eqref{tail:products} gives the assertions on removing the primes
of $U$ with $\prod_{t\mid U}(1-1/t)=\varphi(U)/U$.

\subsection{Transfer of the index estimate}
Fix $j\in S$ and a prime $p=L_j$. The coordinates $(p,q)$
determine $(x,q)$ by an integral linear change of determinant one.
For this value to occur one needs $p\equiv r\pmod U$, and then
$q\equiv s\pmod U$ gives the remaining congruence. Enlarge the
section of the rectangle to the whole permitted $q$ interval of
length $4VX$. For $t\nmid U$, $t<p$, the other five forms
$p+(B_j-B_i)Uq$ rule out five distinct residues of $q$ modulo $t$.
The coefficients are nonzero and distinct modulo $t$ by the
determinants, and $p$ is a unit there.

Apply Lemma~\ref{tail:square} with $Z=X^{1/12}$ to these failures
at primes $t\nmid U$, $t\le Z^{1/L}$. All desired prime values
are above this sieve range. For a squarefree product $d\le Z^2$
of the sieving primes, failure at all its factors selects
$5^{\#\{t:t\mid d\}}\le d$ residues modulo $d$. Each combines
with the fixed residue modulo $U$ to give one interval count
$4VX/(Ud)+O(1)$. Thus $g(t)=5/t$, the volume in the lemma is
$4VX/U$, and $R(d)=O(d)$. By \eqref{sieve:sliceprod} the
number of pairs at this $p$ is
\[
 \ll \frac{VX}{U}
      \left(\frac{U}{\varphi(U)\log X}\right)^5+O(X^{1/2}).
\]
Sum over $p$ with $I_p^-$ divisible by a prime above $Y$.
Lemma~\ref{tail:index} with $u=0.24$, $v=0.5$ bounds the number
of such $p$ in the progression, and the accumulated error
$O(X^{3/2})$ is $o(\mathcal B_X)$ for fixed data. Summing over
the five choices of $j$ and using \eqref{sieve:unit} gives, for
$Y$ sufficiently large,
\begin{equation}\label{sieve:index}
 \limsup_{X\to\infty}
 \frac{\#\{\text{triples with this }S:
   \text{ some }I_p^-\text{ has a prime factor }>Y\}}
      {\mathcal B_X}\ll 1/Y .
\end{equation}

\subsection{Two representations by sums of squares}
For conditions on the orders at two different indices in $S$,
take their rows as a matrix $T$. For a condition at only one index
adjoin any other index of $S$. Put $d=|\det T|$.
Replace the two prime values by
\[
 n_1=u_1^2+v_1^2,\qquad n_2=u_2^2+v_2^2,\qquad
 \binom{x}{q}=T^{-1}\binom{n_1}{n_2}.
\]
By \eqref{tail:both}, each triple has
at least one such representation giving at the two indices the
respective pairs of orders
\begin{equation}\label{sieve:orders}
 D_{j,\pm}=n_j+1\pm2u_j=(u_j\pm1)^2+v_j^2\qquad(j=1,2).
\end{equation}
We count all integer representations with the required divisibilities,
allowing both signs and all parities. This bounds the number of triples
from above since a representation recovers the pair $(x,q)$ uniquely.

The real region $\mathcal R_X$ in four coordinates is specified
by $(n_1,n_2)\in T(X\Omega)$. In each plane the polar area element
is $\frac12\,dn_j\,d\theta_j$. Therefore
\begin{equation}\label{sieve:vol}
 \operatorname{vol}(\mathcal R_X)=\pi^2 d V X^2 .
\end{equation}
For a prime $t$ first impose the following local conditions.
The recovered pair lies in $\Z_t^2$, has the prescribed residue
there at primes of $U$, and all six forms are units. Their
proportion among four-tuples is
\begin{equation}\label{sieve:mu}
 \mu_t=t^{-v_t(d)}\kappa_t^2\sigma_t,\qquad
 \kappa_t=
 \begin{cases}
 1-\chi(t)/t,&t\text{ odd},\\
 2,&t=2 .
 \end{cases}
\end{equation}

To check this take precision $t^k$ with
$k\ge v_t(d)+\max(1,v_t(U))$, and $k\ge3$ at two. The inverse
matrix has denominator dividing $d$, so the conditions can be read
at this precision. The allowed pairs of norm residues occupy
proportion $t^{-v_t(d)}\sigma_t$. Indeed the map $T$ on pairs
modulo $t^k$ has kernel of size $t^{v_t(d)}$, by reducing the
integer matrix to diagonal form by invertible row and column
operations as in Lemma~\ref{lem:cyclic}. Every fibre over the
image is constant modulo $t^{k-v_t(d)}$ in the original
coordinates by the adjugate formula. Thus the set counted by
$\sigma_t$ is a union of whole fibres. This argument also shows
that satisfying these conditions at all primes dividing $U$
already gives integrality of the recovered pair, since $d$ has
no other prime factors.

For each permitted norm $n\bmod t^k$, the number of representing
pairs of residues is $\kappa_t t^k$. For odd $t$ and $k=1$ it
is $t-1$ in the split case by multiplication in
$\F_t\times\F_t$. In the inert case the norm is raising to
$t+1$ in the cyclic group of order $t^2-1$, since Frobenius
changes $i$ to $-i$. Each nonzero norm has $t+1$ representations.
At every further digit the norm equation is one linear condition
on two new digits with at least one unit coefficient, giving
$t$ lifts. At $2$ each permitted norm is $1\bmod8$ since both
rows are ordinary. One coordinate is odd and the other divisible
by four, as follows by reducing their squares modulo eight.
For each of the $2^{k-2}$ choices of the latter, the former
has four choices. Indeed for odd $z$ one of $z\pm1$ has order
one, so $z^2\equiv1\bmod 2^k$ is equivalent to
$z\equiv\pm1\bmod 2^{k-1}$, giving four roots. The image of
the square map on units has size $2^{k-3}$, and all odd squares
are one modulo eight. Including both parity orders gives
$2^{k+1}$ representations. This proves \eqref{sieve:mu}.
In particular conditional on the two norm residues at this
precision, their representations are independent and uniform,
even when $t\mid d$.

\subsection{Conditional proportions for the orders}
At a single prime $\ell$ let $\theta$ denote the proportion
remaining after an extra condition on \eqref{sieve:orders},
conditional on the requirements counted by $\mu_\ell$.
We will use the following three estimates.
\begin{enumerate}
\item If $\ell>1000$ divides one order at each of the two indices,
then $\theta\ll\ell^{-2}$. Indeed fix the norm residues and both
signs. At either index $2u_j$ is fixed modulo $\ell$, leaving
at most two choices of $v_j$ there. All representations at this
digit have equal numbers of lifts for a prescribed higher norm,
so the fraction is at most $2/(\ell-1)$ at each index. Multiply
by independence and sum over the four sign choices.
\item If $\ell>1000$ divides both orders at the first index, then
$\theta\ll\ell^{-2}$. Necessarily $n_1\equiv-1$ and
$u_1\equiv0$ modulo $\ell$. For $\ell\mid U$ this contradicts the
condition on $r$. Otherwise $T$ is invertible modulo $\ell$,
the norm pairs at this digit are uniform on a set of proportion
$\sigma_\ell>1/2$, and the first congruence has probability at
most $2/\ell$. Given both norms the second costs at most
$2/(\ell-1)$ by the same representation count.
\item If $\ell^h$ divides either order at the first index, with
$h\ge3$, then $\theta\ll\ell^{-h/2}$, also at the small primes.
Raise the precision exponent $k$ to at least $h$ and condition
on both norms. For odd $\ell$ and a fixed sign, $u_1$ is
determined modulo $\ell^h$. The square congruence for $v_1$
has at most $2\ell^{\lfloor h/2\rfloor}$ roots. For zero
right side they are multiples of $\ell^{\lceil h/2\rceil}$.
Otherwise the order on the right must be even, say $2j<h$.
Removing $\ell^{2j}$ leaves at most two simple unit roots
modulo $\ell^{h-2j}$ and $j$ free digits in $v_1/\ell^j$.
Divide the bound by $\kappa_\ell\ell^h$ and use the equal
numbers of lifts. For $\ell=2$, a sum of two squares divisible
by four has both bases even. Repetition gives
$2^{\lfloor h/2\rfloor}\mid v_1$. For each such $v_1$ modulo
$2^k$, at most four odd $u_1$ are possible by the norm equation,
since $h\ge3$ forces $v_1$ even and $n_1$ is odd. Division by
$2^{k+1}$ gives the stated bound. The choice of sign
costs at most a factor of two.
\end{enumerate}

\subsection{Counting the lifted points}
For the first two conditions restrict temporarily to
$\ell\le X^{1/100}$. In the third take $\ell,h$ fixed.
Impose all the local conditions at primes of $U$ and at $\ell$,
including the extra divisibility condition. Their combined modulus
$M$ is $O_{\mathrm{data}}(X^{1/100})$. Indeed the precisions for
$U$ and $d$ are fixed, and in the first two cases a prime
$\ell\nmid U$ requires only its first power. This bound is
uniform over the varying $\ell$ in those two cases.

Apply Lemma~\ref{tail:square} with $Z=X^{1/100}$ to the remaining
primes $t\le z=Z^{1/L}$, $t\nmid M$. A failure means that some
form vanishes modulo $t$. Here $t\nmid d$, and
$g(t)=1-\mu_t$ is positive since the zero tuple fails.
By \eqref{sieve:sigma} and \eqref{sieve:mu},
\[
 \mu_t\ge(1-1/t)^3(1-5/t)\ge1-8/t>1/2 .
\]
Every representation of a triple under consideration survives
since all six prime values exceed $z$. For a squarefree product
$j\le Z^2$ the simultaneous failures and the conditions at $M$
select a fraction
\[
 \theta\left(\prod_{t\mid M}\mu_t\right) g(j)
\]
of the four-dimensional residues modulo $Q'=Mj$, by the Chinese
remainder theorem.

For each such residue the number of points in $\mathcal R_X$
equals
\[
 \frac{\operatorname{vol}(\mathcal R_X)}{(Q')^4}
 +O_{\mathrm{data}}\big((\sqrt X/Q')^3\big).
\]
Indeed $Q'\ll_{\mathrm{data}} X^{3/100}$, and
$\mathcal R_X=\sqrt X\,\mathcal R_1$. The boundary at scale one
is covered by the images of the four edges of $T\Omega$ times
two angle intervals $[0,2\pi]$. The corresponding maps into the
two planes have bounded derivatives there, as the squared radii
stay in $[0.24,0.5]$. Partition each three-dimensional parameter
box into boxes of side at most $Q'/\sqrt X$, using
$O_{\mathrm{data}}((\sqrt X/Q')^3)$ boxes. After rescaling each
image meets a bounded number of grid cells of side $Q'$.
Only cells meeting the boundary can contribute an error when
comparing volume with the grid count. This proves the estimate
uniformly in the residue. Summing over at most $(Q')^4$ residues
gives an error $O_{\mathrm{data}}(X^{3/2}Mj)$ for this product.
The total error in Lemma~\ref{tail:square} is therefore
\[
 O_{\mathrm{data}}(X^{3/2}M Z^6)
     =O_{\mathrm{data}}(X^{157/100}).
\]

For sufficiently large $X$ all primes of $U$ are at most $z$.
The main term is bounded by
\[
 2\pi^2 d V X^2\theta
      \prod_{t\le z\ \mathrm{or}\ t\mid M}\mu_t
 \ \ll\ \theta\mathcal B_X .
\]
In fact $\prod_{t\le z}t^{-v_t(d)}=1/d$ cancels the determinant
in \eqref{sieve:vol}. The product of $\kappa_t^2$ up to $z$
is bounded by an absolute constant, since its logarithm is
$-2\sum_{t\le z}\chi(t)/t+O(1)$ by convergence of
$\sum_t t^{-2}$ and \eqref{tail:products}. Use
\eqref{sieve:prod} with the absolute $\eta=1/(100L)$ for the
remaining factors. A possible extra factor $\mu_\ell$ beyond
$z$ is at most one. In particular no factor depending on the
determinant, the shape of the rectangle or the modulus is lost
in the main term.

For the first two conditions the sum of the errors over
$\ell\le X^{1/100}$ is $O_{\mathrm{data}}(X^{158/100})$.
For $\ell>X^{1/100}$ count representations directly with all
four coordinates $O(\sqrt X)$. In the first case fix $(u_1,v_1)$.
The two expressions in \eqref{sieve:orders} at this index are
positive and $O(X)$ since $n_1\ge0.24X$. Each has only $O(1)$
prime factors above $X^{1/100}$ by multiplication. For each
such prime and each $u_2$, there are at most two classes of
$v_2$ modulo $\ell$ per sign, giving $O(\sqrt X/\ell+1)$
choices. The resulting count is
$O(X^{199/100}+X^{3/2})$. In the second case first fix $v_1$.
Here $\ell\mid v_1^2+1$ and $\ell\mid u_1$, giving $O(1)$
choices of $\ell$ and $O(\sqrt X/\ell+1)$ choices of $u_1$.
Leaving the other pair unrestricted gives the same bound.
These errors are all $o(\mathcal B_X)$ for fixed data.

\subsection{Choice of constants}
For fixed $S$ let $N_S(X;Y,h)$ count triples for which some
$I_p^-$ has a prime factor above $Y$, some two entries in the
list of ten orders have a common prime factor above $Y$, or
some order is divisible by $\ell^h$ for some prime $\ell\le Y$.
Combining \eqref{sieve:index} with the three estimates just
proved and summing over the finitely many indices and pairs gives
\begin{equation}\label{sieve:loss}
 \limsup_{X\to\infty}\frac{N_S(X;Y,h)}{\mathcal B_X}
 \le C\left(\frac1Y+\sum_{\ell>Y}\ell^{-2}
                       +\sum_{\ell\le Y}\ell^{-h/2}\right).
\end{equation}
Here $C$ is independent of $Y,h,S$ and the data of the rectangle
and progressions. In the last sum $Y,h$ are fixed before $X$
tends to infinity. The only loss from deleting prime powers in
the progression estimate \eqref{tail:fixed} came from the fixed
set $\Sigma_0$ with bounded exponents.

The first requirement of Proposition~\ref{prop:pattern} holds
automatically for large $X$. All five ordinary primes lie between
$x-2\epsilon X$ and $x$, with $x>X/4$. By \eqref{tail:order},
each of the ten orders is divisible by four and at most
$x+1+2\sqrt X<2(x-2\epsilon X)$. An order divisible by any one
of the five primes would equal that odd prime, contradicting parity.

With $\kappa_{\mathrm L}$ from Proposition~\ref{prop:lower},
choose $Y$ above all the fixed thresholds so that the first two
terms on the right of \eqref{sieve:loss}, including $C$, total
less than $\kappa_{\mathrm L}/4$. Then choose $h\ge3$ so that
the last term is less than $\kappa_{\mathrm L}/4$. Set
\[
 C_0=C_1=\prod_{\ell\le Y}\ell^h .
\]
On the remaining triples all pairwise greatest common divisors
divide $C_0$.
Every $I_p^-$ divides its group order, so has all prime factors
at most $Y$ with exponents less than $h$, and divides $C_1$.
These choices precede $c,e,W,w,U,r,s$. Let $A_S(X)$ count all
triples with the given $S$. Dividing the number of remaining triples
by $\binom{H_0}{5}$ gives at least
\[
 \binom{H_0}{5}^{-1}\sum_{|S|=5} A_S(X)
 -\binom{H_0}{5}^{-1}\sum_{|S|=5} N_S(X;Y,h).
\]
The second average is less than $\kappa_{\mathrm L}\mathcal B_X/2$
for all sufficiently large $X$, by \eqref{sieve:loss} and finiteness
of the set of $S$. The first is at least $\kappa_{\mathrm L}\mathcal B_X$
along the scales of Proposition~\ref{prop:lower}. This proves
Proposition~\ref{prop:pattern} with
$\kappa_0=\kappa_{\mathrm L}/2$.\qed


\clearpage
\begin{thebibliography}{Sun26b}
\raggedright
\bibitem[Dav53]{Dav}
M. Davis, \href{https://doi.org/10.2307/2266325}{Arithmetical problems and recursively enumerable predicates},
J. Symbolic Logic \textbf{18} (1953), 33--41.
\bibitem[DPR61]{DPR}
M. Davis, H. Putnam and J. Robinson,
\href{https://doi.org/10.2307/1970289}{The decision problem for exponential Diophantine equations},
Ann. of Math. (2) \textbf{74} (1961), 425--436.
\bibitem[FT26]{FT}
Z. Fang and Q. Tang, manuscript on Diophantine representations in four unknowns,
26 December 2026, Sections~2--10.
\bibitem[Hil00]{Hil}
D. Hilbert, Mathematische Probleme, Nachr. Ges. Wiss. G\"ottingen,
Math.-Phys. Kl. \textbf{1900}, 253--297.
English translation by M. W. Newson, Mathematical problems,
Bull. Amer. Math. Soc. \textbf{8} (1902), 437--479.
\bibitem[Jon82]{Jon}
J. P. Jones, \href{https://doi.org/10.2307/2273588}{Universal Diophantine equation},
J. Symbolic Logic \textbf{47} (1982), 549--571.
\bibitem[Koe16]{Koe}
J. Koenigsmann, \href{https://doi.org/10.4007/annals.2016.183.1.2}{Defining $\Z$ in $\Q$},
Ann. of Math. (2) \textbf{183} (2016), 73--93.
\bibitem[Mat70]{Mat}
Yu. V. Matiyasevich,
\href{https://www.mathnet.ru/eng/dan35274}{The Diophantineness of enumerable sets},
Dokl. Akad. Nauk SSSR \textbf{191} (1970), 279--282.
\bibitem[Mat77]{Mat9}
Yu. V. Matiyasevich, Some purely mathematical results inspired by mathematical logic,
in \emph{Logic, Methodology and Philosophy of Science V} (London, Ont., 1975),
Reidel, Dordrecht, 1977, 121--127.
\bibitem[MR75]{MR}
Yu. V. Matiyasevich and J. Robinson,
\href{https://doi.org/10.4064/aa-27-1-521-553}{Reduction of an arbitrary Diophantine equation to one in 13 unknowns},
Acta Arith. \textbf{27} (1975), 521--553.
\bibitem[O26]{OQ}
OpenAI, \href{https://github.com/openai/math/tree/main/preprints/Hilberts-tenth-problem-over-the-rational-numbers-October-6-2026}{Hilbert's tenth problem over the rational numbers}, preprint, 6 October 2026.
\bibitem[O383]{L383}
OpenAI, \href{https://math.mit.edu/~drew/vojta/}{Truncated Vojta inequality},
\texttt{openai/math}, revision \texttt{d8a83e95f278}, 2026.
\texttt{TruncatedVojta.solution.ndjson.zst}.
\bibitem[O384]{L384}
OpenAI, \href{https://math.mit.edu/~drew/erh/}{Riemann hypothesis for Dedekind zeta functions},
\texttt{openai/math}, revision \texttt{0a7d702ba75d}, 2026.
\texttt{ExtendedRiemannHypothesis.solution.ndjson.zst}.
\bibitem[O387]{L387}
OpenAI, \href{https://math.mit.edu/~drew/full-bsd/}{Birch and Swinnerton-Dyer formula for elliptic curves over the rationals},
\texttt{openai/math}, revision \texttt{0364b3e06d1c},
\texttt{patched/StrongBSD-solution.ndjson.zst}, 29 December 2026.
\bibitem[Poo09]{Poo}
B. Poonen, \href{https://doi.org/10.1353/ajm.0.0057}{Characterizing integers among rational numbers with a universal-existential formula},
Amer. J. Math. \textbf{131} (2009), 675--682.
\bibitem[Rob49]{JR}
J. Robinson, \href{https://doi.org/10.2307/2266510}{Definability and decision problems in arithmetic},
J. Symbolic Logic \textbf{14} (1949), 98--114.
\bibitem[Rob52]{Rob}
J. Robinson, \href{https://doi.org/10.2307/1990711}{Existential definability in arithmetic},
Trans. Amer. Math. Soc. \textbf{72} (1952), 437--449.
\bibitem[Sun21]{SunZ}
Z.-W. Sun, \href{https://arxiv.org/abs/1704.03504}{Further results on Hilbert's tenth problem},
Sci. China Math. \textbf{64} (2021), 281--306.
\bibitem[Sun26a]{Sun27}
Z.-W. Sun, 27 unknowns for Hilbert's tenth problem over the rationals,
\href{https://arxiv.org/abs/2610.20691v5}{arXiv:2610.20691v5}, 2026.
\bibitem[Sun26b]{Sun17}
Z.-W. Sun, 17 unknowns for Hilbert's tenth problem over $\Q$,
\href{https://hexagonmath.org/pdf/2612.05565v1}{Hexagon 2612.05565v1}, 2026.
\bibitem[SL26]{SL}
Z.-W. Sun and Y. Li, $\Z$ is Diophantine over $\Q$ with 19 unknowns,
\href{https://hexagonmath.org/pdf/2612.00115v1}{Hexagon 2612.00115v1}, 2026.
\bibitem[SX26]{SX}
Z.-W. Sun and J. Xie, On Hilbert's tenth problem with 4 or 5 unknowns,
\href{https://hexagonmath.org/pdf/2612.00568v1}{Hexagon 2612.00568v1}, 2026.
\end{thebibliography}
\end{document}